\documentclass[11pt]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[margin=26mm]{geometry}
\usepackage{booktabs,array,enumitem}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype,needspace}
\setlist[enumerate]{beginpenalty=10000}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}

\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\arsinh}{arsinh}
\hypersetup{pdftitle={Boundary jets of the anisotropic square-lattice Ising susceptibility},pdfauthor={Dehao Lin},bookmarksnumbered=true}
\title{Boundary jets of the anisotropic\\square-lattice Ising susceptibility}
\author{Dehao Lin\\
  \small School of Physics, Sun Yat-sen University\\
  \small\href{https://orcid.org/0009-0001-4551-8490}{ORCID 0009-0001-4551-8490}}
\date{14 December 2026}
\makeatletter
\renewcommand{\@maketitle}{\begin{center}
  \vspace*{.5\baselineskip}{\LARGE\@title\par}\vspace{.6\baselineskip}
  {\large\begin{tabular}{c}\@author\end{tabular}\par}
  \vspace{.45\baselineskip}{\normalsize\@date\par}
\end{center}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
We determine the domains of holomorphy of the high- and low-temperature
susceptibilities of the zero-field square-lattice Ising model in two
complex couplings. Neither physical germ admits holomorphic continuation
across a finite point of its boundary. On every
temperature line $K_y=\lambda K_x$, $\lambda>0$, both susceptibilities
have a natural boundary and are differentially transcendental. For equal
couplings the boundary is $|s|=1$ in the variable $s=\sinh(2K)$.

The boundary derivatives distinguish two mechanisms. At isotropy the
tail starting at particle number $n\ge2$ has continuous derivatives on
regular arcs through every order $j$ with $2j<n^2-3$. At the highest
such order its modulus of continuity is $O(h^{1/2})$ for even $n$ and
$O(h\log(e/h))$ for odd $n$. First resonances indexed by primes attain
these orders. At selected negative noncollinear edges, every odd-particle
term extends across the boundary individually. In the normalized edge
coordinate the one-sided Taylor coefficients of their sum satisfy
$\limsup_{j\to\infty}(\log j/j)|a_j|^{1/j}=4/(e\pi^2)$.
\end{abstract}
\begingroup\small
\tableofcontents
\endgroup

\section{Introduction}\label{sec:introduction}

The zero-field susceptibility measures the response of the magnetization
to a uniform magnetic field. Its reduced form is the sum of the connected
two-spin correlation over the square lattice. The high-temperature (HT)
expansion contains the odd particle numbers. Below the critical temperature,
subtracting the squared spontaneous magnetization at each site leaves the
positive even particle numbers in the low-temperature (LT) expansion
\cite{ONGP}.

Guttmann and Enting \cite{GE} found evidence of accumulating singularities
in the anisotropic high-temperature series.
For isotropic coupling $K$, put $s=\sinh(2K)$. Nickel \cite{Nickel}
identified logarithmic branch points of the odd-particle HT integrals
whose union is dense on $|s|=1$. For each fixed even particle number,
Tracy and Widom \cite[Sec.~3, p.~1131]{TW} proved that the integral
has $C^\infty$ boundary values from $|s|>1$ away from its Nickel points.
McCoy and Maillard \cite[Sec.~3.7]{MM} discuss possible cancellation
of these singularities in the full sum. Guttmann, Jensen, Maillard and
Pantone \cite[Sec.~6]{GJMP} used the isotropic HT and LT series to
search for an algebraic differential equation for the full susceptibility.

With two independent complex couplings the dispersion relation first
gives a geometric candidate for the boundary. Theorem~\ref{thm:unified}
identifies the two physical components and shows that the full
susceptibility cannot continue across either boundary. A fixed
temperature line requires a further argument. For unequal couplings we
show that on \emph{each} prescribed positive-ratio line the boundary
contains a dense set of points where the line is transverse to a
singular face. Equal couplings give a different local geometry and
the unit circle separates the HT disk from the LT exterior.

Consider a boundary point where the first singular term has particle
number $m$. The remaining terms of the same parity start at $n=m+2$.
To see the singularity of the complete sum it suffices to control this
tail at the derivative order at which the first term diverges.
The estimates below give continuous derivatives of the tail whenever
$2j<n^2-3$. The quadratic dependence on $n$ comes from the
Vandermonde square of degree $n(n-1)$ supplied by the pair factors
when $n$ angles coincide on a plane of dimension $n-1$. At a noncollinear edge the
transfer roots provide Gaussian decay on this plane. At isotropy a
sum over neighboring directions on each lattice shell supplies the
necessary decay in the total angle. The resulting estimates give both
the nonextension and the sharp moduli of continuity.

At a negative noncollinear HT edge the singularity has a different
source. Conservation of momentum keeps every fixed odd-particle integral
regular. We study the one-sided Taylor coefficients $a_j$ of the full sum.
The two smallest allowed windings give equal contributions. At a
sequence of derivative orders one particle number dominates all the
others, giving $|a_{j}|^{1/j}\sim4j/(e\pi^2\log j)$ along that
sequence. A holomorphic extension would keep these roots bounded.

Both mechanisms leave boundary arcs on which any prescribed finite
number of derivatives have continuous limits. For a solution of an
algebraic differential equation, a boundary jet at which the separant
is nonzero would give a local holomorphic solution across the arc.
The dense obstructions to continuation rule this out.

\section{Physical setting and main theorem}
\label{sec:unified}

Let $K_x,K_y$ be independent complex couplings and write
\[
 \begin{gathered}
 z=2K_x=x+\ii y,\qquad w=2K_y=u+\ii v,\\
 S=\sinh z,\quad T=\sinh w,\quad A=\cosh z\cosh w,\quad p=ST.
 \end{gathered}
\]
Define the spectral set by
\[
 \Sigma=\{(K_x,K_y):A=S a_1+T a_2\text{ for some }(a_1,a_2)\in[-1,1]^2\}.
\]
Taking $a_1=\cos(2\pi l/N)$ and $a_2=\cos(2\pi j/N)$ gives the candidate
singularity equation for the anisotropic $N$-particle term in
\cite[(3.23)--(3.24)]{ONGP}. The singular loci of the anisotropic integrals are studied in \cite{BHM}.
In the coupling coordinates $(K_x,K_y)$, set
\begin{align}
 \mathcal D_H={}&\{|y|,|v|<\pi/2,\quad
 \cosh x\tanh|u|<\cos y,\quad \cosh u\tanh|x|<\cos v\},
 \label{eq:domainH}\\
 \mathcal D_L={}&\{x,u>0,\quad
 \cosh x\tanh u>|\cos y|,\quad \cosh u\tanh x>|\cos v|\}.
 \label{eq:domainL}
\end{align}
For real positive noncritical couplings the physical functions are
\begin{align}
 \mathcal X_H&=\sum_{(m,l)\in\Z^2}\langle\sigma_{00}\sigma_{ml}\rangle_H,
 &&0<p<1,\label{eq:defH}\\
 \mathcal X_L&=\sum_{(m,l)\in\Z^2}
       (\langle\sigma_{00}\sigma_{ml}\rangle_+-M^2),
 &&p>1,\qquad M^2=(1-p^{-2})^{1/4}.
 \label{eq:defL}
\end{align}
The fourth root is positive on the real physical region. The sums include the origin and both lattice axes. The origin contributes
$1-M^2$ in LT. The subtraction is sitewise in the plus state.

On a finite periodic rectangle $\Lambda$ the spin weight is proportional to
\[
 \exp\!\left\{\sum_{v\in\Lambda}
 (K_x\sigma_v\sigma_{v+e_1}+K_y\sigma_v\sigma_{v+e_2}
             +\beta H\sigma_v)\right\},
\]
where $H$ is the external magnetic field in energy units. The sums above
are the reduced zero-field susceptibilities.

A fixed finite positive anisotropy ratio $\lambda$ determines the
temperature line and its physical susceptibility by
\[
 \iota_\lambda(t)=(t/2,\lambda t/2),\qquad
 f_{\nu,\lambda}(t)=\mathcal X_\nu(\iota_\lambda(t)),\qquad
 \chi_{\nu,\lambda}(t)=\frac{t}{2J_x}f_{\nu,\lambda}(t),\quad J_x>0.
\]
Thus $J_y=\lambda J_x$ and $\beta=t/(2J_x)$. In the $t$-plane the HT
domain is a bounded region about the origin. The LT domain lies to the
right of a graph over the imaginary axis. We write
$\Omega_{H,\lambda},\Omega_{L,\lambda}$ for the regions given
explicitly in \eqref{geo:new:pullbacks}.

A function $f$ on a domain $D$ extends through $q\in\partial D$ if a
holomorphic function on some neighborhood $U$ of $q$ agrees with $f$
on a connected component of $D\cap U$ whose closure contains $q$.

On a regular face, $S,T\ne0$, $B=T/S$ is nonreal and $p^2\ne1$.
After exchanging axes if necessary, the spectral representation there
is $A=Sb+T\sigma$, where $-1<b<1$ and $\sigma=\pm1$ is the unique
endpoint coordinate. The edge coordinate $h=A/S-\sigma B$ equals $b$
on the face. A transverse curve with $h'\ne0$ is locally a graph $B=B(h)$.
An admissible family on a fixed face consists of graphs $B(h,\eta)$ on the
physical branch, bounded and holomorphic on a common neighborhood of
$I\times\overline{\mathcal P^+}$, where $I\Subset(-1,1)$ is an edge
interval and $\mathcal P^+$ is a parameter polydisk. The interior of the
one-sided collar lies in the chosen physical component, and $|\Im B|\ge\beta_0>0$ on the
edge, with fixed sign. Uniform estimates are taken on
$\mathcal P\Subset\mathcal P^+$. In Theorem~\ref{neg:new:indicator} the graphs
are written in the normalized coordinate $\tau=(h-b)/B$.
On a closed collar $[a,b]+\ii[0,y_0]$, a smaller closed collar means
$[a',b']+\ii[0,y_1]$ with $a<a'\le b'<b$ and $0<y_1<y_0$,
and likewise on the opposite side.
The selected angles in (iii) have $b=\cos(2\pi r/q)$, where $q$ is an
odd prime and $0<r<q/2$. The negative HT assertion in (vii) also holds
for any odd denominator $q\ge3$ with $(r,q)=1$.

\begingroup\clubpenalties 6 10000 10000 10000 10000 10000 0\relax
\begin{theorem}\label{thm:unified}
The full-lattice sums \eqref{eq:defH}--\eqref{eq:defL} satisfy the following eight assertions.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \textup{\textbf{Coupling domains.}} The domains \eqref{eq:domainH}--\eqref{eq:domainL} are exactly the
components of $\C^2\setminus\Sigma$ containing the positive real
high- and low-temperature regions, respectively. They are contractible
and pseudoconvex, with $|p|<1$ on $\mathcal D_H$ and $|p|>1$ on
$\mathcal D_L$.
\item \textup{\textbf{The physical functions.}} The physical germs define single-valued jointly holomorphic
$\mathcal X_H\in\mathcal O(\mathcal D_H)$ and
$\mathcal X_L\in\mathcal O(\mathcal D_L)$. Their complete odd and
nonzero-even full-site form-factor series converge normally on compact
subsets after every fixed mixed complex derivative.
\item \textup{\textbf{The joint boundary.}} Neither function extends through any finite point of its boundary.
This also excludes a bypass in an unramified Riemann domain reached
by analytic continuation from the physical germ. On a dense subset of
every regular face, nonextension holds on every holomorphic transverse
curve with nonramified edge coordinate. For each fixed selected phase, the tail estimates in
Theorem~\ref{edge:new:budget}, the first-resonance limit in
Proposition~\ref{prop:positive-edge}, and the upper bound in
Theorem~\ref{neg:new:indicator} are locally uniform on admissible families.
\item \textup{\textbf{Fixed anisotropy.}} For every finite $\lambda>0$,
$\iota_\lambda^{-1}(\mathcal D_\nu)=\Omega_{\nu,\lambda}$.
For each $\nu$, both $f_{\nu,\lambda}$ and $\chi_{\nu,\lambda}$ are
holomorphic on $\Omega_{\nu,\lambda}$ and nonextendable through every
boundary point.
\item \textup{\textbf{Equal couplings.}} At $\lambda=1$, $s=\sinh t$ gives the two reduced susceptibility germs
\[
 X_H(s)=\frac{(1-s^4)^{1/4}}{s}\sum_{N\ge1,\ N\ {\rm odd}}C_N(1/s),
 \qquad
 X_L(s)=(1-s^{-4})^{1/4}\sum_{N\ge2,\ N\ {\rm even}}C_N(s).
\]
Here $C_N$ is the complete coefficient defined in
\eqref{eq:iso-coefficient} below. The first function is single-valued
on $|s|<1$ and satisfies $X_H(0)=1$. The second is single-valued on
$|s|>1$. Its $(0,0)$ lattice summand contributes $1-(1-s^{-4})^{1/4}$.
Both have the whole unit circle
as a natural boundary. The map $\sinh$ is a biholomorphism from
$\Omega_{H,1}$ to the disk and the universal covering from
$\Omega_{L,1}$ to the exterior, with deck translations
$t\mapsto t+2\pi\ii k$. The physical factor $\beta=t/(2J_x)$ is
interpreted on this cover.
\item \textup{\textbf{Boundary derivatives.}} For each first particle number
$n\ge2$, the complete tail over $N\ge n$, $N\equiv n\pmod2$, has
continuous and uniformly bounded derivatives through every order $J$ with
\begin{equation}
                 2J<n^2-3 .
                 \label{eq:common-budget}
\end{equation}
The estimates hold on the closed regular noncollinear collars of
Theorem~\ref{edge:new:budget} and, at isotropy, up to each compact
subinterval of $(-2,0)\cup(0,2)$ in $E=s+s^{-1}$ from the physical side.
The bounds are summable in $N$. On smaller closed collars the highest
such derivative has modulus $O(r^{1/2})$ for even $n$ and
$O(r\log(e/r))$ for odd $n$, with $r$ measured in the edge coordinate
($E$ at isotropy). The lower derivatives are Lipschitz. Thus $n=2$
gives a H\"older-$1/2$ trace for the full reduced LT susceptibility,
and at $n=3$ the HT tail following the one-particle term has a
log-Lipschitz second derivative.
For each physical slice and each finite order $r$, the complete
physical function has continuous finite jets through order $r$ from a
one-sided collar of a nonempty relatively open real-analytic boundary
arc $I_r$. Negative odd noncollinear edges have continuous jets of
every order on their entire regular arc.
\item \textup{\textbf{Sharp asymptotics.}} On the distinct-angle prime families of
Lemma~\ref{iso:new:radial:arithmetic}, let $n$ be the first resonant
particle number and $k=\lfloor(n^2-1)/2\rfloor$. In the radial
parameter $\epsilon\downarrow0$ of Theorem~\ref{iso:new:radial:full},
the first nonanalytic term is proportional to $\epsilon^{k-1/2}$
in LT and to $\epsilon^{k-1}\log\epsilon$ in HT. The theorem gives
the nonzero amplitudes in the physical angular measure, the constants
of integration and the remainders for the full susceptibility.
The last continuous radial derivative is sharply H\"older $1/2$
in LT and sharply log-Lipschitz in HT.

At each selected noncollinear negative odd edge write $B=T/S$ and
$h=A/S+B$ in the transfer chart, and let $b$ be the value of $h$ at
the boundary point. In the edge coordinate $\tau=(h-b)/B$ the complete
boundary jet has indicator $4/(e\pi^2)$, with an upper bound at every
order and a matching lower subsequence for each family member.
Lemma~\ref{neg:new:transport} gives the exact transport under physical
factors and nonramified coordinates.
\item \textup{\textbf{Differential transcendence.}} Separately for each phase, $X_H(s)$ and $X_L(s)$ are
differentially transcendental over $\C(s)$. At each positive physical
basepoint, the germs $\arsinh(s)X_\nu(s)/(2J_x)$ are also differentially
transcendental over $\C(s)$, with the inverse branch real on the positive
axis and $J_x>0$. For every fixed finite $\lambda>0$, including irrational
$\lambda$, both $f_{\nu,\lambda}$ and $\chi_{\nu,\lambda}$ are
differentially transcendental over $\C(t)$, for each
$\nu\in\{H,L\}$. Thus no nonzero polynomial differential identity
of any finite order or degree holds.
\end{enumerate}
\end{theorem}

\endgroup

Sections~\ref{geo:new:section} and~\ref{sec:physical} construct the
domains and the physical functions in (i)--(ii). The tail bounds in
Sections~\ref{edge:new:section} and~\ref{iso:new:section} apply before
any resonant phase is chosen. Sections~\ref{sec:period}--\ref{neg:new:section}
then distinguish the first-particle obstructions from the negative
odd edge and give the sharp estimates in (vii).
Section~\ref{da:new:section} proves the differential criterion.
The deductions for each domain and each temperature line are collected
in Section~\ref{sec:assembly}.

\section{Geometry of the physical continuations}
\label{geo:new:section}

For fixed $z,w$, the real-linear map $(a,b)\mapsto Sa+Tb$ sends the
square $[-1,1]^2$ to a parallelogram, possibly a segment or a point.
Spectral incidence means that $A$ lies in this image. Compactness of
the square makes $\Sigma$ closed. To find its frontier we first find the
couplings for which $A$ lies on the image of a side of the square.

\begin{lemma}[Endpoint incidence determines the spectral frontier]
\label{geo:new:endpoint}
Define
\[
 F_1=\cosh^2u\cos^2y-\cosh^2x\sinh^2u,\qquad
 F_2=\cosh^2x\cos^2v-\cosh^2u\sinh^2x.
\]
The set $E=\{F_1F_2=0\}$ is exactly the set admitting a
spectral representation with $a$ or $b$ an endpoint of $[-1,1]$.
In particular $\partial\Sigma\subset E\subset\Sigma$.
\end{lemma}
\begin{proof}
For $S\ne0$ the quantities $\tanh(z/2)$ and its reciprocal
are finite.  With $\epsilon\in\{1,-1\}$,
\[
 r_\epsilon=e^{\epsilon w}\tanh(z/2),\qquad
 \frac{r_\epsilon+r_\epsilon^{-1}}2=\frac{A-\epsilon T}{S},
 \qquad
 |\tanh(z/2)|^2=\frac{\cosh x-\cos y}{\cosh x+\cos y}.
\]
The numerator and denominator of the last ratio are positive.
Under the Joukowski map $r\mapsto(r+r^{-1})/2$, the preimage
of $[-1,1]$ is the unit circle: the roots of $r^2-2ar+1=0$ for
$a\in[-1,1]$ have unit modulus.  Therefore a representation
$A=Sa+\epsilon T$, $a\in[-1,1]$, is equivalent to
\[
 \cos y=\epsilon\cosh x\tanh u.
\]
The union over $\epsilon$ is $F_1=0$.  If $S=0$ then
$x=0$, $y\in\pi\mathbb Z$, $F_1=1$, and $A^2-T^2=1$,
so neither condition occurs.  Exchanging the variables handles
$F_2$ and the endpoint $a$.

It remains to relate these incidences to the frontier. At a point
of $\partial\Sigma$, consider the real-linear map
$(a,b)\mapsto Sa+Tb$.  If it has rank two, a representing pair
strictly inside the square would persist there under parameter
perturbation, making the point interior to $\Sigma$.  Hence
one coordinate is an endpoint.  If its rank is smaller, move a
representing pair along a nonzero kernel direction to the boundary
of the square.  This again produces an endpoint representation.
\end{proof}

\begin{proposition}[Exact physical domains and branches]
\label{geo:new:domains}
The complementary components containing the positive real HT and
LT regions are respectively
\begin{align*}
 \mathcal D_H={}&\{|y|,|v|<\pi/2,\quad
   \cosh x\tanh|u|<\cos y,\quad
   \cosh u\tanh|x|<\cos v\},\\
 \mathcal D_L={}&\{x,u>0,\quad
   \cosh x\tanh u>|\cos y|,\quad
   \cosh u\tanh x>|\cos v|\}.
\end{align*}
They are contractible and pseudoconvex, and satisfy $|p|<1$
and $|p|>1$, respectively.  The binomial branches of
$(1-p^2)^{1/4}$ and $(1-p^{-2})^{1/4}$ are thus single valued
on their respective domains, with the positive physical values.
On $\mathcal D_H$ the only zeros of $S$ and $T$ are $z=0$
and $w=0$; neither vanishes on $\mathcal D_L$.
\end{proposition}
\begin{proof}
Write $r_1(a,b)=\cosh a\tanh b$ and
$r_2(a,b)=\cosh b\tanh a$ for $a,b\geq0$.  Both are
nondecreasing in either variable, and
\[
 r_1^2-1=\frac{\sinh^2a\sinh^2b-1}{\cosh^2b},\qquad
 r_2^2-1=\frac{\sinh^2a\sinh^2b-1}{\cosh^2a}.
\]
\emph{The high-temperature component.}
Dilating all four real coordinates toward zero preserves
$\mathcal D_H$. Its closure is given by the corresponding non-strict
inequalities. Dilation by any positive factor smaller than one moves
every point satisfying these inequalities into $\mathcal D_H$. For an active first
inequality this is immediate if $u\ne0$; if $u=0$, activity
forces $|y|=\pi/2$, and the cosine strictly increases under
dilation.  The second inequality has the exchanged argument.
Thus $\mathcal D_H$ is star shaped, and its finite boundary is
in $E$.

\emph{The low-temperature component.}
Increasing both real parts makes all the non-strict inequalities
strict, including $x,u\geq0$. Consequently the closure is given
by these non-strict inequalities, and its finite
boundary is also in $E$.  Fix $R>0$ with $\sinh R>1$.
Increase $x,u$ to $\max(x,R),\max(u,R)$, move them to $R,R$
within $[R,\infty)^2$, and then move $y,v$ to zero.
Throughout the last two motions both $r_i\geq\sinh R>1$.
This is a contraction of $\mathcal D_L$.

\emph{Component identification and branches.}
Each displayed domain is connected and avoids $E$. Since
$\partial\Sigma\subset E$, its intersection with $\Sigma$
is both relatively open and closed.  Zero lies outside $\Sigma$,
and so does the real LT point $(R,R)$: there
\[
 (A-S-T)(A+S+T)=(p-1)^2>0,
\]
with $A+S+T>0$.  The two domains are therefore disjoint from
$\Sigma$.  Their boundaries lie in $\Sigma$, so each is an
entire complementary component.  On the positive real quadrant
the preceding formulas for $r_i^2-1$ identify the HT region
$0<p<1$ and LT region $p>1$.

The identity
\[
 |p|^2=(\cosh^2x-\cos^2y)(\cosh^2u-\cos^2v)
\]
gives the modulus statements directly: for $F_1,F_2>0$ the
two factors are smaller than $\cosh^2x/\cosh^2u$ and its
reciprocal, while for $F_1,F_2<0$ both inequalities reverse.
The statements about branches and zeros follow.

\emph{Pseudoconvexity.}
Put $m(K)=\min_{a,b\in[-1,1]}|A-Sa-Tb|$.
On every complementary component it is continuous and positive,
and $-\log m$ is the continuous locally bounded supremum of the
pluriharmonic functions $-\log|A-Sa-Tb|$.  Applying the submean
inequality on each complex line proves that $-\log m$ is
plurisubharmonic.  Thus
\[
 |K_x|^2+|K_y|^2+\max\{0,-\log m(K)\}
\]
is a continuous plurisubharmonic exhaustion.  It diverges at
infinity and at every finite boundary point.  A bounded sublevel
has $m$ bounded away from zero, so its limit points remain in
the same component.  This verifies pseudoconvexity.
\end{proof}

\begin{corollary}[The whole spectral set]\label{geo:whole}
One has $\Sigma=\{F_1F_2\le0\}$ and $\partial\Sigma=\{F_1F_2=0\}$.
The components with $F_1,F_2>0$
are the translates of $\mathcal D_H$ by $(\ii m\pi,\ii k\pi)$ in
$(z,w)$, $m,k\in\Z$. Those with $F_1,F_2<0$ are the four images of
$\mathcal D_L$ under independent sign changes of $z,w$.
\end{corollary}
\begin{proof}
The indicated translations and reflections preserve $\Sigma$ by
sign changes in its representing square. The strict equal-sign
inequalities give exactly the listed domains by
Proposition~\ref{geo:new:domains}. If $F_1>0>F_2$, hold $x,u$
fixed and move $y$ to its nearest $m\pi$ and $v$ to its nearest
$(k+1/2)\pi$. Along these segments $|\cos y|$ increases and
$|\cos v|$ decreases, preserving the signs. At the endpoint
$A=T(-1)^m\cosh x\tanh u$, whose displayed coefficient has
absolute value less than one. This is a spectral representation
with the coefficient of $S$ equal to zero. Since no point on the
path can meet $\partial\Sigma$ by Lemma~\ref{geo:new:endpoint},
the starting point is spectral. Exchange the axes for $F_2>0>F_1$;
the zero set already belongs to $\Sigma$ by the same lemma.

Every zero is approachable from an equal-sign region. At a double
zero, increasing both $|x|,|u|$ makes both signs negative. At
$F_1=0>F_2$ the same move works. At $F_1=0<F_2$ decrease $|u|$
if $u\ne0$; when $u=0$ increase $|\cos y|$ from zero instead.
The other cases follow by exchanging axes.
\end{proof}

\begin{lemma}[Canonical transfer root]
\label{geo:new:root}
Off $\Sigma$, for each real $q$, the equation
\[
 S\rho^2-2(A-T\cos q)\rho+S=0
\]
has a unique root of modulus less than one, interpreted as zero
when $S=0$.  This root is holomorphic in the couplings and locally
jointly holomorphic in a complex angle.  On any compact parameter
set off $\Sigma$ it has a uniform modulus gap below one on the
whole real angular circle.  In both positive real physical phases
it is the positive decaying root.
\end{lemma}
\begin{proof}
For $S\ne0$, $W=(A-T\cos q)/S$ lies outside $[-1,1]$.
The two roots are reciprocal, distinct, and neither has modulus
one.  Exactly one is inside; its implicit-function branches agree
on overlaps by uniqueness.  When $S=0$, $A-T\cos q\ne0$,
so the implicit-function theorem extends the same root through
$\rho=0$.  Compactness gives the modulus gap and a common thin
complex angular neighborhood.  At positive noncritical couplings
the identity above gives $A-S-T>0$, so $W>1$ and $0<\rho<1$.
\end{proof}

At a regular face one spectral coefficient is an endpoint and the
other is a local coordinate along the spectral interval. Such faces
are dense in the boundary of each physical component.

\begin{proposition}[Regular faces, coordinates, and dense phases]
\label{geo:new:faces}
Points of either physical boundary with $x,u\ne0$ and exactly
one zero among $F_1,F_2$ are dense in that boundary.  Each is
a regular edge: $S,T\ne0$, $\Im(\overline S T)\ne0$, its
unique representing pair has exactly one endpoint, the other
coordinate is in $(-1,1)$, and $p^2\ne1$.

Where the endpoint is $b=\epsilon$, the variables
\[
 C=A/S,\qquad B=T/S,\qquad h=C-\epsilon B
\]
give a holomorphic chart in which the boundary is $\Im h=0$,
$\Re h\in(-1,1)$, and the physical domain is its entire local
complementary side.  When the endpoint is $a=\epsilon$, exchange
the transfer axes.  On every regular face, points with free
coefficient $\cos(2\pi k/q)$, $q$ an odd prime and
$1\leq k\leq(q-1)/2$, are dense.
\end{proposition}
\begin{proof}
At $F_1=0$ use Lemma~\ref{geo:new:endpoint} to write
$A=Sa+\epsilon T$, $a\in[-1,1]$.  Since $x,u\ne0$, both $S,T$ are nonzero. By
Lemma~\ref{geo:new:endpoint} the sign $\epsilon$ is unique, and
$F_2\ne0$ gives $-1<a<1$. If $S,T$ were collinear, their real
kernel line through $(a,\epsilon)$ would enter the representing
square and leave at another endpoint. This would give either
$F_2=0$ or the other sign of $\epsilon$. Also $p=\pm1$ would give
a corner representation, by $A^2-(S+\delta T)^2=(p-\delta)^2$
with $\delta=p$. These contradictions give all the strict conditions.
Exchange the axes for $F_2=0$.

\emph{Density of regular faces.}
Fix real-part magnitudes $a,b$ with
$\sinh a\sinh b<1$.  The HT closure has angular fiber
\[
 |y|\leq\arccos r_1(a,b),\qquad
 |v|\leq\arccos r_2(a,b).
\]
At product one both intervals collapse to zero.  Any HT boundary
point has an active face.  Approximate its magnitudes by positive
$a_j,b_j$ with product below one, keep an active angular coordinate
at its endpoint, and place the other strictly inside its interval.
Choose signs to approach the prescribed coordinates.  This gives
exactly one zero $F_i$ and nonzero real parts, also at strip tips,
intersections, and collapsed fibers.

At an LT boundary point $\sinh x\sinh u\leq1$; otherwise both
inequalities are strict.  At least one cosine inequality is active,
also when a real part is zero.  Approximate $x,u$ by positive
$x_j,u_j$ with product below one.  If the first face is active,
choose $|\cos y_j|=r_1(x_j,u_j)$ tending to the prescribed value
and choose $|\cos v_j|<r_2(x_j,u_j)$ tending to the other value.
The local cosine intervals permit this also at their zero or
unit endpoints.  Exchange the roles when the second is active.
This proves density at every exceptional stratum as well.

\emph{Edge coordinates and resonant phases.}
Direct differentiation gives
\[
 \det\frac{\partial(C,B)}{\partial(z,w)}=\frac{p^2-1}{S^3},
 \qquad \Im(\overline S T)=|S|^2\Im B.
\]
In this chart the spectral set is the parallelogram
$C\in[-1,1]+B[-1,1]$.  Near the interior of its endpoint
edge, the representing coefficient satisfies
\[
 b-\epsilon=\frac{\Im(C-\epsilon B)}{\Im B},
\]
while the other coefficient stays strictly interior.  One local
side is spectral and the other is connected and complementary;
the latter meets, and therefore lies in, the physical component.
For fixed $B$ the variable $h$ ranges over an open real interval
on the face.  The mesh of the prime-angle grids tends to zero,
proving the last assertion.
\end{proof}

\subsection{Physical temperature lines at arbitrary positive anisotropy}

Fix $\lambda>0$ and put $t=a+\ii b$. Substituting $z=t$, $w=\lambda t$
in the two domain inequalities separates their real and imaginary
parts. The real parts are governed by the odd real-analytic increasing
bijections of $\mathbb R$
\[
 P_\lambda(a)=\cosh a\tanh(\lambda a),\qquad
 Q_\lambda(a)=\cosh(\lambda a)\tanh a.
\]
Their derivatives are strictly positive; for example
$P_\lambda'(a)=\sinh a\tanh(\lambda a)+
\lambda\cosh a\operatorname{sech}^2(\lambda a)>0$.
Let $z_c>0$ solve $\sinh z_c\sinh(\lambda z_c)=1$ and put
\[
 Y_\lambda=\frac\pi{2\max(1,\lambda)},\quad
 H_\lambda(b)=\min\{P_\lambda^{-1}(\cos b),
                         Q_\lambda^{-1}(\cos(\lambda b))\},
 \quad |b|<Y_\lambda,
\]
\[
 L_\lambda(b)=\max\{P_\lambda^{-1}(|\cos b|),
                         Q_\lambda^{-1}(|\cos(\lambda b)|)\}.
\]
The HT conditions impose both upper bounds on $|a|$. In LT both lower
bounds on $a$ must hold. Thus Proposition~\ref{geo:new:domains} gives
\begin{equation}\label{geo:new:pullbacks}
 \Omega_{H,\lambda}=\{|b|<Y_\lambda,\ |a|<H_\lambda(b)\},
 \qquad
 \Omega_{L,\lambda}=\{a>L_\lambda(b)\}.
\end{equation}
Here $P_\lambda(z_c)=Q_\lambda(z_c)=1$, so
$0\leq L_\lambda\leq z_c$.  The HT profile is positive
on its interval and tends to zero at both tips.  Its domain is
star shaped by dilation; the LT domain is homeomorphic to a
half-plane under $(a,b)\mapsto(a-L_\lambda(b),b)$.
Both are therefore connected and simply connected.

Figure~\ref{fig:profiles} shows the two regions above the real
temperature axis. For $\lambda=1$ the right-hand HT boundary coincides
with the LT boundary throughout the central strip. For unequal ratios one must follow the boundary of
each phase separately to locate its transverse singularities.

\begin{figure}[htbp]
\centering

\begin{tikzpicture}[x=2.35cm,y=1.95cm,font=\small]
\def\htedge{(0.8814,0.0000) -- (0.8808,0.0393) -- (0.8792,0.0785) -- (0.8765,0.1178) --
  (0.8726,0.1571) -- (0.8677,0.1963) -- (0.8617,0.2356) -- (0.8546,0.2749) --
  (0.8463,0.3142) -- (0.8370,0.3534) -- (0.8265,0.3927) -- (0.8149,0.4320) --
  (0.8022,0.4712) -- (0.7883,0.5105) -- (0.7732,0.5498) -- (0.7571,0.5890) --
  (0.7397,0.6283) -- (0.7212,0.6676) -- (0.7015,0.7069) -- (0.6806,0.7461) --
  (0.6585,0.7854) -- (0.6352,0.8247) -- (0.6108,0.8639) -- (0.5851,0.9032) --
  (0.5583,0.9425) -- (0.5304,0.9817) -- (0.5012,1.0210) -- (0.4710,1.0603) --
  (0.4397,1.0996) -- (0.4073,1.1388) -- (0.3739,1.1781) -- (0.3396,1.2174) --
  (0.3043,1.2566) -- (0.2682,1.2959) -- (0.2314,1.3352) -- (0.1939,1.3744) --
  (0.1558,1.4137) -- (0.1173,1.4530) -- (0.0784,1.4923) -- (0.0392,1.5315) --
  (0.0000,1.5708)}
\def\ltedge{(0.8814,0.0000) -- (0.8808,0.0393) -- (0.8792,0.0785) -- (0.8765,0.1178) --
  (0.8726,0.1571) -- (0.8677,0.1963) -- (0.8617,0.2356) -- (0.8546,0.2749) --
  (0.8463,0.3142) -- (0.8370,0.3534) -- (0.8265,0.3927) -- (0.8149,0.4320) --
  (0.8022,0.4712) -- (0.7883,0.5105) -- (0.7732,0.5498) -- (0.7571,0.5890) --
  (0.7397,0.6283) -- (0.7212,0.6676) -- (0.7015,0.7069) -- (0.6806,0.7461) --
  (0.6585,0.7854) -- (0.6352,0.8247) -- (0.6108,0.8639) -- (0.5851,0.9032) --
  (0.5583,0.9425) -- (0.5304,0.9817) -- (0.5012,1.0210) -- (0.4710,1.0603) --
  (0.4397,1.0996) -- (0.4073,1.1388) -- (0.3739,1.1781) -- (0.3396,1.2174) --
  (0.3043,1.2566) -- (0.2682,1.2959) -- (0.2314,1.3352) -- (0.1939,1.3744) --
  (0.1558,1.4137) -- (0.1173,1.4530) -- (0.0784,1.4923) -- (0.0392,1.5315) --
  (0.0000,1.5708)}
\fill[blue!12] \htedge -- (0,0) -- cycle;
\begin{scope}[xscale=-1]
\fill[blue!12] \htedge -- (0,0) -- cycle;
\draw[blue!60!black,thick] \htedge;
\end{scope}
\fill[orange!20] \ltedge -- (1.36,1.5708) -- (1.36,0) -- cycle;
\draw[orange!62!black,thick] \ltedge;
\draw[blue!60!black,thick] \htedge;
\draw[->,thin] (-1.06,0) -- (1.48,0) node[right] {$a$};
\draw[->,thin] (0,0) -- (0,1.72) node[above] {$b$};
\draw[thin] (-.02,1.5708) -- (.02,1.5708);
\node[above left,inner sep=1.5pt] at (0,1.5708) {\scriptsize $\pi/2$};
\node[below] at (0,0) {\scriptsize $0$};
\node at (-.32,.36) {\footnotesize HT};
\node at (1.06,.65) {\footnotesize LT};
\draw[thin] (.8814,-.025) -- (.8814,.025);
\node[below,inner sep=2pt] at (.8814,0) {\scriptsize $z_c$};
\node at (.21,-.38) {$\lambda=1$};
\end{tikzpicture}\hspace{.04\linewidth}%
\begin{tikzpicture}[x=2.35cm,y=1.95cm,font=\small]
\def\htedge{(0.6094,0.0000) -- (0.6083,0.0393) -- (0.6052,0.0785) -- (0.6000,0.1178) --
  (0.5926,0.1571) -- (0.5830,0.1963) -- (0.5711,0.2356) -- (0.5567,0.2749) --
  (0.5398,0.3142) -- (0.5201,0.3534) -- (0.4974,0.3927) -- (0.4714,0.4320) --
  (0.4417,0.4712) -- (0.4078,0.5105) -- (0.3692,0.5498) -- (0.3250,0.5890) --
  (0.2744,0.6283) -- (0.2165,0.6676) -- (0.1507,0.7069) -- (0.0777,0.7461) --
  (0.0000,0.7854)}
\def\ltedge{(0.6094,0.0000) -- (0.6088,0.0393) -- (0.6069,0.0785) -- (0.6038,0.1178) --
  (0.5995,0.1571) -- (0.5940,0.1963) -- (0.5874,0.2356) -- (0.5795,0.2749) --
  (0.5706,0.3142) -- (0.5605,0.3534) -- (0.5494,0.3927) -- (0.5373,0.4320) --
  (0.5242,0.4712) -- (0.5102,0.5105) -- (0.4954,0.5498) -- (0.4798,0.5890) --
  (0.4636,0.6283) -- (0.4466,0.6676) -- (0.4292,0.7069) -- (0.4112,0.7461) --
  (0.3928,0.7854) -- (0.3740,0.8247) -- (0.3549,0.8639) -- (0.3356,0.9032) --
  (0.3161,0.9425) -- (0.3047,0.9654) -- (0.3250,0.9817) -- (0.3692,1.0210) --
  (0.4078,1.0603) -- (0.4417,1.0996) -- (0.4714,1.1388) -- (0.4974,1.1781) --
  (0.5201,1.2174) -- (0.5398,1.2566) -- (0.5567,1.2959) -- (0.5711,1.3352) --
  (0.5830,1.3744) -- (0.5926,1.4137) -- (0.6000,1.4530) -- (0.6052,1.4923) --
  (0.6083,1.5315) -- (0.6094,1.5708)}
\fill[blue!12] \htedge -- (0,0) -- cycle;
\begin{scope}[xscale=-1]
\fill[blue!12] \htedge -- (0,0) -- cycle;
\draw[blue!60!black,thick] \htedge;
\end{scope}
\fill[orange!20] \ltedge -- (1.36,1.5708) -- (1.36,0) -- cycle;
\draw[orange!62!black,thick] \ltedge;
\draw[blue!60!black,thick] \htedge;
\draw[->,thin] (-1.06,0) -- (1.48,0) node[right] {$a$};
\draw[->,thin] (0,0) -- (0,1.72) node[above] {$b$};
\draw[thin] (-.02,1.5708) -- (.02,1.5708);
\node[above left,inner sep=1.5pt] at (0,1.5708) {\scriptsize $\pi/2$};
\node[below] at (0,0) {\scriptsize $0$};
\node at (-.32,.36) {\footnotesize HT};
\node at (1.06,.65) {\footnotesize LT};
\draw[thin] (-.02,.7854) -- (.02,.7854);
\node[above left,inner sep=1.5pt] at (0,.7854) {\scriptsize $\pi/4$};
\draw[thin] (.6094,-.025) -- (.6094,.025);
\node[below,inner sep=2pt] at (.6094,0) {\scriptsize $z_c$};
\node at (.21,-.38) {$\lambda=2$};
\end{tikzpicture}
\caption{The physical temperature domains for $t=a+\ii b$, shown for
$0\le b\le\pi/2$. The shaded regions are given by
\eqref{geo:new:pullbacks}. At $\lambda=2$ the HT region ends at
$b=\pi/4$, while the LT boundary continues to larger heights.
Complex conjugation gives the corresponding regions below the real axis.}
\label{fig:profiles}
\end{figure}

\begin{lemma}[Regular points on each prescribed line]
\label{geo:new:slices}
For every fixed $\lambda>0$, $\lambda\ne1$, all but a locally
finite subset of each boundary in \eqref{geo:new:pullbacks}
are regular joint edges.  The edge coordinate has nonzero
derivative on the prescribed temperature line at every such point.
The selected prime phases are consequently dense in every
regular boundary arc and in the whole slice boundary.
\end{lemma}
\begin{proof}
Define the signed profiles by
\[
 R(b)=P_\lambda^{-1}(\cos b),\quad
 U(b)=Q_\lambda^{-1}(\cos(\lambda b)),\quad
 E_\lambda(b)=R(b)^2-U(b)^2.
\]
The signed profiles are real analytic on the whole real line.
At $b=Y_\lambda=\pi/(2\max(1,\lambda))$, exactly one of
$\cos b$ and $\cos(\lambda b)$ is zero and the other is positive.
As $P_\lambda(0)=Q_\lambda(0)=0$, $E_\lambda(Y_\lambda)\ne0$.
Its zeros are therefore locally finite.

Away from those contacts and the two HT tips, each boundary point
has nonzero real part and exactly one active inequality.
Proposition~\ref{geo:new:faces} supplies its regular edge chart.
On an $F_1$ face write
$r=e^{\epsilon\lambda t}\tanh(t/2)$, so $|r|=1$,
$h=(r+r^{-1})/2$ and $(\log r)'=\epsilon\lambda+1/\sinh t$.
For $t=a+ib$, the endpoint identity gives
\[
 \epsilon\Re(1/\sinh t)
  =\frac{\sinh a\cosh a\tanh(\lambda a)}{|\sinh t|^2}\ge0.
\]
Hence $|h'(t)|\ge\lambda\sqrt{1-h^2}$. Exchanging axes gives
$|h'(t)|\ge\sqrt{1-h^2}$ on an $F_2$ face, using
$r=e^{\epsilon t}\tanh(\lambda t/2)$. The free coefficient
therefore runs through an open interval on that line. Prime
phases are dense there, and deleting the locally finite contacts
and the tips leaves a dense subset of the whole slice boundary.
\end{proof}

On a regular HT $F_1$ face the endpoint is
$\epsilon=\operatorname{sign}u$; on an LT $F_1$ face it is
$\operatorname{sign}(\cos y)$.  Exchange coordinates on $F_2$.
Thus the left HT boundary of every unequal positive-ratio slice
has negative endpoint, and its right boundary has positive
endpoint.  A regular selected point has $t_0\ne0$.  The map
$(t,\lambda)\mapsto(z,w)=(t,\lambda t)$ has determinant $t_0$.
The determinant and the nonzero edge derivative give $B=B(h,\lambda)$
on a product polydisk by the holomorphic implicit-function theorem.
On a smaller polydisk, $|\lambda-1|$ and $|\Im B|$ have positive lower
bounds, the sign of $\Im B$ is fixed, and the physical factors are
nonzero. The larger polydisk supplies common Cauchy bounds for the
parameter family.

\subsection{The spectrum on a fixed-ratio line}\label{sec:slice-spectrum}

Write $\Sigma_\lambda=\{t:(t/2,\lambda t/2)\in\Sigma\}$. Since
$P_\lambda(z_c)=Q_\lambda(z_c)=1$, monotonicity gives
$|\Re t|\le z_c$ on $\Sigma_\lambda$. Near $t=z_c$ at height $b$,
the width between the two spectral edges is
\[
 \tfrac12|\lambda\coth(\lambda z_c)-\coth z_c|\, b^2+O(b^4).
\]
Indeed the edges have real parts $z_c-b^2/(2P'_\lambda(z_c))+O(b^4)$
and $z_c-\lambda^2 b^2/(2Q'_\lambda(z_c))+O(b^4)$.
For $h=\sinh z_c$ and $c=\cosh z_c$ the two derivatives are
$h(1+\lambda h)/c$ and $(1+\lambda h)/(hc)$. Their substitution
gives the displayed coefficient, positive for $\lambda\ne1$ by
strict increase of $v\coth v$ for $v>0$.

On the imaginary axis the spectral condition is
$\cos b\cos(\lambda b)=0$. Simultaneous zeros occur precisely when
$\lambda=r/s$ in lowest terms with both entries odd, and then
$b=(2j+1)\pi s/2$ with $j\in\Z$. The spectrum is invariant under
sign and conjugation, and $\Sigma_{1/\lambda}=\lambda\Sigma_\lambda$
by axis exchange. For rational $\lambda=r/s$, $\ii\pi s$ is a
period by the two incidence tests. For irrational $\lambda$ there
is no nonzero period. The strip bound forces every period to be
imaginary. The two progressions on the imaginary axis have
incommensurable steps, so a translate of one meets the other at
most once. A period would have to preserve both progressions.

For each of the two parities $\Sigma_\lambda$ is the closure of the
zeros of $A-S\cos(2\pi j/N)-T\cos(2\pi k/N)$ with $N=p$ or
$2p$, respectively, for odd primes $p$. For any representing
pair in $[-1,1]^2$, choose grid pairs converging to it. The points
$(j,k)=(0,0)$ and, in even order, $j+k=N/2$ may be omitted.
The corresponding entire functions converge locally uniformly to
$A-Sa_1-Ta_2$, which equals one at $t=0$. Rouch\'e's theorem on
small circles about any zero proves the assertion. Since $S,T$
cannot both vanish at a spectral point, the approximating pairs can
also be chosen off its representing affine equation. Thus
$\Sigma_\lambda$ has no isolated points.

At a regular negative HT endpoint choose the transfer axis so that
$a_2=-1$ and take $a_1=b_0=\cos(2\pi r/q)$, where $q$ is an odd
prime. Throughout the HT lens $\Re(T\overline S)>0$ except at zero,
as follows by expanding its two nonnegative terms
$\sinh a\,\sinh(\lambda a)\cos b\cos(\lambda b)$ and
$\cosh a\,\cosh(\lambda a)\sin b\sin(\lambda b)$. Thus $\sqrt B$
has its principal value, also on the regular boundary by continuity.
Set $D(t;a_1,a_2)=A-Sa_1-Ta_2$. At a selected endpoint $t_0$,
$D_t(t_0;b_0,-1)\ne0$ by Lemma~\ref{geo:new:slices}.
For odd multiples $n$ of $q$, $-\cos(\pi/n)$ is an adjacent
$n$-grid value. The implicit function theorem gives the displaced root
\[
 t_n=t_0+\frac{T(t_0)}{D_t(t_0;b_0,-1)}
                  \frac{\pi^2}{2n^2}+O(n^{-4}).
\]
For large $n$ the two directions remain independent and the representing
pair is strictly interior, so $t_n$ is an interior point of the spectrum.
At the limiting boundary point $t_0$, Theorem~\ref{neg:new:indicator}
will determine the growth of the Taylor coefficients of the full HT sum.

When $\Re t\ne0$, both $S$ and $T$ are nonzero. If they are collinear
at a spectral point, the representing segment cannot meet opposite
edges of the same coordinate: the endpoint identities would give
$\Re t=0$ or $\lambda\Re t=0$. Hence it meets edges of both
coordinates, including the case of a single corner. Thus $F_1=F_2=0$
and the product formula for $|p|$ gives $|p|=1$. Conversely, if
$T/S=r\in\R$ and $|p|=1$, write $S=|S|e^{\ii\theta}$. Then
$(A/S)^2=1+r^2+2|r|\cos(2\theta)$, so $A/S$ is real of modulus
at most $1+|r|$ and a representing pair exists. At unequal ratios
these points lie among the locally finite profile intersections of
Lemma~\ref{geo:new:slices}.

\subsection{Exceptional points and the isotropic covering}

\begin{lemma}[Inward deformation and componentwise continuation]
\label{geo:new:collar}
For either physical joint domain or either slice domain, if
$P\in\partial D$ and $U$ is a neighborhood of $P$, there is
a neighborhood $V\subset U$ of $P$ such that $D\cap V$ lies
in a single component of $D\cap U$.  Every component of
$D\cap U$ accumulating at $P$ contains $D\cap V$.
Consequently a dense set of local obstructions on the full domain side
excludes componentwise extension at every finite frontier point.
\end{lemma}
\begin{proof}
For HT use $H_s(Q)=(1-s)Q$.  For joint LT increase both real
parts by $s$; on an LT slice use $t\mapsto t+s$.
The domain and closure proofs show that these deformations
preserve $D$ and move every boundary point inside for $0<s<1$.
Choose a small fixed $s>0$ with $H_v(P)\in U$ for $0\leq v\leq s$,
and a ball about $H_s(P)$ contained in $D\cap U$.
Continuity uniformly for $v\in[0,s]$ gives a sufficiently small
$V$ for which all paths $H_v(Q)$, $Q\in D\cap V$, remain
in $D\cap U$ and end in that ball.  Join endpoints in the
ball to connect any two points of $D\cap V$. Every accumulating
component meets $D\cap V$, so it is the same component.

If an extension at $P$ agrees on an accumulating component,
it therefore agrees on $D\cap V$.  Choose a dense obstructing
point of $\partial D$ inside $V$ and restrict the proposed
extension to its neighborhood.  This contradicts its defining
obstruction.
\end{proof}

Consider a continuation path in an unramified Riemann domain over
the coupling space. As long as its projection lies in $D$, uniqueness
identifies the germ with the single-valued function on $D$. If the
projection leaves $D$, its compact image meets the finite boundary
at the first exit. A local biholomorphic chart there would extend the
function through that point on an accumulating component, contrary
to the preceding lemma.

\begin{lemma}[Disk and exterior coordinates]
\label{geo:new:cover}
At $\lambda=1$, put $s=\sinh t$.  The exact spectral preimage is
$\{|\sinh t|=1\}$, and
\[
 \Omega_{H,1}=\{|b|<\pi/2,\ |a|<\operatorname{arsinh}(\cos b)\},
 \qquad
 \Omega_{L,1}=\{a>\operatorname{arsinh}(|\cos b|)\}.
\]
The map $\sinh$ is a biholomorphism from $\Omega_{H,1}$ onto
$|s|<1$ and a universal covering from $\Omega_{L,1}$ onto
$|s|>1$, with deck translations $t\mapsto t+2\pi i k$.
\end{lemma}
\begin{proof}
Now $S=T=s$, $A=1+s^2$.  For $s\ne0$ the unsquared
spectral condition is $s+s^{-1}\in[-2,2]$, precisely $|s|=1$;
$s=0$ is nonspectral.  The profiles follow from
$P_1=Q_1=\sinh$.

The identity $|\sinh(a+ib)|^2=\sinh^2a+\sin^2b$
maps the HT lens into the disk and its boundary into the circle.
Equal hyperbolic sines require either
$t_1=t_2+2\pi i k$ or $t_1=-t_2+(2k+1)\pi i$.
In the central strip only the first alternative with $k=0$
is possible.  The derivative has no zero there.  The lens is
bounded, so its image is both open and relatively closed in
the disk, and contains zero.  It is the entire disk.

For the exterior put $\omega=e^t$.  The equation
$\omega-\omega^{-1}=2s$ has exactly one root with $|\omega|>1$
for $|s|>1$: the root moduli have product one, and a unit root
would give $s\in i[-1,1]$.  The outside root varies holomorphically,
using $\sqrt{s^2+1}=s\sqrt{1+s^{-2}}$ with the binomial branch.
Its image is
\[
 \{re^{ib}:r>\exp(\operatorname{arsinh}|\cos b|)\},
\]
by the same modulus identity.  This root map is a biholomorphism.
Its full exponential preimage is the simply connected LT epigraph,
so exponentiation is its universal covering and has the stated
deck group.
\end{proof}

The reduced LT susceptibility descends once its termwise invariance
under these deck translations has been proved in
Section~\ref{sec:physical}. After descent, an extension of either
descended function through a unit-circle point would compose with the
entire map $\sinh$ to extend the physical slice. This implication also
holds at the ramified boundary values $s=\pm i$. The physical factor
$\beta=t/(2J_x)$
is single valued on the physical temperature domain and nonzero
on its boundary: zero is HT interior and is outside the LT
closure.  It therefore preserves boundary extendability there;
in the LT exterior it remains a function on the covering.

\section{The full-lattice angular integral}\label{sec:physical}

We use two representations of the same site coefficient. In the
one-angle representation the sum over the lattice fixes the total
angle and leaves the product kernel $(1+Z)/(1-Z)$, whose poles will
determine the boundary behavior. The double-circle representation
exhibits the symmetry of the two lattice directions and gives absolute
convergence before the site sums are interchanged.

At positive noncritical couplings, use the form-factor expansion for
the two-spin correlation as written by Orrick, Nickel, Guttmann and Perk.
Their $s,s',\cot\alpha$ are $S,T,\sqrt{T/S}$, and their modulus is $p$
in HT and $p^{-1}$ in LT \cite[(1.2), (1.6), (2.9)]{ONGP}.
Their $x_i$ is the positive decaying root
$\rho_i=e^{-\gamma_i}$ \cite[(3.3), (3.14)--(3.16)]{ONGP}, where
\[
 B=T/S,\qquad C=A/S,\qquad \cosh\gamma_i=C-B\cos q_i .
\]
Let $Z=\prod_i\rho_i$, $d\lambda_N=\prod_{i=1}^N dq_i/(2\pi)$
and put
\[
 P_{ij}=B\frac{\sin^2((q_i-q_j)/2)}{\sinh^2((\gamma_i+\gamma_j)/2)},
 \qquad
 w_N(q)=\frac{B^{N/2}}{N!}\prod_i\frac1{\sinh\gamma_i}\prod_{i<j}P_{ij}.
\]
Here $P_{ij}$ is the square of the pair factor in
\cite[(3.19)--(3.20)]{ONGP}. The plus-state magnetization $M$ vanishes
in HT and satisfies $M^2=(1-p^{-2})^{1/4}$ in LT \cite[(2.2)]{ONGP}.
The plus-box interpretation and the homogeneous state used below
are justified in Section~\ref{sec:lattice-sum}.
Write $e_H=(1-p^2)^{1/4}p^{-1/2}$,
$e_L=(1-p^{-2})^{1/4}$, and let $\mathcal N_H,\mathcal N_L$ be the
positive odd and positive even indices respectively. For the
homogeneous zero-field Gibbs state $\mu$ in the site formula, setting
the particle fugacity to one in \cite[(4.1)--(4.2)]{ONGP} gives
\begin{equation}\label{eq:real-site}
 C(a,b)-M^2=e_\nu\sum_{N\in\mathcal N_\nu}
 \int_{\mathbb T^N} w_N(q)\,Z^{|a|}
                 \cos\!\bigl(b\textstyle\sum_i q_i\bigr)\,d\lambda_N,
 \qquad C(a,b)=\mu(\sigma_0\sigma_{(a,b)}).
\end{equation}
The LT zero-particle term is $M^2$, and $C(-a,-b)=C(a,b)$.
The site $(0,0)$ contributes $1-M^2$. In $w_N$ the one-particle and
pair factors give a total power $N/2+N(N-1)/2=N^2/2$ of $B$.
The finite-cylinder weight in \cite[(39)]{BL} has the same power.
With $t_x=\tanh K_x$ and $t_y=\tanh K_y$, its anisotropy ratio
$t_y(1-t_x^2)/(t_x(1-t_y^2))$ equals $T/S$.

For $q_N=-\sum_{i<N}q_i$ modulo $2\pi$, set
$d\mu_N=\prod_{i<N}dq_i/(2\pi)$ and define
\begin{equation}\label{eq:complete-angular}
 C_N(C,B)=\int_{\sum q_i=0} w_N(q)\frac{1+Z}{1-Z}\,d\mu_N .
\end{equation}
Summing the correlation in \eqref{eq:real-site} over the lattice gives
\begin{align}
 \mathcal X_H&=(1-p^2)^{1/4}p^{-1/2}
                    \sum_{N\ {\rm odd}} C_N(C,B),\label{eq:physical-formsH}\\
 \mathcal X_L&=(1-p^{-2})^{1/4}
                    \sum_{N\ge2,\ N\ {\rm even}} C_N(C,B)
                    \label{eq:physical-forms}
\end{align}
with the normalization of \cite[(1.8)--(1.10), (3.13)]{ONGP}.
The site sums and their Fourier evaluation are justified in
Section~\ref{sec:lattice-sum}.

\subsection{The two factors of an angular pair}

Put $z_i=e^{\ii q_i}$, $u_i=\rho_i$ and $H(v,w)=(v-w)/(1-vw)$.
Subtracting the dispersion equations gives
$(u_i-u_j)(1-u_i u_j)=-B(u_i u_j/z_i z_j)(z_i-z_j)(1-z_i z_j)$.
Consequently
\begin{equation}\label{eq:split-pair}
 P_{ij}=-\frac{Bu_i u_j}{z_i z_j}
        \left(\frac{z_i-z_j}{1-u_i u_j}\right)^2
       =H(z_i,z_j)H(u_i,u_j),
\end{equation}
where the first expression fills removable values in the second.

The two expressions in \eqref{eq:split-pair} have complementary uses.
The first displays a quadratic zero when angles meet and stays regular
at $z_i z_j=1$. The second puts the complete product in Cauchy
determinant form. Lemma~\ref{lem:analytic-det} bounds that product by
$C^N e^{-\kappa N^2}$ and allows the quadratic zeros on any fixed
block of labels to be retained in the integral.

\subsection{A symmetric site integral}

For $a,b\in\mathbb Z_{\ge0}$ and $D(v,w)=A-S(v+v^{-1})/2-T(w+w^{-1})/2$, put
\begin{equation}\label{eq:double-site}
 J_N(a,b;A,S,T)=\frac1{N!}\int
 \prod_{i<j} H(v_i,v_j)H(w_i,w_j)
 \prod_{i=1}^N \frac{v_i^a w_i^b}{D(v_i,w_i)}
      \frac{\dd v_i}{2\pi\ii v_i}\frac{\dd w_i}{2\pi\ii w_i}.
\end{equation}
All circles have the same radius $r<1$. Off $\Sigma$, $D$ has a
uniform gap on the unit tori on each compact parameter set. It keeps
this gap when all radii lie between $r$ and $1$ for $r$ sufficiently
close to one. The integral is independent of that choice of $r$
by Cauchy's theorem with the circles strictly inside the unit disk.
Swapping the two sets gives $J_N(a,b;A,S,T)=J_N(b,a;A,T,S)$.
For $S=T=1$ and even $N$ the double integral occurs in
\cite[Appendix~1, (7)--(8)]{TW}.

On the integration circles each $H$ is bounded and
$|1-w_iw_j|\ge 1-r^2$. Lemma~\ref{lem:analytic-det} with the
root values $w_i$ and angular values $v_i$ gives
\begin{equation}\label{eq:interior-site}
 |J_N(a,b;A,S,T)|\le\frac{C^N}{N!}e^{-\kappa N^2}r^{N(a+b)} .
\end{equation}
For real positive noncritical couplings $A>S+T$. The $v_i$ integral
has the sole interior pole $v_i=\rho_i$, with residue
$\rho_i^a/(S\sinh\gamma_i)$ in its one-body factor; $1/D$ cancels
the pole at zero. The roots have a uniform gap on the $w_i$ circles.
After taking the residues, \eqref{eq:split-pair} fills the apparent
reflected-pair poles as those circles expand to radius one.
Thus multiplying $J_N$ by $p^{N/2}$ gives the site integral in
\eqref{eq:real-site}, by reflection in the second coordinate.

Set $F_N=\sum_{a,b\in\Z}J_N(|a|,|b|;A,S,T)$. The parity of the
physical expansion gives integer powers in
\begin{align}
 \mathcal X_H&=(1-p^2)^{1/4}\sum_{N\ {\rm odd}}p^{(N-1)/2}F_N,
                  \label{eq:global-seriesH}\\
 \mathcal X_L&=(1-p^{-2})^{1/4}\sum_{N\ge2,\ N\ {\rm even}}p^{N/2}F_N.
                  \label{eq:global-series}
\end{align}
The integrals are holomorphic also when $ST=0$. Estimate
\eqref{eq:interior-site} on larger compact neighborhoods gives normal
convergence after every fixed mixed derivative.

\subsection{Identifying the state and summing over the lattice}\label{sec:lattice-sum}

Fix $K_x,K_y>0$ with $p\ne1$. To specify the real state in
\eqref{eq:real-site}, first send the length of a periodic rectangle
to infinity at fixed circumference $W$. Its positive transfer matrix
has a simple dominant Perron eigenvalue, so each local expectation
has a cylinder limit. Write $R_W=\{2\pi k/W:0\le k<W\}$ for the periodic
momenta and use $w_N$ from Section~\ref{sec:physical}, with $w_0=1$.
Equations (35)--(39) of \cite{BL} and the spin matrix elements of
\cite[Theorem~6.1 and Remark~6.2]{IL} give
\[
 C_W(a,b)=e_\nu\xi_{T,W}\,e^{-|a|/\Lambda_W}
 \sum_{N}^{(\nu,W)}
 \frac{e^{-N/\Lambda_W}}{W^N}
 \sum_{q\in R_W^N} w_N(q)\,
 e^{-\sum_i\eta_W(q_i)} Z^{|a|}\cos\!\left(b\sum_i q_i\right).
\]
Here $0\le N\le W$. The periodic zero mode changes occupation in HT,
giving the odd sector. LT uses the even sector including the vacuum.
At $a=0$ the same spectral sum follows by completeness of the row
eigenstates. The factor $e_\nu=|1-p^{-2}|^{1/4}$ is the bulk factor
in both phases.

Since $A^2-(S+T)^2=(1-p)^2$, we have $\gamma(q)\ge\delta=\gamma(0)>0$.
Let $\Delta_W$ be the sum over $R_W$ minus the sum over its half-mesh
translate. For a periodic function analytic on a common strip, Fourier
expansion gives $\Delta_W f=O(We^{-cW})$. Equations (18), (20) and (25)
of \cite{BL} apply such differences to $\gamma$, to
$\log(1-e^{-\gamma(q)-\gamma(r)})$ in $r$, and to
$\log\sinh((\gamma(q)+\gamma(r))/2)$ in both variables through
$\Delta_W^{(q)}\Delta_W^{(r)}$. The gap gives bounded analytic branches
on a smaller strip, so $\Lambda_W^{-1}\to0$, $\eta_W\to0$ uniformly
in momentum, and $\xi_{T,W}\to1$.
Also $\sinh^2(\gamma(q)/2)=\sinh^2(\delta/2)+B\sin^2(q/2)$,
so the addition formula gives $0\le P_{ij}\le1$. For each fixed $a$, including zero, the
normalized $N$-particle grid sum is bounded by $C_a C^N/N!$
uniformly in $W$. At fixed $N$ it tends to its integral by Riemann
summation. The factorial bound permits passage to the limit in the
particle sum. The plane two-spin function is the right-hand side of
\eqref{eq:real-site}, with the additional vacuum term $e_L$ in LT.

To identify the boundary condition, fix a square $\Lambda_R$ containing
the two spins. In a periodic rectangle large enough to embed the square
and its neighbors, delete the bonds from the square to its complement.
The second Griffiths inequality gives the free-square correlation as a
lower bound for the periodic one. Pinning all exterior spins by positive
fields and taking the fields to infinity gives the plus-square
correlation as an upper bound. Both comparisons use only nonnegative
bonds and fields \cite{KS}. First take the length limit, then
the circumference limit. The same two bounds hold for the plane value.

The free and plus squares converge on local observables to homogeneous
Gibbs states \cite[Theorem~3.17 and Sec.~6.3]{FV}. For free squares
the spin products increase under the
addition of bonds, and for plus squares increasing local observables
decrease under enlargement. Their finite linear spans contain all local
functions. Translated squares give the same limits by inclusion;
the Gibbs identities pass to the limit on exterior cylinder events
and extend by the monotone class theorem.
Apply Raoufi's theorem \cite[Theorem~1, arXiv version]{Raoufi} with
the translation group of $\Z^2$. The lattice is amenable, and the two
positive nearest-neighbor couplings give a symmetric, translation-invariant,
summable and irreducible interaction. Every translation-invariant
zero-field Gibbs state is therefore a mixture
$\theta\mu_++(1-\theta)\mu_-$ of the plus and minus states,
$0\le\theta\le1$. Spin reversal leaves
$\sigma_0\sigma_x$ invariant. In particular, the free and plus limits in
the two bounds agree, and the plane value is
$C(x)=\mathbb E_+(\sigma_0\sigma_x)$ at every displacement.

To identify the constant to subtract in LT, let $m_R\downarrow m_+$
be the plus-box magnetizations at the origin. Conditional on the spins
outside $\Lambda_R$, ferromagnetic order gives
$g_R=\mathbb E_+[\sigma_0\mid\sigma_{\Lambda_R^c}]\le m_R$.
Since $\mathbb E_+g_R=m_+$, for $x\notin\Lambda_R$ we have
\[
 |C(x)-m_+^2|
 =|\mathbb E_+[\sigma_x(g_R-m_+)]|
 \le \|g_R-m_+\|_1
 =2\mathbb E_+[(g_R-m_+)_+]\le 2(m_R-m_+).
\]
Thus $C(x)\to m_+^2$ as $|x|\to\infty$. Along the transfer axis,
the $N$-particle term for $N\ge1$ is bounded by
$C^N e^{-N|a|\delta}/N!$, since $P_{ij}\le1$ and $\gamma\ge\delta$.
Only the vacuum can survive this limit. It is absent in HT and has
weight $(1-p^{-2})^{1/4}$ in LT. Hence $m_+=M$, the nonnegative
square root of the limiting pair value. The mixture above has one-site
mean $(2\theta-1)M$. The connected two-spin function of the plus
state in \eqref{eq:defL} is $C(x)-M^2$, including at $x=0$.
In HT the ordered states $\mu_-\le\mu_+$ have the same one-site means.
For any local $f$ supported on $V$, apply the order to the two
increasing functions $L\sum_{x\in V}\sigma_x\pm f$, with $L$ large,
to obtain $\mu_-(f)=\mu_+(f)$. Boundary comparison places every
zero-field Gibbs state between these two limits, giving uniqueness.

In \eqref{eq:interior-site}, each $N\ge1$ contributes the factor
$r^{N(|a|+|b|)}$, $0<r<1$, with a summable bound for the remaining
factors. Thus $|C(a,b)-M^2|\le C'r^{|a|+|b|}$ and the two site sums
and the particle sum converge absolutely.
At fixed $N$ sum first in $a$, obtaining
$(1+Z)/(1-Z)$. Summation in $b$ evaluates at zero the absolutely
convergent Fourier series of the density of the total angle. This
density at $\theta$ is the integral over $q_1,\ldots,q_{N-1}$ with
$q_N=\theta-\sum_{i<N}q_i$ and measure
$\prod_{i<N}dq_i/(2\pi)$. At zero it is exactly the integral in
\eqref{eq:complete-angular}, proving \eqref{eq:physical-formsH}--\eqref{eq:physical-forms}.
Equality on a real rectangle fixes the physical germ by the one-variable identity
theorem in each coordinate. Locally where $ST\ne0$, \eqref{eq:complete-angular} uses the
compatible $\sqrt B=\sqrt p/S$ with the corresponding HT factor
in \eqref{eq:physical-formsH}.

\subsection{Isotropic normalization and low-temperature descent}

At $z=w=t$ put $s=\sinh t$. Then $B=1$ and $C=s+s^{-1}$.
Define the single-variable coefficient on $|\zeta|>1$ by
\begin{equation}
 \begin{gathered}
 C_N(\zeta)=\frac1{N!}\int_{\sum q_i=0\ (2\pi)}
 \frac{1+Z}{1-Z}\prod_i\frac1{\sinh\gamma_i}
 \prod_{i<j}\frac{\sin^2((q_i-q_j)/2)}
                  {\sinh^2((\gamma_i+\gamma_j)/2)}
                  \prod_{i<N}\frac{\dd q_i}{2\pi},\\
 \cosh\gamma_i=\zeta+\zeta^{-1}-\cos q_i .
 \end{gathered}
 \label{eq:iso-coefficient}
\end{equation}
Choose each root $\rho_i=e^{-\gamma_i}$ with $|\rho_i|<1$.
On both positive real phases the roots and one-particle factors agree
with \cite[(3.17)--(3.18)]{ONGP}. The image
$\zeta+\zeta^{-1}$ avoids $[-2,2]$ on $|\zeta|>1$, so this
definition is single valued there and agrees with the complete
physical coefficient on either real phase. For these isotropic
functions we also write $\mathcal X_H(s)=X_H(s)$ and
$\mathcal X_L(s)=X_L(s)$. Equations
\eqref{eq:physical-formsH}--\eqref{eq:physical-forms} give
\begin{align}
 X_H(s)&=(1-s^4)^{1/4}s^{-1}
                   \sum_{N\ge1,\ N\ {\rm odd}}C_N(1/s),
                   \label{eq:iso-physicalH}\\
 X_L(s)&=(1-s^{-4})^{1/4}
                   \sum_{N\ge2,\ N\ {\rm even}}C_N(s).
 \label{eq:iso-physical}
\end{align}
The branches are the binomial ones. The summable bound on the angular
integrals gives normal convergence on compact subsets of each physical domain.

Under $t\mapsto t+2\pi i$, the quantities $S,T,A,p$, their canonical
roots and the integer-power coefficients in \eqref{eq:global-series}
are unchanged. The reduced LT sum is therefore invariant term by
term and descends under the covering of Lemma~\ref{geo:new:cover}.
The factor $\beta=t/(2J_x)$ remains on the temperature cover.

For $|\zeta|$ sufficiently large, the canonical root satisfies
$|\rho|\le C/|\zeta|$, the one-body factor is at most
$C/|\zeta|$, and every complete pair is at most $C/|\zeta|^2$.
The product kernel is uniformly bounded. Enlarging $C$ once gives
$|C_N(\zeta)|\le (C/|\zeta|)^{N^2}/N!$.
This supplies normal convergence also at $1/\zeta=0$.
At $\zeta=\infty$, direct expansion gives
$C_N(\zeta)=O(\zeta^{-N^2})$ for each fixed $N$ and
$C_1(\zeta)=1/(\zeta+\zeta^{-1}-2)$.
The joint construction is holomorphic at $s=0$; its Taylor
coefficients can be taken termwise on a sufficiently small disk.
Thus
\[
 X_H(s)=\frac{(1-s^4)^{1/4}}{(1-s)^2}+O(s^8),\qquad
 X_H(0)=1,\qquad
 X_L(s)=\frac1{4s^4}+O(s^{-6})\quad(s\to\infty).
\]
For even $N$, shifting every angle by $\pi$ and changing every
root's sign gives $C_N(-\zeta)=C_N(\zeta)$; conjugation follows
from the real germ. This justifies the even powers in the LT
expansion and will transfer its boundary obstructions between
quadrants. The LT leading coefficient follows already at $N=2$ from
$\tfrac12\int_0^{2\pi}\sin^2q\,\dd q/(2\pi)=1/4$.
For $N=1$ the root equation gives
$F_1=2\rho_1/[S(1-\rho_1)^2]=1/(A-T-S)$ by continuation. At $p=0$ the higher HT
terms vanish. On a decoupled axis this agrees with the independent
chains, which give
$\mathcal X_H(K_x,0)=\sum_{m\in\Z}\tanh(K_x)^{|m|}
=e^{2K_x}$ on the real axis and then by analytic continuation.
This decoupled restriction extends to an entire function.

\subsection{Response to the magnetic field}
Finite-volume differentiation with respect to the external field $H$
gives $\chi=\beta\mathcal X$. To pass this identity to the
specified infinite-volume state, we compare finite plus boxes using
field monotonicity. The GHS inequality for arbitrary
nonnegative interactions and site fields \cite[Theorem 1.5]{CGN}
says that a two-spin covariance decreases when any nonnegative
field increases. Pin the spins outside a smaller plus box with
fields tending to $+\infty$ and then release them to the fields
of a larger plus box. Covariances increase, so their nonnegative
sums increase to the finite connected sum just constructed.
Concavity in a uniform positive field gives
\[
 m_V(H)-m_V(0)\le H m'_V(0)\le\beta H\mathcal X.
\]
Taking the plus-box limit gives the same upper bound for the upper
right difference quotient at zero.
For the reverse inequality turn on the field only on a finite set
$E$. This is a bounded local change of measure, with derivative
$\beta\sum_{v\in E}\operatorname{Cov}_{+,0}(\sigma_0,\sigma_v)$.
Ferromagnetic monotonicity bounds this magnetization by the
uniform-field one, with equality at $H=0$. Increase $E$ to the
lattice. Thus $m_+'(0+)=L=\beta\mathcal X$, where $m_+(H)$ is the
limiting plus-box magnetization. For each fixed signed field the plus-box
means decrease under box exhaustion. Condition the larger box outside
the smaller one and compare its boundary spins with all plus. The means
are bounded, so the limits exist for either sign of $H$. In HT,
$m_+(0)=0$. Let $m_E(H)$
denote the plus-state magnetization with field $H$ only on $E$.
For $H<0$, spin reversal takes plus to minus boundary, and boundary
and field monotonicity give
\[
 -m_+(-H)=m_-(H)\le m_+(H)\le m_E(H).
\]
Here $m_E(0)=0$. Dividing by $H<0$ places $m_+(H)/H$ between
$m_E(H)/H$ and $m_+(-H)/(-H)$. At fixed $E$, as $H\uparrow0$ the
two bounds tend respectively to
$L_E=\beta\sum_{v\in E}\operatorname{Cov}_{+,0}(\sigma_0,\sigma_v)$
and $L$. The covariances are summable, so $L_E\to L$ as the
finite sets exhaust the lattice. This gives $m_+'(0-)=L$ in HT.
In LT the response is the plus-phase right derivative.
On a physical temperature slice, $\beta=t/(2J_x)$.

\section{Collision estimates at noncollinear edges}
\label{edge:new:section}

At a noncollinear edge only one angular endpoint can have a transfer
root of modulus one. Thus a pole of $(1+Z)/(1-Z)$ requires every
angle to approach that endpoint. In a tail beginning at $n$ we keep
the quadratic pair zeros among $n$ labels for every $N\ge n$.
They control the pole, and the other labels give a summable bound in $N$.

Let $I\Subset(-1,1)$ be a compact interval, let
$\mathcal P\Subset\mathcal P^+$ be parameter polydisks, and suppose
$B(h,\eta)$ is bounded and holomorphic on a fixed neighborhood of
$I\times\overline{\mathcal P^+}$.  Fix $\sigma\in\{1,-1\}$ and assume
$\sigma\Im B(b,\eta)\ge\beta>0$ for $b\in I$ and
$\eta\in\mathcal P^+$.  Put $q_0=0$ or $\pi$ according as
$\sigma=1$ or $-1$, and write
\[
 W(h,q)=h+B(h)(\sigma-\cos q),\qquad
 \gamma(h,q)=\operatorname{arcosh}W(h,q),\qquad
 \gamma(b,q_0)=\ii\arccos b.
\]
On the physical side $h=b+\ii y$, $y>0$, write $\rho=e^{-\gamma}$ and
$Z=\prod_i\rho_i$.  The complete coefficient is
\[
 C_N(h)=\frac1{N!}\int_{\sum q_i=0\ (2\pi)}G_N(h,q)
              \frac{1+Z}{1-Z}\prod_{i<N}\frac{\dd q_i}{2\pi},
\quad
 G_N=B^{N^2/2}\prod_i\frac1{\sinh\gamma_i}
       \prod_{i<l}\frac{\sin^2((q_i-q_l)/2)}
       {\sinh^2((\gamma_i+\gamma_l)/2)}.
\]
All powers and branches are those fixed by the physical continuation
in Section~\ref{sec:physical}.

\begin{lemma}[A retained collision block]\label{edge:new:gaussian}
For each fixed integer $\ell\ge0$ let
$V_\ell=\prod_{a<b\le\ell}\sin^2((q_a-q_b)/2)$, with an empty
product equal to one.  There are $\kappa>0$ and common neighborhoods
such that $G_N=V_\ell A_{N,\ell}$, where the quotient is holomorphic
after its apparent coincidence singularities are filled, and
\[
 |\partial_h^j A_{N,\ell}|
 \le C_{\ell,j}\exp\{-\kappa N^2+C_\ell N\log(N+1)\},
 \qquad N\ge\ell.
\]
The bound is uniform in the real angles, in $b\in I$, and in the
larger parameter polydisk.  Every fixed additional parameter derivative
satisfies the same bound on $\mathcal P$.
\end{lemma}
\begin{proof}
On the compact branch $\Im\rho\le-d<0$ and $|\rho|\le1$.
Thus $1-\rho_i\rho_l$ and the one-body denominators are separated
from zero on a common complex neighborhood of the angular torus
and parameter set. The divided pair in \eqref{eq:split-pair} is uniformly bounded
there, including its anisotropy factor $B$. Apply
Lemma~\ref{lem:analytic-det} to the complete pair product, retaining
the $\ell$ labels. With $z_i=e^{\ii q_i}$, each retained sine square equals
$-(z_i-z_j)^2/(4z_i z_j)$, and $z_i z_j$ stays in a compact annulus.
The remaining one-body factors, including
$B^{N/2}$, cost at most $C^N$.

Cauchy's formula on the larger parameter set gives the same estimate
for the fixed derivatives, including at coincident angles.
\end{proof}

To estimate the product kernel we expand it in powers $Z^L$.
The two indices play different roles: $N$ counts particles, while
differentiation of $Z^L$ costs a power of $L$. The threshold in the next
theorem is the condition for summing those powers at the boundary.

\begin{theorem}[Tail derivatives at a noncollinear edge]
\label{edge:new:budget}
Fix a first particle number $n\ge2$ and an integer $J\ge0$ with
$2J<n^2-3$. For $N\ge n$ of the same parity and $0\le j\le J$,
\[
 \sup_{b\in I,\,0\le y\le y_0,\,\eta\in\mathcal P}
 |\partial_h^j\partial_\eta^\alpha C_N(b+\ii y,\eta)|
 \le\frac{C_{n,J,\alpha}N^J}{N!}
       e^{-\kappa N^2+C_nN\log(N+1)}.
\]
The boundary values are continuous for every $b\in I$, and the complete
tail and its derivative series converge uniformly on the closed
half-neighborhood. Each lower coefficient is
holomorphic through every subarc on which its endpoint resonance is
absent.  Consequently deleting the finite set
\[
 \{b\in I:N\arccos b\in2\pi\mathbb Z
             \text{ for some }1\le N<n,\ N\equiv n\pmod2\}
\]
gives continuous jets through $J$ for the complete parity sum.
On a smaller closed collar let $j$ be the greatest integer with
$2j<n^2-3$. The order-$j$ derivative of the tail has modulus $O(\sqrt r)$ for even $n$
and $O(r\log(e/r))$ for odd $n$, where $r$ is distance in $h$.
Its lower derivatives are Lipschitz there. For $\sigma=-1$ in odd
parity the complete sum has continuous jets of every finite order
throughout $I$.
\end{theorem}
\begin{proof}
Write $q_i=q_0+x_i$ with $-\pi\le x_i\le\pi$. The compact branch
has bounded derivatives and
\[
 \Im W=y+\sigma\Im B(h)(1-\cos x_i)
       =\sinh(\Re\gamma_i)\sin(\Im\gamma_i).
\]
Hence $\Re\gamma_i\ge c(y+x_i^2)$. In the open collar expand
$(1+Z)/(1-Z)=1+2\sum_{L\ge1} Z^L$ and let $U_{L,N}$
denote the integral with factor $Z^L$, including $1/N!$.
For $L=0$ the integral extends to a fixed parameter disk with
the bound of Lemma~\ref{edge:new:gaussian}.
For $L\ge1$ retain the pair zeros on the first $n$ labels.
Lemma~\ref{edge:new:gaussian} bounds the divided numerator on a common
complex neighborhood, uniformly in the auxiliary parameters. With $n$
fixed, decreasing $\kappa$ absorbs the factor $\exp(C_n N\log(N+1))$
in its bound.
On the plane of fixed total momentum the Gaussian width is
$L^{-1/2}$ in each of the $N-1$ independent angles. The squared
differences on the retained block have degree $n(n-1)$. The power
of $L$ after $j$ derivatives is therefore
\[
    j-\alpha_{N,n},\qquad
    \alpha_{N,n}=\tfrac12\{N-1+n(n-1)\}.
\]
Proposition~\ref{p:transfer} gives this estimate with its constants
and the additional winding factor in \eqref{eq:edge-transfer}, taking
$\vartheta=0$ and $d_N=\dist(Nq_0,2\pi\Z)$. Its largest power in the
tail occurs at $N=n$. Summability in $L$ requires
$j-(n^2-1)/2<-1$, exactly the strict inequality in the theorem.
The Gaussian bound in $N$ permits summation over the particle index.
Cauchy's formula on the larger polydisk also permits every fixed
$\partial_\eta^\alpha$.

At the last admissible $j$ the worst power is $-3/2$ for even $n$
and $-2$ for odd $n$. For two points a distance $r$ apart, use the
$(j+1)$st derivative over the segment for $L\le1/r$ and the $j$th
derivative at the two endpoints for $L>1/r$. The resulting sums give
$O(\sqrt r)$ and $O(r\log(e/r))$, respectively. At lower orders one
more derivative is bounded. Uniform limits along horizontal segments
identify the tangential derivatives of the traces.

For each fixed lower index a pole at the endpoint requires all
$x_i=0$ and $N\arccos b\in2\pi\Z$. Else the compact contour has a
gap on a parameter disk. At the negative endpoint in odd parity
$d_N=\pi$, so $Q\ge\pi^2/N$ and
$\Re\sum_i\gamma_i\ge c(Ny+\pi^2/N)$.
A perturbation of $h$ by $c_1(y+N^{-2})$ keeps this positive,
since the sum changes by at most $CN|\Delta h|$. The kernel is then
$O(N)$. Cauchy's formula bounds its contribution after $j$ derivatives
by $j!(CN^2)^j CN e^{-\kappa'N^2}$, summably in odd $N$.
This proves the assertions on the entire negative arc.
\end{proof}

At a first finite resonance of particle number $m$, the higher tail
of the same parity begins at $m+2$. Theorem~\ref{edge:new:budget}
controls its derivative of order $J$ whenever $2J<(m+2)^2-3$. At a
collinear edge the same range of derivative orders is available.

\section{The collinear collar from lattice Fourier coefficients}
\label{iso:new:section}

At isotropy an interval of real angles has transfer roots of modulus
one. The estimate concentrated at a single endpoint in
Section~\ref{edge:new:section} no longer applies. We return to the
site expansion and sum neighboring lattice directions on a common
contour. Their Fourier factors form a Fej\'er kernel in the total
angle. This reduces the cost of a shell of radius $A$ from order $A$
directions to order $\sqrt A$ at fixed particle number.

For $\sigma=\pm1$ put $a_+=0$, $a_-=\pi$, and write
\[
 H_N^\sigma=\{\theta\in(\R/2\pi\mathbb Z)^N:
                    \textstyle\sum_i\theta_i=a_\sigma\},\qquad
 d\mu_N=\prod_{i<N}\frac{d\theta_i}{2\pi}.
\]
Eliminating the last coordinate gives $d\mu_N$ as hypersurface measure
divided by $\sqrt N(2\pi)^{N-1}$. For $\Im E>0$
choose $\rho_i=e^{-\gamma_i}$ by $|\rho_i|<1$ and
$\cosh\gamma_i=E-\cos\theta_i$.  Define
\begin{equation}\label{iso:new:F}
 \mathcal F_N^\sigma(E)=\frac1{N!}\int_{H_N^\sigma}
 \frac{1+\sigma Z}{1-\sigma Z}
 \prod_i\frac1{\sinh\gamma_i}\prod_{i<l}P_{il}\,d\mu_N,
 \quad Z=\prod_i\rho_i,
 \quad P_{il}=\frac{\sin^2((\theta_i-\theta_l)/2)}
                       {\sinh^2((\gamma_i+\gamma_l)/2)}.
\end{equation}
The same sign appears in the momentum constraint and the product
kernel. The physical coefficient uses $\sigma=+$, and $\sigma=-$
implements the dispersion reflection for odd orders.

\begin{theorem}[Tail derivatives at an isotropic edge]\label{iso:new:budget}
Let $K\Subset(0,2)$ be a compact interval, fix an integer $n\ge2$,
and let $j_*$ be the greatest integer satisfying $2j_*<n^2-3$.
There exist $y_0,\kappa>0$ such that for either sign, every $N\ge n$
and $0\le j\le j_*$, the derivative $\partial_E^j\mathcal F_N^\sigma$
extends continuously to $K+\ii[0,y_0]$ and satisfies
\begin{equation}\label{iso:new:majorant}
 \sup_{E\in K+\ii[0,y_0]}|\partial_E^j\mathcal F_N^\sigma(E)|
       \le \frac{C_j^N}{N!}e^{-\kappa N^2}.
\end{equation}
The constants may depend on $K,n,j$. For the sum over $N\ge n$,
or its subseries of either parity, the derivative of order $j_*$
has modulus of continuity
\[
  O(h^{1/2})\quad(n\ \text{even}),\qquad
  O\bigl(h\log(e/h)\bigr)\quad(n\ \text{odd})
\]
on smaller closed collars, with $h$ the distance between two points.
Every lower derivative is Lipschitz there. The same statements hold
for compact intervals in $(-2,0)$ by the signed reflection
\eqref{eq:iso-reflection}.
\end{theorem}

\subsection{The two lattice coordinates}\label{sec:site-saddle}

Put $\gamma=\ii\phi$ and $z=e^{\ii q}$. For $A\in\Z_{\ge0}$ and $B\in\Z$ let
\[
 I_N(A,B;E)=\frac1{N!}\int_{\T^N}
  \prod_{i<j}P_{ij}\prod_i
  e^{\ii(Bq_i-A\phi_i)}\frac{\dd q_i}{2\pi\sinh\gamma_i}.
\]
Reflection of all angles gives $I_N(A,-B)=I_N(A,B)$.
The residue calculation in \eqref{eq:double-site} with spectral
parameters $(E,1,1)$ gives $I_N(A,B)=J_N(A,|B|;E,1,1)$,
first for real $E>2$ and then on the slit plane. The two circles
therefore give $I_N(A,B)=I_N(B,A)$ for $A,B\in\Z_{\ge0}$ in both parities.

Expanding the geometric kernel of \eqref{iso:new:F} in the first
lattice coordinate and evaluating the Fourier series of the total
angle at $a_\sigma$ in the second gives
$\mathcal F_N^\sigma=\sum_{a,B\in\Z}\sigma^{a+B}I_N(|a|,B)$.
Both lattice sums converge absolutely by \eqref{eq:interior-site}
for $(E,1,1)$.
Group sites by $A=\max(|a|,|B|)$. Reflections and axis exchange give
\begin{equation}\label{eq:signed-shell}
 \mathcal F_N^\sigma=I_N(0,0)+8\sum_{A\ge1}\sigma^A S_{A,N}^\sigma,
 \qquad S_{A,N}^\sigma=\sum_{B=0}^A{}'\,\sigma^B I_N(A,B).
\end{equation}
The prime gives half weight to $B=0,A$, whose symmetry orbits have
four sites each. Every interior orbit has eight.

\subsection{Angular contours and the sum over lattice directions}\label{sec:direction-sum}

Fix $x\in(0,2)$, put $b=\arccos(x-1)$, and set
$g(r)=\arccos(x-\cos r)$ on $(-b,b)$. On the upper boundary
the physical lift there is $\phi=g$. We have
\[
 g'=-\sin r/\sin g,\qquad
 g''=-x(1-\cos r\cos g)/\sin^3g<0 .
\]
Let $f$ be odd and $2\pi$-periodic, equal to $r$ on $[0,b]$ and
linear from $b$ to $0$ on $[b,\pi]$. It has unique extrema at $\pm b$.

\begin{lemma}[Decay on the angular contour]\label{lem:site-contour}
Let $c$ range in a compact subinterval of $(-b,b)$. At $E=x+\ii y$
write $q=r+\ii v(f(r)-f(c))$, $-\pi\le r\le\pi$.
For $0\le v\le v_0$ and $0\le y\le y_0$ the lifted angle satisfies
\begin{equation}\label{eq:site-phase}
 \Im(g'(c)q-\phi)\ge a\bigl(y+v(r-c)^2\bigr).
\end{equation}
For $v+y>0$ the one-body and pair denominators do not vanish in the
homotopy. At $v=v_0$ they have uniform gaps on a complex neighborhood
of the graph and the parameter values. The constants are locally
uniform in $x$ for centers a positive distance from the endpoints.
\end{lemma}
\begin{proof}
Put $h=f(r)-f(c)$ and $W=E-\cos q$. We first estimate the phase
in the interior of the oscillatory interval. Choose $\rho>0$ smaller
than the distance of every center to the endpoints. For
$|r|\le b-\rho$ one has $h=r-c$, and the inverse cosine through
$g(r)$ is analytic on a common neighborhood. At $y=0$ the Taylor
coefficients are real, so
\[
 \Im(g'(c)q-\phi)
   =v(r-c)\bigl(g'(c)-g'(r)\bigr)+O(v^3|r-c|^3).
\]
The lower bound for $-g''$ on this interval gives a lower bound
$a_1v(r-c)^2$ for small $v$. The derivative of the left side with
respect to $y$ is $\Re(1/\sin\phi)$, bounded below by a positive
constant on a smaller neighborhood.

Near either endpoint $\sin r\,h\ge\delta>0$, since the two factors
have the same sign there and the centers stay away from $\pm b$.
Consequently
\[
 \Im W=y+\sin r\,\sinh(vh)\ge y+\delta v .
\]
For $y+v>0$ the lift from the upper $W$ half-plane has
$G=-\Im\phi>0$. As $W\to1$,
\[
 \frac{\Im W}{G}=\sin(\Re\phi)\frac{\sinh G}{G}\longrightarrow0 .
\]
Thus $G\ge M(y+\delta v)$ for any prescribed $M$ on sufficiently
small endpoint neighborhoods. Choose $M$ first, so that
$G+v g'(c)h$ dominates the right side of \eqref{eq:site-phase}.
This is possible since $|g'(c)h|$ and $(r-c)^2$ are bounded.
Choose $\rho$ so that these neighborhoods cover
$\bigl||r|-b\bigr|\le\rho$, and then reduce $v_0,y_0$ in both
estimates. On the remaining exterior set $|r|\ge b+\rho$, $G$ has
a positive lower bound already at $y=v=0$. The lifts agree on
overlaps by continuation from $y>0$, $v=0$.

It remains to control the roots in pairs. At $y=v=0$ the exterior
roots have modulus less than one and the unit roots have arguments
in $[-b,0]$. Since $b<\pi$, the product of two roots can be one
only when both equal $1$. This requires both angles to be at
endpoints. In the two endpoint neighborhoods the bound on $G$ puts
both roots strictly inside the unit disk for $y+v>0$. On the compact
set of pairs with at least one angle outside these neighborhoods,
the gap at $y=v=0$ persists by continuity. This includes coincident
angles and hence also excludes zeros of
$\sinh\gamma_i=(\rho_i^{-1}-\rho_i)/2$.

Now fix the final height $v_0>0$. The dispersion equation has a
simple root at every point of the final graph, including $y=0$.
A finite cover of the one-angle parameter set gives analytic roots
on disks of a common radius in $E$ and $q$. A finite cover of the
two-angle set keeps $|1-\rho_i\rho_j|$ bounded below when both
angles and the energy vary on smaller disks. These choices involve
at most two angles at a time and are independent of $N$. They hold
uniformly for $x$ in a compact interval once the distance of the
centers to $\pm b(x)$ is bounded below.
\end{proof}

\paragraph{A single lattice direction.}
Fix $x\in K$, $A\ge1$ and $0\le B\le A$. The equation
$g'(c)=B/A$ has its solution in $[-\arccos(x/2),0]$, a positive
distance from both endpoints uniformly on $K$. At $y>0$ move all
angles simultaneously along the graphs of Lemma~\ref{lem:site-contour}
with this $c$. The holomorphic volume form is closed throughout
the deformation. On partitioning at the corners of $f$, the
integrals on the common faces cancel in pairs, as do those on
opposite faces of the periodic box. Thus the integral is unchanged.

Put $V_c=\sum_i(r_i-c)^2$. On the final graph the product of the
Fourier and transfer factors satisfies
\[
 \left|\prod_i e^{\ii(Bq_i-A\phi_i)}\right|
 \le \exp\{-aA(Ny+v_0V_c)\}.
\]
For each $E_0=x+\ii y$ keep this graph fixed on the disk
$|E'-E_0|<\epsilon/(1+A)$, with $\epsilon$ smaller than the common
radius in the lemma. The lower bound on $|\sin\phi|$ controls
$\partial_E\phi=-1/\sin\phi$, so the cost of moving the energy in
the disk is at most $e^{C\epsilon}$ per angle. The fixed graph gives
a holomorphic integral there. At $y=0$ it agrees with the physical
integral on a short vertical segment above $x$ and hence on the
upper part of the disk.

Retain the pairs on the first $n$ labels in Lemma~\ref{lem:analytic-det}.
The one-body factors and contour derivatives are bounded, and
$|e^{\ii q_i}-e^{\ii q_l}|\le C|r_i-r_l|$ on the common Lipschitz
graph. Write $\Delta_n(r)=\prod_{1\le i<l\le n}(r_i-r_l)$.
The absolute density, including $1/N!$, is bounded on the disk by
\[
 \frac{C_n^N}{N!}e^{-\kappa N^2}
     e^{-a' A(Ny+V_c)}\Delta_n(r)^2 .
\]
Substituting $r_i=c+A^{-1/2}u_i$ and extending to $\R^N$ gives
\[
 \int_{[-\pi,\pi]^N}e^{-a' A V_c}\Delta_n(r)^2\,\dd r
   \le C_n^N A^{-d},\qquad d=\frac{N+n(n-1)}2 .
\]
Indeed the polynomial in the scaled integral involves only the
first $n$ variables. The same power of $A$ holds with half the
Gaussian exponent, a fact we use in summing the directions.

\Needspace{8\baselineskip}
\begin{lemma}[Summation on a lattice shell]\label{lem:shell-sum}
Fix $K$ and $n$ as in Theorem~\ref{iso:new:budget}. For $x\in K$,
$0\le y\le y_0$, $A\ge1$, $N\ge n$ and each fixed integer $j\ge0$,
\begin{equation}\label{eq:iso-shell-est}
 |\partial_E^j S_{A,N}^\sigma(x+\ii y)|
 \le\frac{C_{n,j}^N}{N!}e^{-\kappa N^2}
     A^{j-[N-1+n(n-1)]/2}e^{-a'Ay}.
\end{equation}
\end{lemma}
\begin{proof}
A separate estimate for each direction would cost a factor of order
$A$. For $|B-m|\le\lceil\sqrt A\rceil$ the saddle points differ by
$O(A^{-1/2})$ since $|g''|$ is bounded below on their interval.
Grouping directions at this scale reduces the cost to $O((N+1)\sqrt A)$.

Put $L=\lceil\sqrt A\rceil$, $w_L(b)=(1-|b|/L)_+$. Use
$\sum_{k\in\Z}w_L(B-kL)=1$ in \eqref{eq:signed-shell}. At most four groups
have supports meeting an endpoint of $[0,A]$. Together they cost at most $CL$ times the single-site
bound, including the half weights at the endpoints.

For each remaining nonempty group put $m=kL$ and choose
$g'(c_m)=m/A$. Deform all its terms to the contour for $c_m$.
This is possible for each $B$ in the group since the denominators
are independent of $B$. Factoring out the central exponential and
$\sigma^m$ leaves the trigonometric polynomial
\[
 W_L(T)=\sum_{b\in\Z} w_L(b)e^{\ii bT}
       =\frac1L\left(\frac{\sin(LT/2)}{\sin(T/2)}\right)^2,
 \qquad T=a_\sigma+\sum_i q_i .
\]
Put $d_T=\dist(\Re T,2\pi\Z)$. The finite sum gives
$|W_L(T)|\le L e^{L|\Im T|}$. The quotient gives the complementary
bound $C e^{L|\Im T|}/(L d_T^2)$ when $d_T>0$, since
$|\sin(T/2)|^2=\sin^2(\Re T/2)+\sinh^2(\Im T/2)$. Hence
\[
 |W_L(T)|\le \frac{CL e^{L|\Im T|}}{(1+L d_T)^2}.
\]

Write $U=\sum_i|r_i-c_m|$, $V=V_{c_m}$ and
$D_m=\dist(Nc_m+a_\sigma,2\pi\Z)$. The graph gives
$|\Im T|\le C U$ and the triangle inequality gives
$1+LD_m\le(1+LU)(1+L d_T)$. Since $U^2\le NV$ and $L^2\le4A$,
\[
 CLU+2\log(1+LU)\le \tfrac12 a' A V+C' N .
\]
The reserved half of the Gaussian therefore absorbs both factors.
After integration the bound for the group is the single-site
bound, with a larger $C_n$, times $L/(1+LD_m)^2$.

It remains to count the centers near a multiple of $2\pi$.
Consecutive $c_m$ are separated by at least $c_1 L/A$ by the
upper bound on $|g''|$ on their interval. Assign $Nc_m+a_\sigma$
to its nearest multiple $2\pi l$. Only $O(N+1)$ multiples occur.
For each $l$ the numbers $L(Nc_m+a_\sigma-2\pi l)$ are separated
by at least $c_1NL^2/A\ge c_1$. Each unit interval thus contains
a bounded number of them. Summing $(1+|u|)^{-2}$ over these
numbers gives a bound independent of $l$, and consequently
\[
 \sum_m\frac{L}{(1+LD_m)^2}\le C(N+1)L .
\]
Combining $L\le2\sqrt A$ with $A^{-d}$ gives
$A^{-(N-1+n(n-1))/2}$. The estimates hold on the same energy disk
for every group. Cauchy's estimate costs $O_j(A^j)$ on half this
disk. Absorbing $N+1$ into $C_{n,j}^N$ proves the bound.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{iso:new:budget}]
At the origin take $c=0$ on a fixed energy disk. This gives the same
particle bound without the shell factor. For $A\ge1$ the exponent
of $A$ in \eqref{eq:iso-shell-est} is $j-\alpha_{N,n}$, exactly
the exponent of the transfer power in \eqref{eq:edge-transfer}.
It is largest at $N=n$, where
\[
 j-\alpha_{n,n}=j-\frac{n^2-1}{2}<-1
 \quad\Longleftrightarrow\quad 2j<n^2-3 .
\]
Summing first in $A$ gives \eqref{iso:new:majorant}. Uniform
convergence in $N$ then gives continuous derivatives up to the cut.
For the highest admissible $j$ the worst exponent is $-3/2$ in even
order and $-2$ in odd order. For a displacement of length $h$, apply
Lemma~\ref{lem:shell-sum} at order $j+1$ along the segment for
$A\le h^{-1}$ and at order $j$ at the endpoints for $A>h^{-1}$.
The two sums are those in Proposition~\ref{p:transfer}, giving the
stated moduli. Each lower derivative is Lipschitz by the bound at the next order.
Reflection by \eqref{eq:iso-reflection} gives the negative intervals.
\end{proof}

\subsection{The complement of the finite collision charts}\label{sec:finite-shift}

At fixed $N\ge2$, constant branch configurations and regular constant
resonances can occur only at the respective values
\begin{equation}\label{iso:new:exceptions}
 1+\cos\frac{2\pi l+a_\sigma}{N},\qquad
 \cos\frac{2\pi l+a_\sigma}{N}+
 \cos\frac{2\pi k+a_\sigma}{N},\qquad 0\le l,k<N .
\end{equation}
Suppose $x$ is not one of the branch values. Write $\mathcal R$ for
the finite set of angles $q_0\in(-b,b)$ for which
\[
            Nq_0\equiv Ng(q_0)\equiv a_\sigma\pmod{2\pi}.
\]
For $q_0\in\mathcal R$ choose real lifts $r_i=q_0+u_i$ near the
constant tuple. The constraint is $\sum_i u_i=0$ in this chart.
The local periods in Section~\ref{iso:new:radial:section} will be
evaluated in the real coordinates $u_1,\ldots,u_{N-1}$.

\begin{lemma}[Deformation with fixed real collision charts]\label{lem:fixed-charts}
Fix $N\ge2$ and $\sigma$. If $x\in(0,2)$ avoids the first set
in \eqref{iso:new:exceptions}, then near $x$, for $\Im E>0$,
$\mathcal F_N^\sigma(E)$ is the sum of a function holomorphic
across $x$ and one local integral for each $q_0\in\mathcal R$.
Each local integral is the original density in \eqref{iso:new:F}
on the real chart, with a smooth cutoff equal to one near its center.
All charts have the orientation of the first $N-1$ angles.
\end{lemma}
\begin{proof}
Use $r_1,\ldots,r_{N-1}$ as oriented coordinates on $H_N^\sigma$,
so $r_N=a_\sigma-\sum_{i<N}r_i$ modulo $2\pi$. Set
\[
 c(r)=\frac1N\sum_i f(r_i),\qquad
 q_i(r,v)=r_i+\ii v\bigl(f(r_i)-c(r)\bigr).
\]
The maximum $b$ of $f$ is attained only at $b$, and its minimum only
at $-b$. If $c(r)=\pm b$, all the angles would equal that endpoint,
contrary to the exclusion of the branch values. Compactness gives
$|c(r)|\le b-\delta$ for some $\delta>0$ at this fixed $N$.

First take $v$ constant on the torus and increase it from $0$ to
$v_0$ in Lemma~\ref{lem:site-contour}. The displacements sum to
zero, so $e^{\ii\sum q_i}=\sigma$, and the real parts recover the
original tuple. Summing \eqref{eq:site-phase} with the common slope
$g'(c(r))$ cancels the terms involving $\Im q_i$. Thus at $E=x+\ii y$,
\[
 -\log|Z|=-\sum_i\Im\phi_i
 \ge a\left(Ny+v\sum_i(r_i-c(r))^2\right).
\]
For $y>0$ this excludes the zeros of $1-\sigma Z$ throughout
the homotopy. Lemma~\ref{lem:site-contour} excludes the one-body
and pair zeros. At $y=0$ and $v>0$ a zero of $1-\sigma Z$ requires
$r_i=c(r)$ for every $i$. The signed constraint and the phase
of $Z$ then give exactly the two congruences defining $\mathcal R$.

On the lifted constraint the integrand, with differential
$\dd q_1\wedge\cdots\wedge\dd q_{N-1}$, is a closed holomorphic
form of top degree wherever these denominators are nonzero.
Partition the real torus at the corners of $f$ and the seams
of the angular coordinates, including those of $r_N$. Apply
Stokes' theorem to the prism swept out by each cell at $y>0$.
Across a common face the parametrizations agree modulo periods
and have identical tangential derivatives. The continued roots
agree there as well, since their continuations start on the
same sheet. The two pullbacks thus coincide and their induced
boundary orientations are opposite. Opposite faces of the
parameter box cancel by periodicity. The remaining two faces
give the integral at $v_0$ minus the original integral.

We now return a neighborhood of each collision to the real torus.
Choose disjoint charts as above, small enough that all the lifts
lie in $(-b,b)$. There $c(r)=q_0$ and $q_i=q_0+(1+\ii v)u_i$.
Write $R=(\sum_i u_i^2)^{1/2}$. Take a smooth function
$0\le\chi\le1$ of $R$, equal to one for $R\le R_0$ and zero
for $R\ge R_1$, with $0<R_0<R_1$ inside the chart. In this chart
replace $v_0$ by
\[
             v_\tau(r)=v_0(1-\tau\chi(R)),\qquad 0\le\tau\le1 .
\]
For $y>0$ the same estimates apply pointwise since the height
is common to all the angles of the tuple. The boundary of the
chart stays fixed. The time derivative there is zero, so the
pullback of the form to the lateral face vanishes. A second
application of Stokes' theorem leaves the integral unchanged.
Figure~\ref{fig:real-charts} shows the two real cores in a
three-particle example.

The change of height affects the Jacobian in the transition
annulus. In the independent coordinates put $u'=(u_1,\ldots,u_{N-1})$
and $v=v_1(R)$. Since $R$ is homogeneous of degree one in $u'$,
the determinant of the rank-one perturbation is
\[
 \det\left[(1+\ii v)\delta_{ij}
          +\ii u_i\,\partial_{u_j}v\right]_{i,j<N}
   =(1+\ii v)^{N-2}\bigl(1+\ii v+\ii Rv_1'(R)\bigr).
\]
It is bounded for the fixed chart and equals one on the real core.

At $y=0$ the one-body and pair gaps persist even where $v_1=0$,
since these charts lie strictly inside the oscillatory interval.
On the punctured real chart strict concavity gives
\[
        \sum_i g(q_0+u_i)<Ng(q_0),\qquad \sum_i u_i=0 .
\]
Shrink the chart so the difference is less than $2\pi$ in
absolute value. Thus the product phase cannot return to
$a_\sigma$ away from the center when $v_1=0$. Where $v_1>0$
the bound for $-\log|Z|$ already excludes a pole off the center.
Compactness now gives a common positive lower bound for all
denominators on the closed transition annuli.

On the resulting cycle choose a separate smooth weight for each
center, supported in $R<R_0$ and equal to one near the center. On these supports $q_i=q_0+u_i$,
so the volume form is $\dd u_1\wedge\cdots\wedge\dd u_{N-1}$
at every center. On the support of the complementary weight the
gaps persist by compactness on an energy disk about $x$. Keeping
the parametrization and weights fixed gives a holomorphic integral
on that disk. The decomposition agrees with the physical integral
at $E=x+\ii y$ for small $y>0$ and hence throughout the upper
half-disk by the identity theorem.
\end{proof}

For example, take $N=3$, $\sigma=-1$ and $x=1$. The possible
branch values are $0$ and $3/2$. Here $b=\pi/2$ and the two
centers have $q_0=\pm\pi/3$ and $g(q_0)=\pi/3$. The dependent
angle $r_3=\pi-r_1-r_2$ changes lift by $2\pi$ across the
diagonal $r_1+r_2=0$, where $f(-\pi)=f(\pi)=0$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=latex,
  subdivision/.style={line width=.38pt,black!48},
  boundary/.style={line width=.72pt},
  flow/.style={->,line width=.85pt},
  accent/.style={blue!50!black,line width=.95pt}]
  \begin{scope}[x=1.29cm,y=1.29cm]
    \fill[black!5] (-2,-2) rectangle (2,2);
    \foreach \a in {-1,1} {
      \draw[subdivision] (\a,-2)--(\a,2) (-2,\a)--(2,\a);
      \draw[subdivision] (-\a,{2*\a})--({2*\a},-\a)
                          (\a,{2*\a})--({2*\a},\a);
    }
    \draw[boundary,densely dashed] (-2,2)--(2,-2);
    \draw[boundary] (-2,-2) rectangle (2,2);
    \foreach \a in {-2,2} {
      \draw[flow] (-.62,\a)--(-.11,\a);
      \draw[flow] (\a,-.69)--(\a,-.36);
      \draw[flow] (\a,-.49)--(\a,-.16);
    }
    \draw[flow,accent] (-.29,.17)--(.17,-.29);
    \draw[flow,accent] (.29,-.17)--(-.17,.29);
    \foreach \a in {-1,1} {
      \begin{scope}[shift={({2*\a/3},{2*\a/3})},rotate=-45]
        \filldraw[accent,fill=blue!20!white]
             (0,0) ellipse [x radius=.32,y radius=.184752];
        \filldraw[fill=white,draw=black,line width=.48pt]
             (0,0) ellipse [x radius=.16,y radius=.092376];
        \fill (0,0) circle [radius=1.2pt];
      \end{scope}
    }
    \node at (.28,.36) {$P_+$};
    \node at (-.28,-.36) {$P_-$};
    \foreach \a/\tick in {-2/{-\pi},-1/{-b},1/b,2/\pi} {
      \node[below] at (\a,-2) {$\tick$};
      \node[left] at (-2,\a) {$\tick$};
    }
    \node[right] at (2.1,-2) {$r_1$};
    \node[above] at (-2,2.07) {$r_2$};
    \node at (0,-2.68) {(a) The signed constraint torus};
  \end{scope}
  \begin{scope}[shift={(4.45cm,-1.75cm)},x=1cm,y=1cm]
    \fill[blue!12!white] (2,0) rectangle (4,3);
    \draw[subdivision] (2,0)--(2,3) (4,0)--(4,3);
    \draw[->,boundary] (-.18,0)--(6.12,0) node[right] {$R$};
    \draw[->,boundary] (0,-.13)--(0,3.85) node[above] {$v$};
    \draw[densely dashed] (0,3)--(4,3);
    \draw[accent,line width=1.25pt]
        (0,0)--(2,0) .. controls (3.18,0) and (2.82,3) .. (4,3)--(5.76,3);
    \draw[flow] (1,2.58)--(1,1.20);
    \draw[flow] (2.76,2.58)--(2.76,1.03);
    \node[left] at (0,3) {$v_0$};
    \node[below left] at (0,0) {$0$};
    \node[below] at (2,0) {$R_0$};
    \node[below] at (4,0) {$R_1$};
    \node at (1,.67) {real core};
    \node at (3.12,3.40) {before flattening};
    \node at (4.86,1.85) {$v_1(R)$};
    \draw[thin] (4.33,1.93)--(3.23,2.24);
    \node at (3,-1.707) {(b) Local deformation at either center};
  \end{scope}
\end{tikzpicture}
\caption{Real collision charts for $N=3$, $\sigma=-1$, $x=1$.
In (a), $P_\pm=(\pm\pi/3,\pm\pi/3)$ in the independent angles.
Thin lines mark $r_i=\pm b$ for all three angles. Matching arrows
identify opposite sides. The opposing arrows along the dashed seam
indicate the two induced orientations. The shaded rings represent the
transition regions $R_0<R<R_1$. In (b) the height multiplying
$\ii u_i$ decreases from $v_0$ to zero in the core and remains
unchanged outside the ring.}
\label{fig:real-charts}
\end{figure}

If $\mathcal R$ is empty the lemma continues the entire coefficient
across $x$. For $N=1$ the two signed coefficients are $1/(E-2)$
and $1/(E+2)$.

Define the lower-half-plane branch by complex conjugation of the
real germ. On these two branches the coefficient identities
\[
 \mathcal F_N^\sigma(-E)=(-1)^N
                         \mathcal F_N^{(-1)^N\sigma}(E)
\]
follow by replacing $\theta_i$ by $\theta_i+\pi$ and $\rho_i$ by
$-\rho_i$. Each pair is unchanged, every one-body factor
changes sign, and both products acquire $(-1)^N$.
Equivalently, using only values with $\Im E>0$,
\begin{equation}\label{eq:iso-reflection}
 \mathcal F_N^\sigma(E)=(-1)^N
 \overline{\mathcal F_N^{(-1)^N\sigma}(-\overline E)}.
\end{equation}
For odd $N$ the signed identities transport the estimates to negative
dispersion by changing the sign in both the constraint and the kernel.

\begin{corollary}[Complete finite jets]\label{iso:new:jets}
For each $r\ge0$ and either parity, choose $m\ge2$ in that parity
with $2(r+1)<(m+2)^2-3$. On a compact interval in $(0,2)$ avoiding
\eqref{iso:new:exceptions} for the chosen parity through $N=m$, the complete parity sum has continuous
derivatives through order $r+1$ from its physical side. Its derivatives
through order $r$ are Lipschitz on smaller closed collars. The reflected
statement in $(-2,0)$ uses the exceptions for the sign in
\eqref{eq:iso-reflection}. The corresponding physical factors
$(1-\zeta^{-4})^{1/4}$ and
$\zeta(1-\zeta^{-4})^{1/4}$, and the noncritical map
$E=\zeta+\zeta^{-1}$, preserve this conclusion.
\end{corollary}
\begin{proof}
With first tail index $m+2$, Theorem~\ref{iso:new:budget} gives
uniform convergence through order $r+1$ on the closed collar.

The finitely many lower coefficients extend holomorphically across
the interval. Integration along a segment gives the Lipschitz bounds.
Passing to the uniform boundary limit in
\[
 F^{(j)}(x'+iy)-F^{(j)}(x+iy)
   =\int_x^{x'}F^{(j+1)}(u+iy)\,du
\]
identifies tangential derivatives of the traces. The chain and product
rules give the same regularity in the physical coordinate.
\end{proof}

\section{Constrained periods and noncollinear boundary singularities}
\label{sec:period}

At a positive endpoint a single constant configuration is responsible
for the first singular particle coefficient. Its contribution is a
local Cauchy integral on the plane of fixed total angle. We compute it
in the original $n-1$ independent angular coordinates to retain both
the phase and the magnitude of its coefficient. The scalar evaluation
is Lemma~\ref{lem:local-period}. The higher particle orders are
already controlled by Theorem~\ref{edge:new:budget}.

\subsection{A nonzero finite collision period}

In the positive endpoint chart of Section~\ref{edge:new:section},
fix an odd prime $p$, $1\le r\le(p-1)/2$, and set
\[
 \phi=2\pi r/p,\quad b=\cos\phi,\quad
 h=b+u,\quad B_0=B(b),\quad \Im B_0>0.
\]
Along a transverse curve, $B=B(b+u)$ is holomorphic in $u$. Let $n=p$
for the odd sum and $n=2p$ for the nonzero-even sum; write
$a_n=(n^2-1)/2$, $k=\lfloor a_n\rfloor$ and
$\nu=k+1-a_n$, so $\nu=1$ or $1/2$ respectively. The Gaussian
factor $P_n=\prod_{j=1}^{n-1}(j!/2^j)$ is as in Appendix~\ref{app:forms}.

\begin{proposition}[Full-tail noncancellation at a positive edge]
\label{prop:positive-edge}
For the complete coefficient $C_n$ and $u=i\epsilon$,
$\epsilon\downarrow0$,
\begin{equation}
 \lim u^\nu\partial_u^k C_n(b+u)=L_{n,B},\qquad
 L_{n,B}=
 \frac{2^{1-a_n}i^{1-n^2}(-1)^k\sqrt{B_0}\,P_n
         n^{a_n-3/2}\Gamma(\nu)}
      {\pi^{(n-1)/2}\sin^{2a_n}\phi}\ne0.
 \label{eq:positive-L}
\end{equation}
Here $u^{1/2}=e^{i\pi/4}\sqrt\epsilon$. For odd $n$, $\sqrt{B_0}$
is the local branch in the physical coefficient. For even
$n$, it is the beta-period branch with $\arg B_0\in(0,\pi)$,
equivalently $e^{i\pi/4}\sqrt{-iB_0}$ with the right-half-plane
square root. The even-particle coefficient has an integer power of
$B$. The beta period fixes the branch of the half-power in the leading
term.
All lower retained coefficients are
holomorphic near the boundary point; all higher coefficients together
have a bounded $k$th derivative. Consequently the full physical sum
is nonextendable on every such nonramified transverse curve.
The estimates and leading limit are locally uniform on the stipulated
compact holomorphic parameter families for a fixed selected phase.
\end{proposition}
\begin{proof}
On the real boundary, $|Z|=1$ is possible only when all angles
equal the endpoint zero. Its product resonance is $N\phi\in2\pi\Z$.
Thus $n$ is the first index of the retained parity and no lower
coefficient has a denominator zero. The canonical roots give a
holomorphic neighborhood for each of those finitely many coefficients.

Near the unique equality point use $q_n=-\sum_{i<n}q_i$,
$Q=\sum q_i^2$ and $\Delta=\Delta_n(q)$. The expansion is
\[
 \gamma(q)=i\phi-\frac{i}{\sin\phi}
              (u+B_0q^2/2)+O(|u|^2+|u|q^2+q^4).
\]
Take $D=i\sin\phi\,(\sum\gamma_i-in\phi)$. Its leading terms are
$n u+\tfrac12 B_0 Q$. Each pair has an exact double diagonal zero.
After removal of $\Delta^2$, multiplication
of the integrand by $D$ fills the simple pole of the product kernel
and gives a symmetric analytic amplitude with central value
\[
 A_0=\frac{2i^{1-n^2} B_0^{n^2/2}}
 {n!(2\pi)^{n-1}2^{n(n-1)}\sin^{n^2-1}\phi}.
\]
In Lemma~\ref{lem:local-period} take $(d,h,\tau)=(n,B_0/2,i)$.
Both coefficients $ni,B_0/2$ lie in the open upper half-plane.
Its formula gives \eqref{eq:positive-L} after multiplication by
$u^\nu$. For odd $n$, the square root of $B_0$ comes from
$B_0^{n^2/2}$. For even $n$, the beta period continued in the upper
half-plane gives the stated root. Away from this chart the denominator
has a fixed gap for the first coefficient.

The first higher particle number of the same parity is $n+2$. Since
$2k\le n^2-1<(n+2)^2-3$, Theorem~\ref{edge:new:budget}, applied
with first index $n+2$ and $J=k$, bounds the $k$th derivative of
$\sum_{\ell\ge1} C_{n+2\ell}(b+u)$ on the closed physical collar.
The same local integral at lower derivative orders is bounded
in even parity and at most logarithmic in odd parity. Multiplication
by the physical prefactor therefore multiplies the leading coefficient
by the nonzero boundary value of that prefactor. A nonramified curve
uses $u$ as a local coordinate and has the same conclusion.

For compact holomorphic parameter families, reserve a larger polydisk
on which the
strict imaginary margin, branch gaps and nonzero physical factors
persist. All estimates above then have common constants. Cauchy's
formula in the auxiliary parameters gives every fixed mixed estimate.
For each family member the nonzero value in \eqref{eq:positive-L}
is the leading coefficient for the transverse derivative $\partial_u^k$.
\end{proof}

\subsection{The other orientations and the remaining odd edge}

In a regular edge chart, the physical side satisfies
$\operatorname{sign}(\Im h)=\operatorname{sign}(\sigma\Im B)$.
If this is negative, conjugate the chart and curve, using the real
physical germ; the conjugated holomorphic curve is
$\widetilde B(h)=\overline{B(\overline h)}$. This reduces to the
upper physical side.
At a negative endpoint with even $N$, write $q_i=\pi+x_i$.
Then $\sum q_i\equiv\sum x_i\pmod{2\pi}$ and
$h+B(-1-\cos q_i)=h+(-B)(1-\cos x_i)$. This is the positive
endpoint dispersion with parameter $-B$, whose imaginary part is
positive in the upper-side chart. Also $N^2/2$ is an even integer, so
$B^{N^2/2}=(-B)^{N^2/2}$ exactly. Proposition~\ref{prop:positive-edge}
therefore proves the negative even obstruction with its full phase.
For odd $N$ the shift gives $\sum x_i\equiv\pi\pmod{2\pi}$.
Thus the common endpoint $x_i=0$ is unavailable at every finite index.
Section~\ref{neg:new:section} proves the full-sum obstruction from the
growth of the boundary jets.

\section{First resonances and sharp radial asymptotics}
\label{iso:new:radial:section}

On the isotropic families below the first resonant coefficient has
four singular configurations. Evaluating just one of them gives the
physical amplitude only after their phases have been compared. We
first identify all four using the angular grid, then evaluate their
periods with the same choice of radial coordinate. The tail bound
allows the resulting amplitude to pass to the full sum.

Let $p\ge11$ be prime, choose distinct
$a,b\in\{1,\ldots,(p-1)/2\}$, and set
\[
 \alpha=2\pi a/p,\quad\beta=2\pi b/p,\quad
 E_*=\cos\alpha+\cos\beta=2\cos\theta,\quad
                            \zeta_*=e^{i\theta},\quad0<\theta<\pi.
\]
For the even family require $\alpha,\beta\in(0,\pi/2)$ and
put $n=2p$.  For the odd family require both angles in
$(0,\pi/2)$ or both in $(\pi/2,\pi)$, and put $n=p$.
Write $C_N(\zeta)=\mathcal F_N^+(\zeta+\zeta^{-1})$.

\begin{lemma}[The first equality resonance]\label{iso:new:radial:arithmetic}
The first order of the specified parity satisfying
$E_*=\cos(2\pi l/N)+\cos(2\pi q/N)$ is $n$.
At that order the unordered cosine pair is uniquely
$\{\cos\alpha,\cos\beta\}$, so the constrained angular
coefficient has exactly four resonant equality points.
No endpoint equality is resonant at any order.  The even
family is dense in the upper-right exterior unit arc; the
two odd families are dense in both upper exterior quadrants.
\end{lemma}
\begin{proof}
Put $\omega=e^{2\pi i/p}$, $d=(p-1)/2$,
$u_j=\omega^j+\omega^{-j}$.
In the real cyclotomic field of degree $d$ the conjugates of each
$u_j$ sum to $-1$. Thus the algebraic integer $v=u_a+u_b$ has
trace $-2$, so it is nonzero and has a negative conjugate. If all
conjugates were negative, their product would have modulus at most
$(2/d)^d<1$ by the arithmetic--geometric mean inequality, whereas
its norm is a nonzero integer. Hence $v$ has both signs among its
conjugates and is irrational.

If $p\nmid N$, choose an exponent giving a different conjugate
of $v$. The Chinese remainder theorem lifts it modulo $pN$ to an
exponent congruent to one modulo $N$. The resulting automorphism
fixes every $N$th root and moves $v=2E_*$. This excludes every
smaller index of the prescribed parity.

The sign change excludes both $1+\cos r$ and $-1+\cos r$ for
any root-of-unity angle $r$. At index $p$ or $2p$ the remaining
cosines belong to $\{\pm u_j/2\}$. The $u_j$, $1\le j\le d$,
are rationally independent: a relation lifts to a polynomial of
degree at most $p-1$ with zero constant term divisible by
$1+X+\cdots+X^{p-1}$. Matching coefficients gives the unique
unordered pair, with constant configurations at $\pm\alpha,\pm\beta$.
Finally, two distinct adjacent prime-grid angles can approach
any chosen angle in either half interval.  Their averaged
cosines prove the stated density.
\end{proof}

Set
\[
 a_n=\frac{n^2-1}{2},\quad k=\lfloor a_n\rfloor,\quad
 \nu=k+1-a_n,\quad H=E_*(1-\cos\alpha\cos\beta),\quad
 P_n=\prod_{j=1}^{n-1}\frac{j!}{2^j}.
\]
Thus $\nu=1/2$ in the even family and $\nu=1$ in the odd
family. With $d\mu_n=(2\pi)^{1-n}\dd q_1\cdots\dd q_{n-1}$, the four
resonant configurations have the same nonzero amplitude
\begin{equation}\label{iso:new:radial:L}
 L_*=
 \frac{i^{-n^2}(-1)^k\Gamma(\nu)P_n n^{a_n-3/2}
          (\sin\theta)^{a_n-1}e^{-ik\theta}}
      {\pi^{(n-1)/2}(-iH)^{a_n}}.
\end{equation}
For even $n$, the last power has $\arg(-iH)=-\pi/2$.
For odd $n=p$, $a_n=k$ is divisible by four, so the
same formula applies to either sign of $H$.

\begin{proposition}[A sharp first-particle period]\label{iso:new:radial:first}
Along $\zeta_\epsilon=(1+\epsilon)\zeta_*$,
\[
 C_n^{(k)}(\zeta_\epsilon)=4L_*\epsilon^{-\nu}
       +\begin{cases}O(1),&n\text{ even},\\
                  O(1+|\log\epsilon|),&n\text{ odd}.
         \end{cases}
\]
Every fixed derivative of each smaller coefficient of that
parity, and of the complement of the four first-order
charts, is bounded.  Below order $k$, the first coefficient
has bounded derivatives in the even case, while the odd case
has bounded derivatives through $k-2$ and a logarithmic
$(k-1)$st derivative.
\end{proposition}
\begin{proof}
Put $z=\zeta/\zeta_*-1$, so
$E=E_*+2\ii\sin\theta\,z+O(z^2)$. The exterior radial approach
$z=\epsilon>0$ lies on the upper side in $E$. At $E_*>0$,
Lemma~\ref{iso:new:radial:arithmetic} excludes all branch values,
and Lemma~\ref{lem:fixed-charts} leaves precisely the four real
charts at order $n$. The complement and every smaller coefficient
of this parity extend holomorphically. When $E_*<0$ the particle
number is odd. Equation~\eqref{eq:iso-reflection} gives the same
decomposition at $-E_*$ with the negative sign in both the momentum
constraint and the product kernel. Translating the angles back by
$\pi$ and conjugating recovers the real charts for the original
coefficient. We compute on the upper side at $E_*$ in either case.

At the center $q_0=-\alpha$ put $q_i=q_0+u_i$ with $\sum_i u_i=0$,
and let $Q_2=\sum_i u_i^2$. The physical lift satisfies
$\gamma_i=\ii\beta$ at the center. From $\cos q+\cos\phi=E$ one gets
$\phi_q=\sin\alpha/\sin\beta$ and
$\phi_{qq}=-H/\sin^3\beta$. The constraint cancels the linear term.
The denominator $D=1-Z$ has expansion
\[
 D=d z+hQ_2+O(|z|^2+|z|Q_2+|u|^3),\qquad
 d=\frac{2n\sin\theta}{\sin\beta},\qquad
 h=-\frac{\ii H}{2\sin^3\beta}.
\]
The mixed term of degree one in $u$ vanishes for the same reason
as the linear term. Since $d>0$ and $h$ is nonzero imaginary,
$|d\epsilon+hQ_2|\ge c(\epsilon+Q_2)$ on the radial approach.
The remainder is $o(\epsilon+Q_2)$. Shrinking the charts gives the
same bound for $D$ with a smaller constant, common to the four
centers at this fixed resonance.

In each chart translation by $q_0$ pulls the angular measure back
to $(2\pi)^{1-n}\dd u_1\cdots\dd u_{n-1}$, with the same orientation.
The product numerator is two, each one-body term is
$(\ii\sin\beta)^{-1}$ and each pair divided by $(u_i-u_l)^2$
contributes $1/[4(\ii\sin\beta)^2]$ at $-\alpha$. The analytic
amplitude after removing $\Delta_n^2$ therefore has central value
\[
 A_0=\frac{2\ii^{-n^2}}
 {n!(2\pi)^{n-1}2^{n(n-1)}\sin^{n^2}\beta}.
\]
At $+\alpha$ the sign of $\phi_q$ changes, but its contribution
vanishes on the constraint. The quadratic term and $A_0$ are unchanged.

Apply Lemma~\ref{lem:local-period} with $\tau=1$. Since $k-\nu=a_n-1$,
the coefficient of $\epsilon^{-\nu}$ in the $k$th $\zeta$ derivative from
either of these charts is
\[
  \zeta_*^{-k}(-1)^k A_0 G_n\, d^{a_n-1}h^{-a_n}\Gamma(\nu).
\]
Inserting \eqref{eq:shared-G} cancels the powers of $\sin\beta$ and
of $2$, respectively, by
\[
 -n^2-(a_n-1)+3a_n=0,\qquad
 2a_n-(n-1)-n(n-1)=0 .
\]
This gives \eqref{iso:new:radial:L}. Its only dependence on the
two angles is through $E_*$ and $H$, both symmetric. Exchanging
$\alpha$ and $\beta$ gives the same complex coefficient at the
other two centers, hence the factor four. The error and the
lower-derivative bounds follow from the same lemma on each of
these four charts.
\end{proof}

To pass from the coefficient to the full susceptibility, restore the
physical factors on the upper exterior ray:
\[
 p_L(\zeta)=(1-\zeta^{-4})^{1/4},\quad
 p_H(\zeta)=\zeta(1-\zeta^{-4})^{1/4},\qquad
 \mathcal A_\eta=4\zeta_*^k p_\eta(\zeta_*)L_*\ne0.
\]
Let $g_L(\epsilon)=\mathcal X_L((1+\epsilon)\zeta_*)$
and $g_H(\epsilon)=\mathcal X_H(((1+\epsilon)\zeta_*)^{-1})$.

\begin{theorem}[Sharp radial remainders for the reduced susceptibility]
\label{iso:new:radial:full}
On the respective selected prime-angle families,
\begin{align*}
 g_L^{(k)}(\epsilon)&=\mathcal A_L\epsilon^{-1/2}+O(1),\\
 g_L(\epsilon)&=\sum_{j=0}^{k-1}\frac{b_j}{j!}\epsilon^j
 +\frac{\sqrt\pi\mathcal A_L}{\Gamma(k+1/2)}\epsilon^{k-1/2}
 +O(\epsilon^k),\\
 g_H^{(k)}(\epsilon)&=\mathcal A_H\epsilon^{-1}
                                   +O(1+|\log\epsilon|),\\
 g_H(\epsilon)&=\sum_{j=0}^{k-1}\frac{b_j}{j!}\epsilon^j
 +\frac{\mathcal A_H}{(k-1)!}\epsilon^{k-1}\log\epsilon
 +O(\epsilon^k\log(e/\epsilon)).
\end{align*}
In LT all $b_j$ are finite radial jets and
$g_L^{(k-1)}(\epsilon)-b_{k-1}
=2\mathcal A_L\epsilon^{1/2}+O(\epsilon)$.
This derivative is exactly H\"older $1/2$ at zero.
In HT, $b_0,\ldots,b_{k-2}$ are finite radial jets and
$b_{k-1}$ is the finite part after subtraction of the
displayed logarithmic monomial. Explicitly, if
$H_{k-1}=\sum_{l=1}^{k-1}l^{-1}$, then
$b_{k-1}=\lim_{\epsilon\downarrow0}
[g_H^{(k-1)}(\epsilon)-\mathcal A_H(\log\epsilon+H_{k-1})]$.
One has
$g_H^{(k-2)}(\epsilon)-b_{k-2}
=\mathcal A_H\epsilon\log\epsilon+O(\epsilon)$.
This derivative is sharply log-Lipschitz and hence H\"older of every
exponent less than one. The next derivative diverges logarithmically.
\end{theorem}
\begin{proof}
The higher tail starts at $n+2$. Since $2k\le n^2-1<(n+2)^2-3$,
Theorem~\ref{iso:new:budget} gives a continuous bounded $k$th
derivative up to the edge.

Identity~\eqref{eq:iso-reflection} gives the same bound on the
negative odd family.
Combining this full tail with
Proposition~\ref{iso:new:radial:first} proves the top
derivative asymptotics.  The analytic physical factors
are inserted before differentiation: their lower
product-rule terms are bounded in LT and at most
logarithmic in HT.  Since $d/d\epsilon=\zeta_*d/d\zeta$,
the coefficient is precisely $\mathcal A_\eta$.

For LT, subtract the displayed fractional power. Its
$k$th derivative is exactly
$\mathcal A_L\epsilon^{-1/2}$, so the difference has
bounded $k$th derivative and Taylor remainder
$O(\epsilon^k)$. Integrating once gives the stated increment of
$g_L^{(k-1)}$ from zero. For two radii $0<r<r+h$ in the same
small interval,
\[
 \int_r^{r+h} u^{-1/2}\,\dd u
 =2(\sqrt{r+h}-\sqrt r)\le 2\sqrt h .
\]
This gives the bound throughout the interval. The nonzero increment
at zero excludes every larger exponent.
For HT, subtract the displayed logarithmic monomial.
Its $k$th derivative is exactly $\mathcal A_H/\epsilon$.
The remaining $k$th derivative is integrable and
logarithmically bounded, so integral Taylor's formula
gives the stated remainder and finite part.  Differentiating
the explicit monomial $k-2$ times gives the increment.
For two radii the integral of $\log(e/u)$ from $r$ to $r+h$ is
at most its integral from $0$ to $h$, namely $h\log(e/h)+h$.
This bounds the difference of $g_H^{(k-2)}$ throughout the interval.
Its nonzero $\epsilon\log\epsilon$ term at zero excludes Lipschitz
continuity.
\end{proof}

These first resonances also attain the two moduli in
Theorem~\ref{iso:new:budget} for a tail starting at the resonant
index $n$. Its highest admissible order is $k-1$ for $n=2p$ and
$k-2$ for $n=p$. The lower particle coefficients are analytic there.
The physical prefactor is nonzero, and the radial derivative of
$E=\zeta+\zeta^{-1}$ at $\epsilon=0$ is $2\ii\sin\theta\ne0$.
Lower derivatives of the tail are Lipschitz, so their contributions
to the increments under these changes are $O(\epsilon)$. The nonzero
$\sqrt\epsilon$ and $\epsilon\log\epsilon$ terms therefore give the
same sharp orders for the physical parity tails.

Evenness and conjugation carry the even
family to the other quadrants.  The two odd families, together with
inversion and conjugation, cover a dense subset of the physical HT
circle. The resulting dense set of nonzero singular periods supplies
the local obstructions used in the componentwise boundary argument of
Section~\ref{sec:assembly}.

\subsection{The first diagonal resonance}

\begin{corollary}\label{iso:prime-power-arcs}
Let $\zeta$ be a primitive $d$th root. In HT take any odd $d\ge5$
and set $n=d$. In LT take any $d\ge5$ other than six and set
$n=\operatorname{lcm}(d,2)$. The first singular coefficient of the
physical parity has order $n$, with exactly two constant resonances.
With $k=\lfloor(n^2-1)/2\rfloor$, its $k$th exterior radial derivative,
and that of the full reduced susceptibility, have
nonzero leading terms of order $\epsilon^{-1}$ in HT and
$\epsilon^{-1/2}$ in LT. For HT the physical variable is $s=1/\zeta$
and the exterior radius is in $\zeta$; for LT it is in $s$ itself.

For $n=3^m$, $m\ge2$, in HT and $n=2^m$, $m\ge3$, in LT, every open arc
of length $\ell>4\pi/n$ contains a point obstructing a real $C^k$
extension from the physical side. In particular, for each $\ell>0$ and
each phase one can choose a single integer $k$ such that every open arc
of that length contains an obstruction of order $k$. One may choose
$k\le\max(32,32\pi^2/\ell^2)-1$ in LT and
$k\le(\max(81,144\pi^2/\ell^2)-1)/2$ in HT. As $\ell\downarrow0$,
every arc contains an obstruction of order at most
$(8\pi^2+o(1))\ell^{-2}$ in either phase.
\end{corollary}

\begin{proof}
Put $E_*=\zeta+\zeta^{-1}$. An identity $E_*=\pm1+\cos r$ at a root-of-unity angle
would make $\cos r$ an algebraic integer. Its conjugates lie in
$[-1,1]$, being cosines of root-of-unity angles. An endpoint conjugate
forces $\cos r=\pm1$. Otherwise its integer norm has modulus below one,
so $\cos r=0$. Then $E_*\in\{0,\pm1,\pm2\}$, whose root orders
are $1,2,3,4,6$, all excluded here.

Suppose two $N$-grid cosines sum to $E_*$. We may send $\zeta$ to
any primitive $d$th root while permuting the $N$-grid: lift its unit
exponent modulo $d$ to a unit modulo $\operatorname{lcm}(d,N)$ by
prescribing one at each additional prime divisor of $N$. Neither summand
is an endpoint, also after conjugation. The grids with $N\le2$ have
only endpoints.

When $n=d$, send $\zeta$ to $e^{2\pi\ii/d}$. The largest remaining
$N$-grid cosine is $\cos(2\pi/N)$. The target $2\cos(2\pi/d)$ is too
large for $N<d$, and at $N=d$ both summands must equal $\cos(2\pi/d)$.
When $n=2d$ in LT with $d$ odd, send $\zeta$ to the primitive root
$e^{\ii\pi(1-1/d)}$. On the even $N$-grid each remaining cosine is
at least $-\cos(2\pi/N)$. The target $-2\cos(\pi/d)$ is too small
for $N<2d$, and at $N=2d$ both must attain the minimum.

Pulling back gives the unique cosine pair $(E_*/2,E_*/2)$ at order
$n$. It yields the two constant configurations with angles
$\pm\arg\zeta$. On a reflected odd chart, adding $\pi$ to both
angles recovers the ordinary grid equation used here. Simultaneous
reflection equates the two chart integrals.

In the positive LT quadrant and the upper HT semicircle put
$\alpha=\beta=\theta$ in \eqref{iso:new:radial:L}. The two charts
give $2L_*$ in the $k$th coefficient derivative. The tail has bounded
derivatives through $k$ by Theorem~\ref{iso:new:budget}. The
argument of Theorem~\ref{iso:new:radial:full} gives the same radial
expansions with $\mathcal A_\eta=2\zeta_*^kp_\eta(\zeta_*)L_*$.
Evenness in LT, conjugation and HT inversion give the other points.
All these physical factors are analytic units.

For the stated prime powers the missing exponents are the multiples
of two or three, so the largest gap between primitive roots is
$4\pi/n$. Choosing the least permitted power strictly greater than
$4\pi/\ell$ gives the explicit bounds. For the asymptotic claim
take the least $n>4\pi/\ell$ in $n\equiv1\bmod6$ (HT) or
$n\equiv2\bmod12$ (LT), large enough that $n\ge 13$.
In HT every point of the $n$-grid except $1$ has an admissible odd
order; in LT every point except $\pm1$ has admissible order, and
its first even particle number divides $n$. The largest gap on
either retained grid is $4\pi/n$, and $n=4\pi/\ell+O(1)$.
A real $C^k$ extension would bound the $k$th derivative of the
radial restriction. Inversion and conjugation preserve angular
length.
\end{proof}

At a primitive $2^m$th root $e^{\ii\alpha}$ in the first quadrant,
$m\ge3$, put $E=s+s^{-1}$, $E_*=2\cos\alpha$, $k=2^{2m-1}-1$ and
$F(E)=X_L(s)/(1-s^{-4})^{1/4}$ on $|s|>1$. Then
\[
 \lim_{t\downarrow0}\sqrt t\,\partial_E^k F(E_*+\ii t)\ne0
\]
exists. Indeed the two reflected charts just found have the same
amplitude. In the local integral of Lemma~\ref{lem:local-period} one
can use $E-E_*$ as parameter: its derivative with respect to the
outward radial parameter at zero is $2\ii\sin\alpha$, so the vertical
ray has the same tangent as the radial approach. The local holomorphic
factor multiplying the half-integral power changes by an analytic unit.
Theorem~\ref{iso:new:budget} bounds the $k$th derivative of the higher
tail throughout the adjacent collar.

For a fixed odd prime $p\ge5$, every $2p$th root except $\pm1$ has
order $p$ or $2p$. Thus a low-temperature arc of length $>2\pi/p$
has an obstruction at derivative order $2p^2-1$. The unequal-angle
family alone gives that order on every arc of length $>2\sqrt{10}\pi/p$
when $p\ge11$. To see this put $h=2\pi/p$, $m=\lfloor(p-1)/4\rfloor$.
Adjacent grid angles $jh,(j+1)h$, $1\le j<m$, give
$\theta_j=\arccos[(\cos(jh)+\cos((j+1)h))/2]$. They increase and
lie between their grid angles. Concavity of cosine gives
$\theta_j\ge(j+1/2)h$, so consecutive gaps are at most $3h/2$.
Convexity of $\cos\sqrt u$ for $0\le u\le\pi^2$ gives
$\theta_1\le\sqrt{5/2}\,h$, and
$\pi/2-\theta_{m-1}\le5h/4$. Reflection in the axes bounds the
largest circular gap by $\sqrt{10}\,h$.

\section{The negative odd edge: boundary jets and their growth}
\label{neg:new:section}

At a negative edge, each odd-particle term extends holomorphically
through the boundary. Its disk of extension can shrink with the
particle number. We show that all one-sided derivatives of the sum
exist, although its Taylor series at selected points has radius zero.
The quantity to estimate is therefore the Taylor coefficient of
order $j$ as $j$ tends to infinity. In this section $t$ denotes the
edge coordinate $\tau=(h-b)/B$ in Theorem~\ref{thm:unified}(vii).

Fix $\phi=2\pi r/p\in(0,\pi)$, where $p\ge3$ is odd and
$(r,p)=1$, and write $b=\cos\phi$, $s_\phi=\sin\phi$.
Let $B(t,\eta)$ be holomorphic and bounded on a common disk times
a parameter polydisk $\mathcal P^+$, with
$\Im B(0,\eta)\le-\beta<0$.  All uniform assertions below are on
$\mathcal P\Subset\mathcal P^+$.  Shrinking the neighborhoods gives a common
logarithm of $B$, common scalar derivative bounds, and $\Im B<0$.
For fixed $\eta\in\mathcal P$, write $B(t)=B(t,\eta)$ and set
\[
 g(t,\delta)=\operatorname{arcosh}
       \{b+B(t)(t-1+\cos\delta)\},\quad g(0,0)=\ii\phi,
 \qquad \gamma(t,q)=g(t,q-\pi).
\]
The branch is analytic near all real angles. The transfer roots $e^{-g(0,\delta)}$
lie in a compact subset of the closed lower unit half disk, strictly
away from the real axis.  The physical side is
\[
             \mathcal U^- =\{|t|<r_0:\Im(B(t)t)>0\};
\]
it contains the inward ray $t=-\epsilon$.
For odd $n$ put
\[
 H_n(t,q)=\frac{B(t)^{n^2/2}}{n!(2\pi)^{n-1}}
 \prod_i\frac1{\sinh\gamma_i}
 \prod_{i<l}\frac{\sin^2((q_i-q_l)/2)}
                  {\sinh^2((\gamma_i+\gamma_l)/2)},\quad
 \Gamma_n=\sum_i\gamma_i,
\]
and $C_n(t)=\int_{\sum q_i=0\ (2\pi)}H_n\coth(\Gamma_n/2)\,\dd q$,
where $\dd q=\dd q_1\cdots\dd q_{n-1}$. Set $F=\sum_{n\ {\rm odd}}C_n$.

\begin{theorem}[Exact full-index indicator]\label{neg:new:indicator}
The complete sum is holomorphic on $\mathcal U^-$.  Every inward jet
$a_j=\lim_{\epsilon\downarrow0}F^{(j)}(-\epsilon)/j!$ exists, and
\begin{align}
 |a_j|&\le\exp\left\{j\left(\log j-\log\log j+
                         \log\frac4{\pi^2}-1\right)+o(j)\right\},
                                                        \label{neg:new:allj}\\
 \limsup_{j\to\infty}\frac{\log j}{j}|a_j|^{1/j}
      &=\frac4{e\pi^2}.                                \label{neg:new:type}
\end{align}
For the fixed phase, the upper error is uniform on compact admissible
holomorphic parameter families. For each family member and every
sufficiently large odd multiple $n$ of $p$, there is an integer $j_n$
such that
\[
 j_n=n^2\{\log n+\tfrac12\log\log n-c_*+o(1)\},\qquad
 c_*=-\tfrac34-\tfrac32\log2+\log\pi+
                       \tfrac12\log|B(0)|-\log s_\phi,
\]
and $|a_{j_n}|^{1/j_n}\sim4j_n/(e\pi^2\log j_n)$.
Thus no holomorphic extension through $t=0$ is possible.
\end{theorem}

The two limits in this theorem require different estimates. For fixed
$j$, Gaussian decay in the particle number $n$ allows termwise
evaluation at the boundary. For large $j$, poles at distance of order
$n^{-2}$ are amplified by extraction of the $j$th coefficient. The
largest contributions occur for $n^2$ of order $j/\log j$ and come
from the two windings nearest the forbidden endpoint. Reflection makes
their residues add. To obtain a lower bound for the sum over $n$ we
then choose $j=j_n$ so that a single resonant particle number dominates.

\subsection{Boundary jets and the pole decomposition}

Lemma~\ref{edge:new:gaussian},
after the nonramified change
$h=b+B(t)t$, gives on a fixed complex $t$ disk
\begin{equation}
          |H_n(t,q)|\le E_n,\qquad
 E_n=\exp\{-\kappa n^2+Cn\log(n+1)+C\}.                  \label{neg:new:gauss}
\end{equation}
The constants include the torus volumes.  The momentum constraint now
gives a lower bound on the distance from the forbidden endpoint collision.
For shortest lifts
$q_i=\pi+\delta_i$, put $S=\sum_i\delta_i^2$.
Their sum is an odd multiple of $\pi$, hence $S\ge\pi^2/n$.
On the inward ray,
$\Re g(-\epsilon,\delta)\ge c(\epsilon+\delta^2)$.
A disk of radius $c(\epsilon+n^{-2})$ around $-\epsilon$ preserves
$\Re\Gamma_n\ge c(n\epsilon+n^{-1})$, since every parameter
derivative of an individual $g$ is bounded.  Therefore
\begin{equation}
 |[t^j]C_n|\le(Cn^2)^j CnE_n,\quad
 a_j=\sum_{n\ {\rm odd}}[t^j]C_n,\quad
 \sum_n|[t^j]C_n|<\infty.                              \label{neg:new:jets}
\end{equation}
Here $[t^j]C_n$ is the Taylor coefficient of the individual
holomorphic term at the edge. The $n$-dependent disks above justify
the sum of these coefficients for each fixed $j$.
Cauchy's formula on the parameter collar gives the same estimates for
each fixed parameter derivative.  Normal convergence and all the stated
boundary limits follow.

We separate the part analytic on a disk of radius comparable to
$n^{-1}$ from the poles that can approach within order $n^{-2}$
of the origin. Fix a sufficiently small $\sigma\in(0,\pi^2)$.
When $S\ge\sigma$, $\Re\Gamma_n(0,q)\ge c\sigma$, and varying $t$
changes $\Gamma_n$ by at most $Cn|t|$. Thus the kernel is analytic
and bounded on $|t|<c_\sigma/n$. When $S<\sigma$, put
$D_n=\Gamma_n-n\ii\phi$. Then $|D_n|\le C(S+n|t|)$. If $p\nmid n$,
the distance of $n\phi$ to $2\pi\Z$ is at least $2\pi/p$, and
the same conclusion follows on reducing $\sigma$ and $c_\sigma$.

For an odd multiple of $p$ we have
\[
 \coth(\Gamma_n/2)=2/D_n+\mathcal R(D_n),\qquad
        \mathcal R(w)=\coth(w/2)-2/w .
\]
Choose $c_0>0$ so small that $\mathcal R$ is holomorphic and bounded
over the range of $D_n$ for $S<\sigma$, $|t|\le c_0/n$.
Put $\omega=B(0)/(\ii s_\phi)$. Uniformly in these
angles, $|D_n(0,q)|\le C S$ and on a fixed small $t$ disk
\[
       \left|n^{-1}\partial_tD_n-\omega\right|\le |\omega|/4 .
\]
Indeed the individual derivatives are continuous at $(0,0)$
and $|\omega|$ is bounded below. Integrating along a segment gives
$|D_n(t,q)-n\omega t|\le CS+n|\omega|\,|t|/4$. On $|t|=K S/n$ the right
side is smaller than $n|\omega|\,|t|$ for a fixed large $K$.
Take $\sigma$ small enough that $K\sigma<c_0/2$.
Rouch\'e's theorem gives one zero $T_n(q)$ inside this circle.
Moreover,
\[
 D_n=n(t-T_n)A_n(t,q),\qquad
 A_n(t,q)=\int_0^1 n^{-1}\partial_tD_n(T_n+s(t-T_n),q)\,\dd s .
\]
On $|t|\le c_0/n$ the segment stays in the derivative disk, so
$|A_n-\omega|\le |\omega|/4$ there. In particular the factor $A_n$
is analytic and bounded away from zero.

With $J_n=H_n/A_n$ the exact division is
\[
 \frac{2H_n}{D_n}=
 \frac{2J_n(T_n,q)}{n(t-T_n)}+
 \frac2n\frac{J_n(t,q)-J_n(T_n,q)}{t-T_n}.
\]
On $|t|\le c_0/(2n)$ the difference quotient is bounded by
$Cn E_n$ by Cauchy's estimate. Thus the second term and
$H_n\mathcal R(D_n)$ together cost at most $C E_n$ there.
All the regular pieces can now be integrated on a common disk
$|t|<c_\sigma/n$. For the pole term, the original zero-free disk
at $\epsilon=0$ has radius $c/n^2$, and the coefficient of $t^j$
in $(t-T_n)^{-1}$ is $-T_n^{-j-1}$. Taking coefficients at each
fixed $n$ and using \eqref{neg:new:jets} gives

\begin{gather}
 a_j=\sum_{\substack{n\ {\rm odd}\\p\mid n}} A_{n,j}+R_j,\qquad
 A_{n,j}=-\int_{S<\sigma}
      \frac{2H_n(T_n,q)}{\partial_t\Gamma_n(T_n,q)}
                          T_n(q)^{-j-1}\,\dd q,\label{neg:new:poles}\\
 |R_j|\le \sum_n(Cn)^jE_n
       \le\exp\{\tfrac12j\log(j+2)+Cj+C\}.             \label{neg:new:remainder}
\end{gather}
For the last inequality, absorb $Cn\log(n+1)$ into half the Gaussian
exponent and maximize $j\log n-\kappa n^2/2$.

With $\xi_i=1-\cos\delta_i$ and $\bar\xi=n^{-1}\sum_i\xi_i$, the
linear terms in the averaged dispersion at $t=\bar\xi$ cancel.
The nonzero averaged derivative therefore gives
\begin{equation}
 \begin{gathered}
 T_n=\bar\xi+O\left(n^{-1}\sum_i(\xi_i-\bar\xi)^2\right),\\
 |T_n|\ge(1-C\sigma)S/(2n),\qquad
 |\partial_t\Gamma_n(T_n,q)|\ge cn.
 \end{gathered}                                      \label{neg:new:polelower}
\end{equation}
Dividing all sines by their linear terms and all hyperbolic sines by
$\ii s_\phi$ gives
\begin{equation}
 |H_n(T_n,q)|\le H_{0,n}\Delta(\delta)^2 e^{CnS},\qquad
 H_{0,n}=\frac{|B(0)|^{n^2/2}}
 {n!(2\pi)^{n-1}2^{n(n-1)}s_\phi^{n^2}}.              \label{neg:new:roughdensity}
\end{equation}
The logarithmic error from the anisotropy factor is bounded by
$Cn^2|T_n|\le CnS$. The one-body phase deviations sum in absolute
value to $O(S)$, giving a bound of $CnS$ for the logarithmic error
from the pair denominators. The sine divided differences are controlled
by $\sum_{i<l}|\delta_i-\delta_l|^2\le nS$.

On the winding $\sum_i\delta_i=w\pi$, write
$\delta_i=w\pi/n+v_i$, $\sum_i v_i=0$, and denote its contribution to
\eqref{neg:new:poles} by $A_{n,j,w}$. In sums over $(n,w)$, the particle
number is an odd multiple of $p$ and the odd winding $w$ meets $S<\sigma$.
Put
\[
 Q=\sum_i v_i^2,\quad m_{n,w}=\pi^2w^2/n,\quad
 \alpha_n=(n^2-1)/2,\quad P_n=\prod_{r=1}^{n-1}\frac{r!}{2^r},
 \quad G_n=\frac{n!\pi^{(n-1)/2}P_n}{\sqrt n}.
\]
Thus $S=Q+m_{n,w}$ and $\Delta(\delta)=\Delta(v)$. At fixed $n$ the
smallest possible $S$ is $\pi^2/n$, attained in the two windings
$w=\pm1$. On the ball $S<\sigma$ we must have $w^2<n\sigma/\pi^2$.
There are at most $C\sqrt n$ allowed windings. By \eqref{eq:shared-beta}
with $\ell=N=n$, their moments use $G_n$ from \eqref{eq:shared-G}.
Equations~\eqref{neg:new:polelower} and~\eqref{neg:new:roughdensity}
give, for $j+1>\alpha_n$, the winding bound
\begin{equation}
 |A_{n,j,w}|\le\frac{CH_{0,n}}n e^{Cn\sigma}
 \left(\frac{2n}{1-C\sigma}\right)^{j+1}
 G_nm_{n,w}^{\alpha_n-j-1}
       \frac{\Gamma(j+1-\alpha_n)}{\Gamma(j+1)}.        \label{neg:new:winding}
\end{equation}
For a bound valid at every jet index $j$, use $|T_n|\ge c/n^2$
and $\int_{Q<\sigma}\Delta^2\dd v
=G_n\sigma^{\alpha_n}/\Gamma(\alpha_n+1)$.  Since
$\log P_n=\tfrac12n^2\log n+O(n^2)$ and
$\log\Gamma(\alpha_n+1)=n^2\log n+O(n^2)$, this proves
\begin{equation}
 \log\sum_w|A_{n,j,w}|
 \le2j\log n-\tfrac12n^2\log n+Cn^2+Cj+C.             \label{neg:new:allindex}
\end{equation}

For large $j$ put $J=j/\log j$ and $T_j=j(\log J+\log(4/\pi^2)-1)$.
For some fixed $0<\eta_*<1/8$ it suffices to keep
\begin{equation}
                   \eta_* J\le n^2\le J/\eta_*.       \label{neg:new:middle}
\end{equation}
Write $\mathcal I_j$ for the odd multiples of $p$ in this interval.
To bound the other indices, \eqref{neg:new:allindex} with $x=n^2$ gives
$j\log x-\tfrac14x\log x+Cx+Cj+C$. For $x\le\eta_*J$ this is
at most $j\log J+j(\log\eta_*+C+o(1))$.
For $x\ge J/\eta_*$ we have $\tfrac14\log x-C\ge(\log j)/5$.
Writing $v=x/J$ gives the upper bound $j\log J+j(\log v-v/5+C)+C$.
Choose $\eta_*$ small enough that the first bound is below $T_j-2j$
and the second below $T_j-2j-x\log j/10$ for all large $j$.
The small indices number $O(\sqrt J)$, and the final Gaussian is
summable over the large ones. Together with \eqref{neg:new:remainder}
this bounds the total discarded moduli and $|R_j|$ by $O(e^{T_j-j})$.

\subsection{Residue concentration in the first two windings}

There are two possible cancellations in the sum for $a_j$.
The terms with windings $1$ and $-1$ have the same phase by
reflection. To compare different particle numbers, we first
estimate this pair of integrals \emph{relative} to their common
quadratic model throughout $\mathcal I_j$. In
Section~\ref{sec:jet-subsequence} we then choose the derivative order
so that one such pair dominates the sum of the moduli of all the
other terms.

For $w=1$ the minimum $S=\pi^2/n$ occurs at $\delta_i=\pi/n$ for
every $i$. The expansion about this point involves both the motion
of the pole, raised to power $-j-1$, and the variation of its residue.
We keep the fourth powers of the angular deviations separately in
the pole estimate, since their average gains a factor $1/n$.

\paragraph{The pole and its residue.}
Set $d_n=\pi/n$, $\tau_n=1-\cos d_n$, $B_n=B(\tau_n)$, and
\[
 h_n=\cos d_n-\frac{B_nb}{s_\phi^2}\sin^2d_n=1+O(n^{-2}),
 \qquad a_n^*=\Re h_n>0.
\]
In the first winding $\delta_i=d_n+v_i$, $\sum_i v_i=0$.
The real integration region is the ball $Q<r_n^2=\sigma-\pi^2/n$.
Its radius is bounded above and away from zero for large $n$.
The implicit equation $\sum_i g(T_n,d_n+v_i)=n\ii\phi$ has a
holomorphic solution on a common small complex Euclidean ball,
with $|T_n-\tau_n|\le C\sum_i|v_i|^2/n$.
This follows by canceling the constant and linear shape terms and
applying Rouch\'e's theorem to the averaged equation; its parameter
derivative stays bounded away from zero on the fixed neighborhoods.
At the center
\[
 g_t(\tau_n,d_n)=-\ii B_n/s_\phi,\qquad
 \tfrac12g_{\delta\delta}(\tau_n,d_n)
                         =\ii B_nh_n/(2s_\phi).
\]
The $B'$ term in $W_t$, the derivative of the dispersion in braces,
vanishes exactly there.
Since $g$ is even in its angular argument,
$g_{\delta\delta\delta}(t,d_n)=O(d_n)$.  Taylor expansion on the
real ball, retaining the fourth-power sum, gives
\begin{align}
 T_n(v)&=T_{0,n}(v)+\mathcal R_n(v),
 &T_{0,n}&=\tau_n+h_nQ/(2n),\nonumber\\
 |\mathcal R_n(v)|&\le\frac Cn
 \left(n^{-1}\sum_i|v_i|^3+\sum_i v_i^4+Q^2/n\right).
                                                        \label{neg:new:realerror}
\end{align}
For the remainder estimate, write $u=T_n-\tau_n$.  The pole equation
then has remainder $O(n|u|^2+|u|Q+d_n\sum|v_i|^3+\sum v_i^4)$;
divide by its derivative of size $n$ and use
$|u|\le CQ/n$. Since $\sum|v_i|^3\le\sqrt{\sigma}\,Q$ and
$\sum v_i^4\le\sigma Q$, decreasing $\sigma$ gives
$|\mathcal R_n|\le a_n^*Q/(8n)$ for large $n$. Thus
\[
 D_{+,n}=\tau_n+a_n^*Q/(2n)\le|T_{0,n}|,\qquad
 |\mathcal R_n|\le D_{+,n}/4,\qquad
 \Re T_n\ge\tau_n+a_n^*Q/(4n).
\]

For the complete residue density
$\varrho_n=-2H_n(T_n,q)/\partial_t\Gamma_n(T_n,q)$ one has
\begin{align}
 \varrho_n(v)&=\varrho_{n,0}\Delta(v)^2e^{\ell_n(v)},
 &|\ell_n(v)|&\le CnQ,\label{neg:new:density}\\
 \varrho_{n,0}&=-\frac{2B_n^{\alpha_n-1/2}}
 {n\,n!(2\pi)^{n-1}2^{n(n-1)}s_\phi^{2\alpha_n}}.      \label{neg:new:residue}
\end{align}
The identities $\ii^{-n^2}=-\ii$ and
$\partial_t\Gamma_n(\tau_n,d_n)=-\ii nB_n/s_\phi$ fix the
phase and sign.  Reflection gives a second contribution with the same
value.  To estimate the logarithmic error, put $e_i=g(T_n,d_n+v_i)-\ii\phi$.
Then $\sum_i e_i=0$ exactly and
\[
 \sum_i|e_i|^2\le C(Q^2/n+Q/n^2+\sum_i v_i^4).
\]
The logarithm of $\sinh(\ii\phi+e)/(\ii s_\phi)$ is analytic.
Its linear terms cancel both in the one-body sum and in the paired
sum with arguments $(e_i+e_l)/2$. The remaining logarithmic error
is bounded by $Cn\sum|e_i|^2\le CnQ$. For the sine divided differences
the corresponding bound is $CnQ$, and for the anisotropy factor it is
$Cn^2|T_n-\tau_n|\le CnQ$. The normalized derivative sum is $1+O(Q/n)$.
These bounds
prove~\eqref{neg:new:density}, including at all coincidences.

\paragraph{The fourth angular moment.}
The cubic and quartic remainders in the pole position involve
$\sum|v_i|^3$ and $\sum v_i^4$. Their angular averages must be
controlled as the dimension grows. On the unit sphere of
$H_0=\{\sum_i x_i=0\}$ let $\theta$ have density
proportional to $\Delta_n(\theta)^2$ in surface measure. Put
$P_4(x)=\sum_i x_i^4$ and $W_n=nP_4(\theta)$. For $v=\sqrt Q\,\theta$,
Cauchy--Schwarz gives
\begin{equation}
 \sum_i v_i^4=Q^2W_n/n,\qquad
 \sum_i|v_i|^3\le Q^{3/2}\sqrt{W_n/n}.                 \label{neg:new:powers}
\end{equation}
We bound $W_n$ by integration on the unit ball of $H_0$.
The tangent field $V_i=x_i^3-n^{-1}\sum_j x_j^3$ satisfies
$x\cdot V=P_4(x)$ and
\[
 \operatorname{div}_{H_0}(\Delta_n^2 V)=(2n-3/n)Q\,\Delta_n^2,
 \qquad Q=\sum_i x_i^2 .
\]
Indeed the tangential divergence of $V$ is $3(1-1/n)Q$.
Differentiating the squared differences gives the additional factor
$2\sum_{i<j}(x_i^2+x_ix_j+x_j^2)=(2n-3)Q$.
On the sphere, $\nabla P_4\cdot V\le4\sum_i x_i^6\le4P_4$.
Apply the divergence theorem to $P_4^{k-1}\Delta_n^2 V$, $k\ge1$.
Its flux density on the sphere is $P_4^k\Delta_n^2$. Radial
integration of the homogeneous divergence divides its sphere integral
by $n^2-1+4k-2$. Hence
\[
 \mathbb E W_n^k\le
 \frac{n(2n-3/n+4(k-1))}{n^2-1+4k-2}\,\mathbb E W_n^{k-1}
 \le(2+4(k-1)/n)\,\mathbb E W_n^{k-1}.
\]
The binomial series gives $\mathbb E e^{\delta W_n}\le
(1-4\delta/n)^{-n/2}$ for $n>4\delta$. This is uniformly bounded
for $n\ge8\delta$, and $W_n\le n$ covers the finitely many smaller
dimensions. Applying the same estimate with $\delta+1$ gives
\begin{equation}\label{neg:new:moment}
 \sup_{n\ge3}\mathbb E[(1+W_n)e^{\delta W_n}]<\infty
 \qquad(\delta>0).
\end{equation}
Homogeneity gives this angular law for every positive radial weight
in the beta period.

\paragraph{Comparison with the beta period.}
For $\Re h>0$ and $j+1>\alpha_n$, \eqref{eq:shared-beta} gives
\begin{equation}
 J_h=\int\frac{\Delta(v)^2\dd v}{(\tau_n+hQ/(2n))^{j+1}}
 =G_n(2n)^{\alpha_n}h^{-\alpha_n}\tau_n^{\alpha_n-j-1}
                     \frac{\Gamma(j+1-\alpha_n)}{\Gamma(j+1)}.
                                                        \label{neg:new:complexbeta}
\end{equation}
Its branch is fixed by $\Re h>0$.  Under the stated convergence
condition, all real-variable integrations are absolutely convergent.  Taking $h=a_n^*$ gives a positive radial measure. To use it for
relative error bounds we need the cost of replacing the complex
period by this positive one. The common gamma factors cancel,
and $\Im h_n=O(n^{-2})$, $a_n^*=1+O(n^{-2})$ give
\begin{equation}
                   \frac{J_{a_n^*}}{|J_{h_n}|}
 =\left(\frac{|h_n|}{a_n^*}\right)^{\alpha_n}
 =\left(1+\frac{(\Im h_n)^2}{(a_n^*)^2}\right)^{\alpha_n/2}
 =e^{O(n^{-2})}.   \label{neg:new:majorantcost}
\end{equation}

\begin{lemma}[The two nearest windings]\label{neg:two-windings}
For $j$ sufficiently large and $n\in\mathcal I_j$,
\[
 A_{n,j,1}=A_{n,j,-1}=\varrho_{n,0}J_{h_n}(1+e_{n,j}),
 \qquad |e_{n,j}|\le C\,n/\sqrt j .
\]
For the fixed phase the estimate is uniform on compact admissible
parameter families. More generally, along odd multiples $n$ of $p$
with $n\to\infty$ and $n^2/j\to0$, the relative error is
$O(n/\sqrt j+e^{-c n^2})$.
\end{lemma}
\begin{proof}
Reflection of all $\delta_i$ interchanges the two windings. It preserves
the pole equation, the squared pair factors, the residue denominator
$\partial_t\Gamma_n$, and the real integration measure. Hence the
two integrals agree as complex numbers. For $w=1$ the central
coefficient $\varrho_{n,0}$ in \eqref{neg:new:residue} and the period
$J_{h_n}$ in \eqref{neg:new:complexbeta} are both nonzero.
Normalize the positive measure for
$J_{a_n^*}$ and put
$x=a_n^*Q/(2n\tau_n)$ and $\epsilon=n^2/j$.
Its radial law is proportional to $x^{\alpha_n-1}(1+x)^{-j-1}$,
independent of the angular variable $\theta$, and $Q\asymp x/n$.
Equations~\eqref{neg:new:realerror} and~\eqref{neg:new:powers} give
\[
 (j+1)|\mathcal R_n|/D_{+,n}\le
 \frac{Cj}{n^2}\frac{x^{3/2}\sqrt{W_n}+x^2(W_n+1)}{1+x}.
\]
Factor $\varrho_{n,0}\Delta(v)^2$ out of the exact integrand for
$w=1$ and its quadratic approximation. By~\eqref{neg:new:density} and
$|\mathcal R_n/T_{0,n}|\le1/4$, the remaining factors differ in
absolute value by at most
\begin{equation}
 D_{+,n}^{-j-1}\left[
 \exp\{CnQ+2(j+1)|\mathcal R_n|/D_{+,n}\}-1\right].          \label{neg:new:integranderror}
\end{equation}
After integration the common residue cancels from the relative error,
and the change from the positive beta period to $|J_{h_n}|$ costs
the factor in \eqref{neg:new:majorantcost}.
For $x\le32\epsilon$ the exponent is at most
$C\sqrt\epsilon(1+W_n)$. Since $e^v-1\le v e^v$ for $v\ge0$,
\eqref{neg:new:moment} bounds the angular mean of the bracket by
$O(\sqrt\epsilon)$ there. This central region lies inside $Q<r_n^2$
for all large $n$. On the rest of the ball,
$|T_n|\ge\Re T_n\ge\tau_n(1+x/2)$ and $|e^{\ell_n}|\le e^{Cn\sigma}$.
The quadratic model has the same lower denominator bound on its
entire tail. With $Z_\beta(\alpha,J')=\Gamma(\alpha)
\Gamma(J'+1-\alpha)/\Gamma(J'+1)$, substituting $u=x/2$ bounds both
tail integrals relative to the positive period by
\[
 C e^{Cn\sigma}\,2^{\alpha_n}(1+16\epsilon)^{-j/2}
       \frac{Z_\beta(\alpha_n,j/2)}{Z_\beta(\alpha_n,j)}
 \le C e^{Cn\sigma}\,8^{\alpha_n}(1+16\epsilon)^{-j/2}
 \le C e^{-c n^2}.
\]
The beta ratio is at most $4^{\alpha_n}$ by its product formula for
integer $\alpha_n\le j/4$. The last bound follows from
$j\log(1+16\epsilon)\sim16n^2$. Equation~\eqref{neg:new:majorantcost}
transfers the error to the complex period. The error is $O(n/\sqrt j)$
also throughout $\log j<n<\sqrt j/(\log j)^{1/4}$.
\end{proof}

With $M(n,j)=2\varrho_{n,0}J_{h_n}$, substitution of
\eqref{neg:new:residue} and \eqref{neg:new:complexbeta} gives
\begin{gather}
 A_{n,j,1}+A_{n,j,-1}=M(n,j)(1+e_{n,j}),\qquad
 |e_{n,j}|\le Cn/\sqrt j,\label{neg:new:modelerror}\\
 M(n,j)=-\frac{2^{2-\alpha_n}B_n^{\alpha_n-1/2}P_n
                          n^{\alpha_n-3/2}}
        {\pi^{(n-1)/2}s_\phi^{2\alpha_n}}
 h_n^{-\alpha_n}\tau_n^{\alpha_n-j-1}
                \frac{\Gamma(j+1-\alpha_n)}{\Gamma(j+1)}.
                                                        \label{neg:new:model}
\end{gather}
The power $n^{\alpha_n-3/2}$ combines $(2n)^{\alpha_n}$ from the
beta integral, $n^{-1}$ from the pole residue and $n^{-1/2}$ from
the constrained Gaussian mass $G_n$.

\subsection{The upper envelope and a matching subsequence}
\label{sec:jet-subsequence}

Put $L(n,j)=\log|M(n,j)|$. For $n\in\mathcal I_j$, Stirling's formula
applied to \eqref{neg:new:model} gives, uniformly in $n$,
\begin{equation}
 L(n,j)=2j\log n-\tfrac12n^2\log j+c_*n^2
       -j\log(\pi^2/2)+O(n\log n+n^4/j+j/n^2).         \label{neg:new:logmodel}
\end{equation}
Indeed
$\log P_n=\tfrac12n^2\log n-(\tfrac34+\tfrac12\log2)n^2
+O(n\log n)$,
$\log\tau_n=\log(\pi^2/2)-2\log n+O(n^{-2})$, and the gamma
logarithm is $-\alpha_n\log j+O(\alpha_n^2/j)$. Collecting the
terms of order $n^2$ gives $c_*$ in Theorem~\ref{neg:new:indicator}.

\paragraph{The all-index upper bound.}
For an arbitrary large $j$, each error, including $c_*n^2$, is
$o(j)$ throughout~\eqref{neg:new:middle}.  With $x=n^2$, the
leading expression is
$j\log x-\tfrac12x\log j-j\log(\pi^2/2)$.
It has its unique maximum at $x=2j/\log j$, with value $T_j$.
Summing over the $O(\sqrt J)$ indices in \eqref{neg:new:middle}
costs $e^{o(j)}$. Outside this range the pole terms and the analytic
remainder have already been bounded by $O(e^{T_j-j})$.

To finish the upper bound we estimate the higher odd windings in
\eqref{neg:new:middle}. Replace in
$|M(n,j)|$ the factors $B_n,h_n,\tau_n$ by
$B(0),1,\pi^2/(2n^2)$ and call the resulting positive expression
$M_0(n,j)$.  Exact logarithms give
$|\log(M_0/|M|)|\le C(1+j/n^2)$.
Comparison with~\eqref{neg:new:winding} yields
\[
 |A_{n,j,w}|\le CM_0(n,j)e^{Cn\sigma}(1-C\sigma)^{-j-1}
                         |w|^{-2(j+1-\alpha_n)}.
\]
Choose $\sigma$ with $-\log(1-C\sigma)<\tfrac12\log3$.
Since $\alpha_n=o(j)$, $n=o(j)$ and $j/n^2=o(j)$ uniformly on
$\mathcal I_j$, the at most $C\sqrt n$ higher windings satisfy
\[
       \sum_{|w|\ge3}|A_{n,j,w}|\le e^{-cj}|M(n,j)|
       \qquad(n\in\mathcal I_j).
\]
Together with~\eqref{neg:new:modelerror}, these estimates cover every
odd particle index.  The triangle inequality gives
\eqref{neg:new:allj}.

For the lower bound we need a single term that dominates even
after summing the absolute values of its neighbors.
At $j\asymp n^2\log n$, the error allowance $O(n^4/j)$ in
\eqref{neg:new:logmodel} is larger than the logarithmic gap between
neighboring models near the maximum. To isolate one particle number
we compare their exact moduli in \eqref{neg:new:model}.

\begin{lemma}[A dominant particle number]\label{neg:dominant-index}
Fix a member of the parameter family. For every sufficiently large
odd multiple $n$ of $p$ there is an integer $j=j_n$ with
\[
 j_n=n^2\bigl(\log n+\tfrac12\log\log n-c_*+o(1)\bigr),
 \qquad \log|M(n,j_n)|=T_{j_n}+o(j_n).
\]
Along these indices $n\in\mathcal I_{j_n}$ and
\[
 \frac{|R_j|+\displaystyle\sum_{(m,|w|)\ne(n,1)}|A_{m,j,w}|}
      {|M(n,j)|}\ \longrightarrow\ 0 .
\]
\end{lemma}
\begin{proof}
Consecutive odd multiples of $p$ are spaced by $d=2p$.
Extend $\alpha_x=(x^2-1)/2$ to real $x$. For $j\asymp n^2\log n$,
$m\asymp n$ resonant and $x=m+d/2$, the adjacent terms of
\eqref{neg:new:model} satisfy
\begin{equation}\label{neg:adjacent}
 \frac{L(m+d,j)-L(m,j)}{d}=G_j(x)+O_d(1),\qquad
 G_j(x)=\frac{2j}{x}-x\log(j-\alpha_x)+2c_*x .
\end{equation}
Indeed, the factorial increment divided by $d$ is the average of
$\log(r!)-r\log2$, $m\le r<m+d$. By Stirling's formula this is
$x\log x-(1+\log2)x+O_d(1)$, since the mean of $r+1/2$ is $x$.
The increment of $\log\Gamma(j+1-\alpha_m)$ is the negative sum
of $\alpha_{m+d}-\alpha_m=dx$ logarithms. Their arguments differ
from $j-\alpha_x$ by $O_d(x)$, giving
$-x\log(j-\alpha_x)+O_d(x^2/j)$ after division by $d$.
In the other factors it suffices to take the midpoint derivative of
\[
 (2j+1-m^2/2)\log m+
 \alpha_m\log\!\left(\frac{\pi^2|B(0)|}{4s_\phi^2}\right).
\]
The omitted linear term has bounded derivative. In particular
the $x\log x$ from the factorial increment cancels the
$-x\log x$ from differentiating $-\tfrac12 x^2\log x$. The corrections in
$\log|B_m/B(0)|$, $\log|h_m|$ and $\log(2m^2\tau_m/\pi^2)$
have convergent series in $m^{-2}$ with zero constant term.
These corrections and the midpoint derivative error cost
$O_d(1+j/m^3)$. Combining the terms gives \eqref{neg:adjacent}.

Choose $j_n$ as the nearest integer to a real solution of $G_j(n)=0$.
At $j=n^2(\log n+\tfrac12\log\log n-c_*\pm\epsilon)$ one has
$G_j(n)/n=\pm2\epsilon+o(1)$ for every fixed $\epsilon>0$.
On this interval $\partial_jG_j(n)=2/n-n/(j-\alpha_n)\asymp1/n$.
Hence the solution exists, is unique there, and rounding gives
$G_{j_n}(n)=O(1/n)$ and the asserted expansion for $j_n$.

At $j=j_n$, $n^2\log j_n/j_n\to2$. All the indices $m$ in
\eqref{neg:new:middle} therefore satisfy $m\asymp n$. Throughout
this interval
\[
 \partial_xG_j=-2j/x^2-\log(j-\alpha_x)+x^2/(j-\alpha_x)+2c_*
 \le-c\log j .
\]
For $n+kd\in\mathcal I_j$, summing the midpoint differences
\eqref{neg:adjacent} between $n$ and $n+kd$ gives
\[
 L(n+kd,j)-L(n,j)\le -c'd^2 k^2\log j+O_d(|k|).
\]
Indeed the successive midpoints are at distances
$d/2,3d/2,\ldots,(|k|-1/2)d$ from $n$, and $G_j$ decreases at rate
at least $c\log j$ in either comparison. Exponentiating and summing
over $k\ne0$ gives
$\sum_{m\in\mathcal I_j,\,m\ne n}|M(m,j)|=o(|M(n,j)|)$.
For the central model set $v=n^2\log j/(2j)$. Then $v\to1$, so
\eqref{neg:new:logmodel} gives
$L(n,j)-T_j=j(\log v-v+1)+o(j)=o(j)$.

Write $M_*=|M(n,j)|$. For $m\in\mathcal I_j$, the equality of the two
windings in Lemma~\ref{neg:two-windings} gives
$\sum_{|w|=1}|A_{m,j,w}|=|M(m,j)|\,|1+e_{m,j}|$,
with $\sup_{m\in\mathcal I_j}|e_{m,j}|=O(1/\sqrt{\log j})$.
On the same interval the all-index upper bound gives the factor
$e^{-cj}$ for the higher windings. Outside it the estimate following
\eqref{neg:new:middle} bounds the discarded terms by $O(e^{T_j-j})$.
Dividing each contribution by the central modulus gives
\begin{align*}
 \frac{1}{M_*}\sum_{\substack{m\in\mathcal I_j\\m\ne n}}
                   \sum_{|w|=1}|A_{m,j,w}|
   &\le (1+o(1))\frac{\sum_{m\in\mathcal I_j,\,m\ne n}|M(m,j)|}{M_*}
      =o(1),\\
 \frac{1}{M_*}\sum_{m\in\mathcal I_j}\sum_{|w|\ge3}|A_{m,j,w}|
   &\le e^{-cj}(1+o(1)),\\
 \frac{1}{M_*}\bigg(|R_j|+
                 \sum_{m\notin\mathcal I_j}\sum_w|A_{m,j,w}|\bigg)
   &\le \exp\{-j+o(j)\}.
\end{align*}
These three bounds account for every term in the numerator.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{neg:new:indicator}]
Take $j=j_n$ as in Lemma~\ref{neg:dominant-index}. The decomposition
\eqref{neg:new:poles} and Lemma~\ref{neg:two-windings} give
\[
 \left|\frac{a_j}{M(n,j)}-1\right|
 \le |e_{n,j}|+
 \frac{|R_j|+\sum_{(m,|w|)\ne(n,1)}|A_{m,j,w}|}{|M(n,j)|}
 =O(n/\sqrt j)+o(1)=o(1).
\]
It follows that $\log|a_{j_n}|=T_{j_n}+o(j_n)$, which gives
$|a_{j_n}|^{1/j_n}\sim4j_n/(e\pi^2\log j_n)$. Together with the
all-index upper bound this proves \eqref{neg:new:type}. The common
neighborhoods, bounds for $B$ and strict imaginary margin make
\eqref{neg:new:allj} uniform on the compact family at the fixed phase.
Cauchy's formula gives the same upper bound for each fixed parameter
derivative of $a_j$ on a smaller polydisk, up to a factor independent
of $j$. The choice of $j_n$ uses $c_*$ for the given family member.
\end{proof}

\subsection{Coordinate changes and physical normalization}

The indicator is invariant under multiplication by a nonvanishing
analytic prefactor. Under an analytic change of transverse coordinate
it scales by the absolute value of the derivative at the edge.

\begin{lemma}[Analytic coordinate and factor transport]
\label{neg:new:transport}
For $A(t)=\sum a_jt^j$ define
$\mathfrak t(A)=\limsup_j(\log j/j)|a_j|^{1/j}$.
If this is finite and positive, $g$ is analytic with $g(0)\ne0$,
and $\psi$ is analytic with $\psi(0)=0$, $\psi'(0)\ne0$, then
\[
 \mathfrak t(gA)=\mathfrak t(A),\qquad
 \mathfrak t(A\circ\psi)=|\psi'(0)|\mathfrak t(A).
\]
Adding an analytic series does not change $\mathfrak t$.
\end{lemma}
\begin{proof}
For $T>\mathfrak t(A)$, $|a_m|\le C(Tm/\log m)^m$ for $m\ge3$.
On $|t|\le r_j=(1-\varepsilon)\log j/(Tj)$, the truncation
$A_{\le j}$ is bounded independently of $j$, since $m/\log m$ is
increasing and each term is bounded by $C(1-\varepsilon)^m$.
The degree-$j$ coefficient of $gA$ equals that of $gA_{\le j}$.
Cauchy's estimate gives its modulus at most $C_\varepsilon r_j^{-j}$.
Letting $T$ decrease and $\varepsilon$ tend to zero proves the upper
inequality, also for input indicator zero.  Apply it to $1/g$ to
obtain equality.  For composition use
$r_j=(1-\varepsilon)\log j/(T|\psi'(0)|j)$;
$|\psi(t)|\le|\psi'(0)|r_j(1+O(r_j))$ keeps
$A_{\le j}\circ\psi$ uniformly bounded on that circle.  The same
argument proves the upper bound; composition with the analytic inverse
gives equality.  An analytic series has zero indicator, and addition
followed by subtraction proves the last assertion.
\end{proof}

For a nonramified physical transverse coordinate $z$ at a
selected negative endpoint $z_0$,
$t=(C+B-b)/B$ and $t'(z_0)=(C+B)'(z_0)/B(z_0)$.
Consequently the full reduced HT function, and the physical susceptibility wherever its
temperature factor is nonzero, satisfy
\[
 \limsup_{j\to\infty}\frac{\log j}{j}
 \left|\frac{f^{(j)}(z_0)}{j!}\right|^{1/j}
 =\frac4{e\pi^2}\left|\frac{(C+B)'(z_0)}{B(z_0)}\right|.
\]
These are the continuous one-sided jets furnished by
Theorem~\ref{edge:new:budget}.  Their positive indicator makes the
formal Taylor series have radius zero. By Cauchy's estimate, a
holomorphic extension along any such curve would give a positive radius.

\section{Boundary jets and differential transcendence}
\label{da:new:section}

Fix the order $r$ of a proposed differential equation. Only one
boundary arc with finite continuous derivatives through $r$ is needed,
and the arc may depend on $r$. At a point where the separant has
nonzero boundary value, the relation becomes a regular holomorphic
ordinary differential equation across the boundary. This is the link
between the tail bounds and differential transcendence.

\begin{theorem}[Separant criterion]\label{da:new:separant}
Let $f$ be holomorphic on a connected plane domain $D$. Suppose
that for every $r\ge0$ some nonempty relatively open real-analytic
boundary arc has a one-sided collar on which $f,\ldots,f^{(r)}$
extend continuously and finitely to the arc. If nonextendable
points from that collar are dense on each such arc, then $f$ is
differentially transcendental over $\C(z)$.
\end{theorem}
\begin{proof}
Clear the rational denominators in a proposed germ relation.
The identity theorem extends the resulting polynomial identity
$P(z,f,\ldots,f^{(r)})=0$ throughout $D$.
Choose $r$ least and then minimize the positive degree in $Y_r$.
In characteristic zero the evaluated separant
$H=P_{Y_r}(z,f,\ldots,f^{(r)})$ is holomorphic and is not
identically zero, by the same minimality. It is continuous on
the chosen collar up to its boundary arc.

If $H$ is nonzero at a boundary jet, the holomorphic implicit
function theorem gives $f^{(r)}=G(z,f,\ldots,f^{(r-1)})$ near
that jet. For $r=0$ this continues $f$ directly. Otherwise set
$U=(f,\ldots,f^{(r-1)})$ and write the resulting first-order
system as $U'=V(z,U)$. On a smaller closed polydisk about the
boundary data, $V$ is bounded and Lipschitz in $U$. For initial
data in a concentric half-polydisk the local holomorphic solution
has a common positive radius. Indeed the integral form of the
system on a disk of radius $\delta$ is a contraction when
$\delta\sup\|D_U V\|<1$ and the displacement $\delta\sup|V|$
stays within the polydisk. Take an interior initial point so
close to the boundary point that its solution disk contains
that point. Uniqueness identifies the solution with the given
jet on the adjacent collar component, using a short inward segment
and the identity theorem. Thus a nonzero separant trace permits
continuation.

Consequently $H$ has zero trace on a dense subset of the arc,
and by continuity on the whole arc. Straighten a short analytic
subarc and use Schwarz reflection across the zero trace. The
identity theorem forces $H$ to vanish first there and then on
$D$, contrary to its choice.
\end{proof}

\section{Proof of the main theorem}\label{sec:assembly}

\paragraph{The physical domains and functions, (i)--(ii).}
Proposition~\ref{geo:new:domains} gives (i), and
Corollary~\ref{geo:whole} identifies all other complementary components.
The angular representation \eqref{eq:global-seriesH}--\eqref{eq:global-series}
and its compact estimates prove (ii), with the physical normalization
fixed in Section~\ref{sec:physical}.

\paragraph{Nonextension in the coupling variables, (iii).}
At a regular face use the chart $h=C-\sigma B$ of
Proposition~\ref{geo:new:faces}, after exchanging lattice axes
if necessary. A nonramified transverse curve has $B=B(h)$.
At each selected prime phase $b$, conjugate if needed to put the
physical side above the real $h$ axis. Proposition~\ref{prop:positive-edge}
gives the complete obstruction at $\sigma=+1$ in both parities.
At $\sigma=-1$ shifting every angle by $\pi$ gives the same result in
even parity. In odd parity $t=(h-b)/B(h)$ has derivative $1/B(b)$,
so Theorem~\ref{neg:new:indicator} and Lemma~\ref{neg:new:transport}
give the obstruction with its exact coordinate factor. The analytic
physical prefactors are units there. All three arguments admit the
specified compact parameter families with a strict imaginary margin.

These phases are dense on each regular face. A joint extension
would extend the constant-$B$ transversal. The density of regular
faces and Lemma~\ref{geo:new:collar} propagate this contradiction
to every finite boundary point and to any first exit of an unramified
continuation. This proves (iii).

\paragraph{The temperature lines, (iv)--(v).}
Fix $\lambda>0$ with $\lambda\ne1$. In each phase
\eqref{geo:new:pullbacks} gives the domain on this line.
By Lemma~\ref{geo:new:slices}, $h'(t)\ne0$ on every regular boundary
arc and the selected phases are dense on each arc. At each such phase
the line is itself a transverse curve in (iii), so the full restriction
has no extension there. The regular arcs are dense in the boundary.
Lemma~\ref{geo:new:collar} extends the obstruction to every accumulating
component at the remaining points, including the tips and face contacts.

For $\lambda=1$, Lemma~\ref{geo:new:cover} and
\eqref{eq:iso-physicalH}--\eqref{eq:iso-physical} give the disk,
exterior and covering normalizations. The nonzero full-sum periods
of Theorem~\ref{iso:new:radial:full} are dense on the circle, by
Lemma~\ref{iso:new:radial:arithmetic}, conjugation, HT inversion
and LT evenness. Their nonramified lifts are dense on the temperature
boundary. The collar argument includes its tips. An extension on
either physical side of any circle point would restrict to the
nearby selected points. The factor $t/(2J_x)$ is a unit at every
finite temperature boundary point. These observations give (iv)
and (v), including the physical magnetic susceptibilities.

\paragraph{Boundary regularity and sharpness, (vi)--(vii).}
Theorem~\ref{edge:new:budget} bounds the tail on the closed
noncollinear collar under \eqref{eq:common-budget}. At isotropy,
Theorem~\ref{iso:new:budget} gives the continuous
derivatives and their highest-order modulus under the same condition.
Given $r$, choose $m$ of the required parity with $2(r+1)<(m+2)^2-3$ and
remove the finite lower-index exception set from a noncritical arc.
Corollary~\ref{iso:new:jets} and Theorem~\ref{edge:new:budget}
give continuous jets on a smaller arc. At the negative odd endpoint
the momentum constraint gives all finite jets on the whole regular
arc. Analytic factors and nonramified changes of variable preserve
these finite jets by the chain rule. The expansions, finite parts,
and sharp radial moduli in (vii) are precisely those of
Theorem~\ref{iso:new:radial:full}. The remaining negative-edge
indicator, its upper estimate and its matching subsequence were
proved in Theorem~\ref{neg:new:indicator}.

\paragraph{Differential transcendence, (viii).}
For the HT restriction at any prescribed $\lambda>0$, $\lambda\ne1$,
choose an open arc on its left boundary $\Re t=-H_\lambda(\Im t)$
whose closure lies in a single regular face. By Lemma~\ref{geo:new:slices}
this is a negative edge and $h'(t)\ne0$ there. Use the transfer axes and
orientation of (iii), so $h=C+B$. The selected prime phases are dense
on the arc.
At such a point $t_0$, the coordinate
$\tau=(h(t)-h(t_0))/B(t)$ has $\tau'(t_0)=h'(t_0)/B(t_0)\ne0$.
Theorem~\ref{neg:new:indicator} and Lemma~\ref{neg:new:transport}
give the jet indicator $4|\tau'(t_0)|/(e\pi^2)>0$ in the temperature
variable, excluding a holomorphic extension there. The negative
odd case of Theorem~\ref{edge:new:budget} gives continuous one-sided
jets of every finite order on this arc. Thus this one arc satisfies
Theorem~\ref{da:new:separant} for every order, proving differential
transcendence of $f_{H,\lambda}$ over $\C(t)$.

For the LT restrictions and for both equal-coupling phases, take the
arc in (vi) for the prescribed order. Parts (iv)--(v) give
nonextension at every point of that arc. Theorem~\ref{da:new:separant}
applies in $t$ to the restrictions and in $s$ to $X_H,X_L$.
On each chosen temperature arc, multiplication by $t/(2J_x)$ gives
continuous finite jets by the product rule. Its analytic reciprocal
would take any extension of $\chi_{\nu,\lambda}$ to one of
$f_{\nu,\lambda}$. The same criterion therefore proves differential
transcendence of $\chi_{\nu,\lambda}$. After rational denominators
are cleared, a germ identity at any physical basepoint propagates
through its connected domain. For the physical
isotropic $s$-germ take the intersection of $\Re s>0$ with the disk in
HT or the exterior in LT. On this connected domain $\arsinh(s)$ has
the holomorphic branch which is positive on the positive real axis.
It extends as a unit across any noncritical open arc of the unit circle
in the right half-plane. For each order remove the finitely many
exceptional points on a compact subarc. Theorem~\ref{da:new:separant}
then applies to $\arsinh(s)X_\nu(s)/(2J_x)$ over $\C(s)$.\hfill\(\square\)

\begin{corollary}[The radial derivation]\label{da:radial}
Let $V=K_x\partial_{K_x}+K_y\partial_{K_y}$. Both $\mathcal X_H$ and
$\mathcal X_L$ are differentially transcendental over $\C(K_x,K_y)$
for the derivation $V$. More generally, the same conclusion holds
for a holomorphic function $F$ on a connected domain if
$F\circ\iota_\lambda$ has a differentially transcendental germ over
$\C(t)$ for some $\lambda>0$.
\end{corollary}
\begin{proof}
Suppose $F,VF,\ldots,V^rF$ satisfy a polynomial relation. Clear its
denominators and fix the ratio $\lambda$ in the statement. Divide the coefficients by their
largest common power of $K_y-\lambda K_x$. The resulting identity
holds throughout the domain by holomorphy. At least one coefficient
restricts to a nonzero polynomial on the line, since vanishing
identically there is equivalent to divisibility by $K_y-\lambda K_x$.
On $\iota_\lambda(t)$ the operator $V$ restricts to $t\,d/dt$.
Replacing its iterates by ordinary derivatives is triangular with
diagonal $1,t,\ldots,t^r$, invertible over $\C(t)$. The restricted
relation contradicts the differential transcendence of that germ.
For each physical susceptibility take $\lambda=1$ in
Theorem~\ref{thm:unified}(viii).
\end{proof}

\Needspace{13\baselineskip}
\paragraph{Formalization.}
All theorems, propositions, lemmas and corollaries in this paper,
including those in Appendix~\ref{app:forms}, have been formalized in \href{https://github.com/LeoLam233/square-lattice-ising-susceptibility/blob/ebd35115162b43b4cb0a25badaca5ba8c06cec31/docs/formalization/PASSAGES.md#anisotropic-susceptibility}{Lean~4}.
The \href{https://github.com/LeoLam233/square-lattice-ising-susceptibility/blob/ebd35115162b43b4cb0a25badaca5ba8c06cec31/lean/anisotropic/IsingCommon/StateCurrent.lean#L77}{proof of Theorem~\ref*{thm:unified}} derives the plane form-factor
expansion from the Boltzmann weights on periodic rectangles.
It first takes the infinite-length limit at fixed circumference
and then lets the circumference tend to infinity. The proof
establishes the finite-volume comparison of boundary conditions
and the mixture representation of translation-invariant Gibbs
states. It identifies the plane two-point function with its
plus-state value and determines the spontaneous magnetization.
The formalization also proves the finite-graph GHS inequality and
uses it to obtain the two-sided field derivative at high temperature
and the right derivative in the low-temperature plus phase.
The analytic arguments include the constrained contour deformations,
the shell and transfer estimates for the infinite tails, the resonant
periods and the growth of the boundary coefficients at the negative odd edge.

\appendix
\section{Pair factors and periods at fixed total momentum}\label{app:forms}

The pair-product estimate below is uniform in the number of angles.
For the remaining three results the measure on a plane of fixed total
angle is the product of the first $N-1$ coordinate differentials.
This choice fixes the factor $N^{-1/2}$ in the Gaussian period and thus
the normalization of the boundary amplitudes in the text.

\subsection{The pair product on a transfer curve}

In the dispersion relation $S(u+u^{-1})+T(z+z^{-1})=2A$,
put $H(v,w)=(v-w)/(1-vw)$. The complete pair in
\eqref{eq:split-pair} is a product of one factor in the angular
variables and one in the transfer roots. Iorgov and Lisovyy evaluate
the corresponding elliptic determinant for even $N$
\cite[(5.7)--(5.8), (6.4)]{IL}.

\begin{lemma}[A pointwise bound for the complete pair product]\label{lem:analytic-det}
For ordinary configurations $1-z_i z_j\ne0$ and $1-u_i u_j\ne0$
for all $i,j$, and $P_{ij}=H(z_i,z_j)H(u_i,u_j)$ for $i<j$.
Allow also joint limits of the arrays $(u,P)$ of such configurations.
At the point in question suppose $|u_i|\le M$,
$|1-u_i u_j|\ge\delta>0$ for all $i,j$ (including $i=j$), and
$|P_{ij}|\le M$ for $i<j$. Then
\[
             \left|\prod_{i<j}P_{ij}\right|
                    \le C^N e^{-\kappa N^2}
\]
with constants depending only on $M,\delta$. If the pairs on
$\ell$ fixed labels have bounded holomorphic quotients
$P_{ij}/(z_i-z_j)^2$, the product after division by
$\prod_{i<j\le\ell}(z_i-z_j)^2$ is bounded by
$C_\ell^N e^{-\kappa N^2}$ on the same set, including coincidences.
Here $C_\ell$ may also depend on $\ell$ and the uniform quotient bound.
\end{lemma}
\begin{proof}
For a list $w=(w_1,\ldots,w_N)$ the Cauchy determinant gives
\[
 D(w):=\prod_{i<j}H(w_i,w_j)^2=\det[1+H(w_i,w_j)].
\]
Indeed $1+H(v,w)=(1+v)(1-w)/(1-vw)$. Clearing denominators
in $\det[(1-v_iw_j)^{-1}]$ leaves the two Vandermonde factors by
alternation and degree. Comparison at $v_Nw_N=1$ fixes the constant
by induction. For an ordinary configuration,
\[
              \left|\prod_{i<j}P_{ij}\right|^2=|D(z)D(u)|.
\]
The entries of the angular matrix may be large. We shall pair the
largest entry in each row with one factor from the root product
and estimate the remaining factors together.

\smallskip\noindent\emph{Decay of the root product.}
Choose $r>0$ so that on the closed polydisk $|w_i-u_i|\le r$ one has
\[
 |w_i|\le M+1,\qquad \delta/2\le|1-w_iw_j|\le K
 \quad(1\le i,j\le N).
\]
For instance, take $r\le1$ with $(2M+1)r\le\delta/2$. These
choices are independent of $N$. We claim that on this polydisk
\[
                 |D(w)|\le B_N:=C_0^N e^{-cN^2}.
\]
Cover $|w|\le M+1$ by $s$ disks of a fixed small radius $\rho$.
At least $k\ge N/s$ of the coordinates belong to a single disk
with center $w_*$. Replace those coordinates by
$w_*+\lambda(w_i-w_*)$ and leave the others fixed. For
$|\lambda|\le2$ each displacement is at most $3\rho$, so $\rho$
can be chosen to preserve a gap $\delta/4$ for all pairs. Each
row of the new matrix has Euclidean norm at most $C\sqrt N$.
As a function of $\lambda$, its determinant has a zero of order
at least $k(k-1)$ at zero, from the squared differences inside
the cluster. Apply the maximum principle after removing this power
of $\lambda$. Using Hadamard's inequality on $|\lambda|=2$ gives at $\lambda=1$
\[
             |D(w)|\le 2^{-k(k-1)}(C\sqrt N)^N .
\]
Since $s$ is fixed, decreasing $c$ absorbs the factor $N^{N/2}$
and proves the claim.

\smallskip\noindent\emph{Deletion of factors.}
Let $E$ be a multiset of at most $N$ unordered pairs, with at most
two copies of each pair. Denote by $D_E$ the product obtained by
omitting one copy of $H(w_i,w_j)$, $i<j$, for every occurrence in
$E$. This defines a holomorphic product even when roots coincide.
We have
\[
                       |D_E(u)|\le B_N(K/r)^{|E|}.
\]
To see this, take independent normalized circle averages on
$w_i=u_i+r e^{\ii\theta_i}$ and denote their product average by
$\langle\cdot\rangle$. With $w_j$ fixed, Jensen's formula gives
\[
 \frac1{2\pi}\int_0^{2\pi}
       \log|u_i+r e^{\ii\theta_i}-w_j|\,\dd\theta_i
       =\log\max\{r,|u_i-w_j|\}\ge\log r.
\]
The logarithmic singularity when the circle passes through $w_j$
is integrable. The positive part is uniformly bounded, so the same
formula bounds the integral of the negative part uniformly in $w_j$.
All the logarithms of individual factors are therefore integrable.
Each omitted factor contributes at least $\log(r/K)$ to the
average. Iterating the submean inequality in the coordinates gives
\[
 \log|D_E(u)|\le\langle\log|D_E(w)|\rangle
   =\langle\log|D(w)|\rangle
       -\sum_{\{i,j\}\in E}\langle\log|H(w_i,w_j)|\rangle
   \le\log B_N+|E|\log(K/r).
\]
The bound is immediate if $D_E(u)=0$.

\smallskip\noindent\emph{The angular rows.}
Write $Z_{ij}=1+H(z_i,z_j)$ and choose $j_i$ with
$|Z_{i j_i}|=\max_j|Z_{ij}|$. For each $j_i\ne i$ put the pair
$\{i,j_i\}$ into $E$. Only rows $i$ and $j$ can select $\{i,j\}$,
so the deletion estimate applies. Put $h_i=H(u_i,u_{j_i})$ for an
off-diagonal choice and $h_i=1$ otherwise. The diagonal entries of
$Z$ equal one. Off the diagonal,
\[
       |Z_{i j_i}h_i|\le |H(u_i,u_{j_i})|+|P_{i j_i}|
                        \le 2M/\delta+M ,
\]
where $P_{ji}=P_{ij}$. Since $|D(u)|=|D_E(u)|\prod_i|h_i|$,
Hadamard's inequality now yields
\[
 |D(z)D(u)|\le N^{N/2}|D_E(u)|\prod_i |Z_{i j_i}h_i|
              \le N^{N/2}C^N B_N .
\]
Taking square roots and decreasing the Gaussian exponent proves
the required bound. The product identity applies also when a selected root factor vanishes.

For a limiting array, ordinary approximants eventually satisfy the
bounds $M+1$ and $\delta/2$, so the estimate passes to the limit.
For the roots in \eqref{eq:split-pair}, approximate a fixed tuple by
translating all $N$ angles by $\ii\epsilon$ before imposing the
momentum constraint. For small $\epsilon>0$ the angular denominators
are nonzero and the first expression in \eqref{eq:split-pair} gives
convergence on the same root branches. This approximation is
pointwise and requires no change of integration cycle.

Finally apply the bound to the $N-\ell$ labels outside the divided
block. There are $\ell(N-\ell)$ cross pairs, each bounded by $M$,
and $\ell(\ell-1)/2$ bounded internal quotients. Since
$e^{-\kappa(N-\ell)^2}\le e^{2\kappa\ell N}e^{-\kappa N^2}$,
their total cost is absorbed in $C_\ell^N$.
\end{proof}

\subsection{Gaussian measure at fixed total angle}

For real $s$ use the coordinates $x_1,\ldots,x_{N-1}$ on the plane
$H_s=\{\sum_i x_i=s\}$ and write $\dd x'=\prod_{i<N}\dd x_i$.
Set $Q(x)=\sum_i x_i^2$ and
\[
 \Delta_\ell(x)=\prod_{1\le i<j\le\ell}(x_i-x_j),\qquad
 \alpha_{N,\ell}=\tfrac12\{N-1+\ell(\ell-1)\},\qquad
 P_\ell=\prod_{j=1}^{\ell-1}\frac{j!}{2^j}.
\]
Empty products equal one. The squared differences are invariant under
a common translation. This separates the total momentum from all the
relative coordinates.

\begin{lemma}[Periods at fixed total momentum]\label{lem:gaussian-period}
Let $N\ge2$, $0\le\ell\le N$, $\alpha=\alpha_{N,\ell}$ and
$G_{N,\ell}=\pi^{(N-1)/2}\ell!P_\ell/\sqrt N$.
For $t>0$,
\begin{equation}\label{eq:affine-G}
 \int_{H_s} e^{-tQ(x)}\Delta_\ell(x)^2\dd x'
 =G_{N,\ell}\,t^{-\alpha}e^{-ts^2/N}.
\end{equation}
Write $G_n=G_{n,n}$ and $a_n=\alpha_{n,n}=(n^2-1)/2$; in particular
\begin{equation}\label{eq:shared-G}
 G_n=\frac{n!\pi^{(n-1)/2}P_n}{\sqrt n}.
\end{equation}
For an integer $p>\alpha$, put $a_0=a+bs^2/N$. If $a_0,b$ belong
to a common open half-plane bounded by a line through zero, then
\begin{equation}\label{eq:shared-beta}
 \int_{H_s}\frac{\Delta_\ell(x)^2}{(a+bQ(x))^p}\dd x'
 =G_{N,\ell}\,b^{-\alpha}a_0^{\alpha-p}
             \frac{\Gamma(p-\alpha)}{\Gamma(p)} .
\end{equation}
Choose their arguments with difference in $(-\pi,\pi)$.
\end{lemma}
\begin{proof}
First compute the unrestricted integral at $t=1$. For
$d=\ell(\ell-1)/2$, write the Vandermonde as a determinant and replace
each variable in it by its partial derivative. Then
\[
 \Delta_\ell(\partial)e^{-Q}=(-2)^d\Delta_\ell(x)e^{-Q},
 \qquad \Delta_\ell(\partial)\Delta_\ell(x)
       =\ell!\prod_{j=0}^{\ell-1}j!.
\]
In the first determinant the $j$th derivative of the one-dimensional
Gaussian, divided by that Gaussian, has degree $j$ and leading
coefficient $(-2)^j$. In the second identity only matching
permutations survive differentiation. Integration by parts gives
$\int_{\R^N}e^{-Q}\Delta_\ell^2\,\dd x=\pi^{N/2}\ell!P_\ell$.
Write $x_i=\mu+v_i$ with $\sum v_i=0$. The Jacobian in
$(\mu,v_1,\ldots,v_{N-1})$ is $N$ and
$Q=N\mu^2+Q(v)$. Integration in $\mu$ therefore divides the full
integral by $\sqrt{N\pi}$ to give its value on $H_0$.
On $H_s$ the mean is $s/N$; scaling $v$ by $t^{-1/2}$
proves \eqref{eq:affine-G}.

On $H_0$, homogeneity gives the radial density
$G_{N,\ell}u^{\alpha-1}\dd u/\Gamma(\alpha)$ in $u=Q(v)$.
After translation to $H_s$ the denominator is $(a_0+bu)^p$.
The real beta integral gives \eqref{eq:shared-beta} for $a_0/b>0$
after factoring out $b^{-p}$. Both sides continue in $a_0/b$
on $\C\setminus(-\infty,0]$, since $|a_0/b+u|\ge c(1+u)$
on compact subsets there. This gives the stated branches.
\end{proof}

\subsection{Summation of the transfer powers}

Consider independent angles on the torus subject to
$\sum q_i=\vartheta$ modulo $2\pi$ and a candidate collision
at the common angle $q_0$. Put $q_i=q_0+x_i$ with
$-\pi\le x_i\le\pi$ and
$d_N=\dist(\vartheta-Nq_0,2\pi\Z)$. The lifts of the constraint
lie on the planes $H_{\vartheta-Nq_0+2\pi k}$.

\begin{proposition}[Derivatives of a transfer sum]\label{p:transfer}
Suppose a holomorphic transfer product $Z=\prod e^{-\gamma_i}$
in a rectangular collar $z=b+\ii y$, $b\in I$, $0<y<y_0$, satisfies
$\Re\gamma_i\ge c(y+x_i^2)$ throughout the collar.
For each fixed angle assume the logarithms are holomorphic in the parameter,
with uniformly bounded first derivatives on a common complex neighborhood
of the closed collar.
For $N\ge n\ge2$, let the divided numerator $A_N(z,q)$ be
holomorphic in $z$ there, with $|A_N|\le C_n^N e^{-\kappa N^2}$.
Set $q_N=\vartheta-\sum_{i<N}q_i$ modulo $2\pi$.
For every $z$ in the common neighborhood assume that, after this
substitution, $A_N(z,q)$ and each $\gamma_i(z,q_i)$ are measurable
functions of the $N-1$ independent angles for completed Haar measure.
For $L\ge1$ put
\[
 U_{L,N}(z)=\frac{1}{N!}\int_{\mathbb T^{N-1}}
 A_N(z,q)\,Z(z,q)^L
 \prod_{i<k\le n}\sin^2\!\frac{q_i-q_k}{2}
 \prod_{i<N}\frac{\dd q_i}{2\pi},\qquad \mathbb T=\R/(2\pi\Z).
\]
For $\partial=\partial_z$ and fixed $j$ one has
\begin{equation}\label{eq:edge-transfer}
 |\partial^j U_{L,N}|
 \le\frac{C_{n,j}^N}{N!}e^{-\kappa N^2}
       L^{j-\alpha_{N,n}}e^{-c' L(Ny+d_N^2/N)} .
\end{equation}
The derivative of order $j$ in the sum over $L$ and $N\ge n$
extends continuously from inside when $2j<n^2-3$. At the greatest
such order the modulus is $O(\sqrt h)$ for even $n$ and
$O(h\log(e/h))$ for odd $n$ on a smaller closed collar.
\end{proposition}
\begin{proof}
On a parameter disk of radius $\epsilon/(1+L)$ the change of
$L\sum\gamma_i$ is $O(N)$. For fixed $L,N$ the angular density is
measurable at each parameter, holomorphic in the parameter at each angle,
and bounded on the disk by $C_n^N e^{-\kappa N^2}e^{O(N)}$.
Since the torus has finite measure, dominated convergence gives continuity
of the integral. On each triangle the density is jointly measurable
by continuity along its sides and angular measurability. Fubini and
Morera's theorem now give holomorphy in the disk. Replace the squared sines by a
constant times $\Delta_n^2$ and enlarge each lifted piece to its
whole plane. By \eqref{eq:affine-G} the shape integral contributes
$G_{N,n}(cL)^{-\alpha_{N,n}}$.
The sum of $\exp[-cL(\vartheta-Nq_0+2\pi k)^2/N]$ is bounded by
$C(1+\sqrt{N/L})e^{-cLd_N^2/(2N)}$, by factoring out half the
distance exponent and comparing the rest with a Gaussian integral.
Cauchy's estimate gives \eqref{eq:edge-transfer}.
The largest power is $j-(n^2-1)/2$, at $N=n$. At the greatest
admissible $j$, write this power as $-\mu$. For a displacement of
length $h$ the $(j+1)$st derivative bounds the difference for
$L\le1/h$, and twice the $j$th derivative bound handles the rest.
After summing the particle majorants the modulus is bounded by
\[
 C\left(h\sum_{L\le1/h}L^{1-\mu}+
              \sum_{L>1/h}L^{-\mu}\right).
\]
For even $n$, $\mu=3/2$ and both sums contribute $O(\sqrt h)$.
For odd $n$, $\mu=2$ and the first sum contributes $O(h\log(e/h))$.
\end{proof}

\Needspace{14\baselineskip}
\subsection{The local Cauchy integral}

\begin{lemma}[A scalar integral for a fixed collision]\label{lem:local-period}
Let $n\ge2$. On $v_n=-\sum_{i<n}v_i$ use $\dd v=\prod_{i<n}\dd v_i$,
$Q=\sum v_i^2$ and $\Delta_n=\prod_{i<j}(v_i-v_j)$. Put
$G_n=\int e^{-Q}\Delta_n^2\dd v$, $a=(n^2-1)/2$,
$k=\lfloor a\rfloor$, $\nu=k+1-a$. Let $A,D$ be holomorphic near
$(0,0)$, with $A(0,0)=A_0$ and
\[
 D(z,v)=dz+hQ+O(|z|^2+|z|\,|v|+|v|^3),\qquad dh\ne0 .
\]
Let $\chi$ be a bounded Borel-measurable cutoff in the independent
real coordinates, equal to one near zero and with sufficiently small support. In a sector about a ray $z=\tau\epsilon$ on which
$d\tau$ and $h$ lie in a common open half-plane bounded by a line
through zero, write $c=h/d$ and $w=z/c$. Then
\[
 \int\frac{\chi(v)\Delta_n(v)^2 A(z,v)}{D(z,v)}\,\dd v
 =P(z)+\frac{B(z)}{c}
 \begin{cases}
   \displaystyle\frac{\pi}{\sin\pi a}\,w^{a-1},&a\notin\mathbb Z,\\
   (-1)^a w^{a-1}\log w,&a\in\mathbb Z ,
 \end{cases}
 \qquad B(0)=\frac{A_0G_n}{d\,\Gamma(a)} .
\]
Both $P$ and $B$ are holomorphic at zero. Take $-\pi<\arg w<\pi$.
The $k$th derivative with respect to $z$, evaluated at $z=\tau\epsilon$, is
\begin{equation}\label{eq:local-period}
 (-1)^k A_0d^k G_n h^{-a}(d\tau)^{-\nu}\Gamma(\nu)\epsilon^{-\nu}
  +\begin{cases}O(1),&\nu=1/2,\\ O(\log(e/\epsilon)),&\nu=1.\end{cases}
\end{equation}
Choose the arguments of $d\tau,h$ with difference $\arg(\tau/c)$.
Lower derivatives are bounded, except at order $k-1$ when $\nu=1$,
where the bound is $O(\log(e/\epsilon))$.
\end{lemma}
\begin{proof}
Write $\Phi_a(w)$ for the singular factor in the displayed
decomposition, including $\pi/\sin\pi a$ or $(-1)^a$.
First fix a small closed sector about the given ray. The common
half-plane condition gives
\[
 |dz+hQ|\ge c_1(|z|+Q),\qquad |D(z,v)|\ge c_2(|z|+Q)
\]
for real $v$ and small $|z|+Q$. For the first inequality, normalize
$|z|+Q=1$ and use the angular separation of $dz$ from the ray
opposite to $h$. The Taylor remainder is $o(|z|+Q)$, which gives
the second inequality. In particular the part of the integral
outside any smaller ball about $v=0$ extends holomorphically
across $z=0$ by compactness. We may replace $\chi$ by the indicator
of $Q<r_0^2$ inside its region of constancy. For a cutoff measurable
in the completion of Lebesgue measure, take a bounded Borel
representative equal to one on the smaller ball and zero outside
the support ball. This leaves the integral unchanged.

The implicit function theorem factors the denominator as
\[
 D=U(z,v)(z-\omega(v)),\qquad U(0,0)=d,\qquad
 \omega(v)=-cQ+O(|v|^3).
\]
In polar coordinates $v=r\eta$, $Q(\eta)=1$, write
$\Delta_n(v)^2\dd v=r^{2a-1}\dd r\,\dd m(\eta)$.
Integrating $e^{-r^2}$ gives $\int\dd m=2G_n/\Gamma(a)$.
For each direction make the substitution
\[
 \xi=r\sqrt{\frac{-\omega(r\eta)}{cr^2}},\qquad
 r=R(\xi,\eta)=\xi+O(\xi^2).
\]
The quotient under the square root is $1+O(r)$ uniformly on the
compact sphere. Choose the root tending to one. Since $\partial_r\xi=1+O(r)$
uniformly, the map and its inverse are analytic on common small disks. The denominator
after removal of $U$ is exactly $z+c\xi^2$.

For $r_0$ small the image of $[0,r_0]$ lies in a narrow sector
about the positive real axis. Since $|\arg(z/c)|$ stays strictly
below $\pi$, the two poles $\xi^2=-z/c$ lie outside this sector
if it is sufficiently narrow. Deform each image path to a common
real segment $[0,\sqrt b]$ followed by a segment to its endpoint.
We may take $\sqrt b=r_0/2$, since the endpoints are
$r_0+O(r_0^2)$. The last segments stay uniformly away from zero
and their integrals are holomorphic at $z=0$.

On the real segment the numerator after removing $\xi^{2a-1}$ is
\[
     (A/U)(z,R\eta)(R/\xi)^{2a-1}\partial_\xi R .
\]
The identity $R(-\xi,-\eta)=-R(\xi,\eta)$ and the invariance of
$\dd m$ under reflection make its spherical integral even in $\xi$.
Uniform convergence on smaller disks gives holomorphy in $(z,\xi)$.
With $u=\xi^2$ the remaining integral is thus
\[
 \int_0^b \frac{u^{a-1}B_1(z,u)}{z+cu}\,\dd u,\qquad
 B_1(0,0)=\frac{A_0G_n}{d\Gamma(a)}.
\]
Here the factor $1/2$ from the substitution cancels the factor
two in $\int\dd m$. Put $B(z)=B_1(z,-z/c)$. The difference
$B_1(z,u)-B(z)$ is divisible by $u+z/c$, so its integral is
holomorphic at zero. The rest is $B(z)J_a(w)/c$, where
\[
 J_a(w)=\int_0^b\frac{u^{a-1}}{w+u}\,\dd u,\qquad
 J_{a+1}(w)=b^a/a-wJ_a(w).
\]
Modulo holomorphic functions at zero, $J_1=-\log w$ and
$J_{1/2}=\pi/\sqrt w$. For the latter put $u=t^2$ and subtract
the integral over $t\ge\sqrt b$ from
$\int_0^\infty2(w+t^2)^{-1}\dd t$. Evaluation at $w>0$ followed
by continuation fixes the branch. The recurrence gives $\Phi_a$
in both cases.

Finally the two singular factors satisfy the same derivative formula
\[
       \Phi_a^{(k)}(w)=(-1)^k\Gamma(a)\Gamma(\nu)w^{-\nu}.
\]
For $a=k$ this follows from
$(w^{k-1}\log w)^{(k)}=(k-1)!/w$. For $a=k+1/2$ use
$\sin\pi a=(-1)^k$ and $\Gamma(1/2)=\sqrt\pi$.
At $z=\tau\epsilon$ the term with all $k$ derivatives on $\Phi_a$
and $B$ replaced by $B(0)$ has coefficient
\[
 \frac{(-1)^k B(0)\Gamma(a)\Gamma(\nu)}{c^{k+1}}
                   (\tau/c)^{-\nu}
   =(-1)^k A_0G_n d^k h^{-a}(d\tau)^{-\nu}\Gamma(\nu)
\]
in front of $\epsilon^{-\nu}$, with the stated choice of arguments.
The error from $B(z)-B(0)$ is $O(\epsilon^{1-\nu})$.
Every derivative of $\Phi_a$ below order $k$ is bounded on this
ray at zero except for the logarithm at order $k-1$ when $a=k$.
Leibniz' rule gives \eqref{eq:local-period} and the lower-order
bounds.
\end{proof}

\section*{Declaration of Generative AI Use}

The author designed and directed the research. Generative AI, primarily
OpenAI's ChatGPT, discovered the results and developed the proofs.
ChatGPT and Codex assisted with manuscript preparation and the Lean~4
formalization.

\end{document}